\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,array,etoolbox,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.24in,textheight=8.92in,centering,
            headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{21,50,76}
\definecolor{cross}{RGB}{21,74,111}
\definecolor{sourceblue}{RGB}{0,91,89}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=false,
   colorlinks=true,linkcolor=cross,citecolor=cross,urlcolor=sourceblue,
   pdfstartview=FitH,pdftitle={Algebraic independence of p-adic zeta and L-values},
   pdfauthor={Morley Davidson}]{hyperref}
\usepackage{bookmark}
\usepackage{refcount}
\setlist[enumerate]{leftmargin=2em,itemsep=3pt,topsep=5pt,label=\textup{(\roman*)}}
\allowdisplaybreaks[2]\widowpenalty=9000\clubpenalty=9000
\bookmarksetup{depth=2}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}
  {-3.2ex plus -.7ex minus -.3ex}{1.65ex plus .2ex}
  {\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}
  {-2.4ex plus -.6ex minus -.2ex}{1ex plus .2ex}
  {\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{hyp}[thm]{Hypothesis}

\newtheorem{example}[thm]{Example}
\numberwithin{equation}{section}
\newcommand{\noi}{\noindent}
\newcommand{\lead}[1]{\par\medskip\noi{\bfseries #1.}\enspace}
\newcommand{\divisionhead}[2]{\clearpage\phantomsection
 \addcontentsline{toc}{part}{#1\texorpdfstring{\quad}{ }#2}
 \begin{center}\large\scshape #1\enspace\textperiodcentered\enspace #2\end{center}
 \nopagebreak}
\newcounter{occurrence}
\newcounter{returnletter}
\makeatletter
\newcommand{\markcite}[1]{%
  \stepcounter{occurrence}\leavevmode\phantomsection\label{at:\arabic{occurrence}}%
  \edef\tmpentry{\noexpand\csgappto{returns@#1}{\noexpand\oneback{\arabic{occurrence}}}}\tmpentry}
\newcommand{\oneback}[1]{%
  \edef\nextp{\getpagerefnumber{at:#1}}%
  \ifx\nextp\lastp\stepcounter{returnletter}\else\setcounter{returnletter}{0}\fi
  \let\lastp\nextp
  \hspace{.42em plus .07em minus .04em}\allowbreak
  \mbox{\hyperref[at:#1]{\(\uparrow\)\kern.06em\pageref*{at:#1}%
   \ifnum\nextp>0\relax\ifnum\value{returnletter}>0\alph{returnletter}\fi\fi}}}
\newcommand{\backrefs}[1]{\begingroup\small\def\lastp{X}%
  \csname returns@#1\endcsname\endgroup}
\newcommand{\jc}[2][]{\markcite{#2}\ifstrempty{#1}{\cite{#2}}{\cite[#1]{#2}}}
\makeatother
\newcommand{\Sch}{\jc{OpenAI}}
\newcommand{\Schbase}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-p-adic-Schanuel-conjecture-December-11-2026}
\newcommand{\spot}[3]{\href{\Schbase/build/main.tex\#L#1-L#2}{#3}}
\newcommand{\lref}[3]{\jc[\spot{#1}{#2}{#3}]{OpenAI}}
\newcommand{\pinpoint}[3]{\markcite{OpenAI}\spot{#1}{#2}{#3}}
\newcommand{\pref}[3]{\spot{#1}{#2}{#3}~\Sch}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Qa}{\overline{\mathbb Q}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\calD}{\mathcal D}
\newcommand{\calS}{\mathcal S}
\newcommand{\calH}{\mathcal H}

\newcommand{\ind}{\mathbf 1}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}

\newcommand{\COne}{\mathrm{C}_1}
\newcommand{\CTwo}{\mathrm{C}_2}
\newcommand{\Arc}{\mathrm A}

\newcommand{\Ad}{\jc{Adelic}}
\newcommand{\Mo}{\jc{Monodromy}}
\newcommand{\hexref}[1]{\hyperref[#1]{\S\ref*{#1}}}

\newcommand{\cF}{\mathcal F}

\newcommand{\vct}{\mathbf v}

\newcommand{\yy}{\mathbf y}
\newcommand{\cc}{\mathbf c}
\newcommand{\ee}{\mathbf e}
\newcommand{\RR}{\mathsf R}

\newcommand{\UU}{\mathsf U}

\newcommand{\mI}{\mathfrak a}
\newcommand{\drow}{\boldsymbol{\lambda}}

\title{Algebraic independence of \(p\)-adic zeta and \(L\)-values}
\author{Morley Davidson}
\date{Revised December 14, 2026}
\makeatletter
\renewcommand*\l@section[2]{\addvspace{2.7pt}\@dottedtocline{1}{0em}{2.05em}{#1}{#2}}
\makeatother
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Algebraic independence of p-adic zeta and L-values}{title}
\begin{center}
 {\LARGE\bfseries Algebraic independence\\[4pt] of \(\boldsymbol{p}\)-adic zeta and \(\boldsymbol{L}\)-values\par}
 \vspace{12pt}
 {\large\scshape Morley Davidson\par}
 \vspace{4pt}{\small Revised December 14, 2026\par}
\end{center}
\begin{abstract}
For each fixed prime \(p\), we propose a proof of algebraic independence
of the odd depth-one \(p\)-adic zeta values, assuming specified
comparison results of OpenAI. The proof for a single value uses a
polynomial that cancels the lower polylogarithms in a local primitive.
Two cyclotomic levels then supply the independent Galois translates
needed for the argument. To treat a polynomial relation among several
values, we keep track of the factors replaced by powers of one
logarithm. This gives a linear functional whose evaluation on an
analytic arc differs from its evaluation at a common algebraic point by
one condition at each Taylor order. Interpolation on successive
intervals of digits turns this discrepancy into a contradiction. With
the cyclotomic regulator theorem of Huber and Wildeshaus, the argument
extends to the Kubota--Leopoldt values of all primitive even Dirichlet
characters in integral weights at least two. The coefficient field then
includes the \(p\)-adic logarithms of algebraic numbers, while over
algebraic coefficients the result also includes the finite values at
weight one. Applications concern Hurwitz and Dedekind zeta values,
shifts and reflections of the Kubota--Leopoldt functions, and
derivatives of the \(p\)-adic log gamma functions.
\end{abstract}
\begin{flushleft}\small
\textit{2020 Mathematics Subject Classification.} Primary 11J85, 11S40.
Secondary 11R18, 11J81.\\[2pt]
\textit{Key words and phrases.} \(p\)-adic zeta values, Kubota--Leopoldt
functions, cyclotomic elements, polylogarithms, algebraic independence.
\end{flushleft}

\section{Introduction}\label{intro}
At negative odd integers the Riemann zeta function takes rational
values, given for even \(k\ge2\) by the classical formula
\(\zeta(1-k)=-B_k/k\) in terms of the Bernoulli numbers. In 1851 Kummer
\jc{Kummer} discovered congruences among these quotients as the index
varies in suitable residue classes. For a fixed prime \(p\), the
congruences relate the divisibility of differences of special values to
the \(p\)-adic distance between their indices.

In 1964 Kubota and Leopoldt \jc{KL} constructed \(p\)-adic
\(L\)-functions that interpolate the corresponding special values of
Dirichlet \(L\)-functions after removal of the Euler factor at \(p\).
The dependence on the residue class of the index enters through a
character. Fix an embedding of \(\Qa\) in \(\overline{\Q}_p\), normalize
\(|p|_p=p^{-1}\), and write \(\omega\) for the Teichm\"uller character,
using the sign character at two. Its order \(w_0\) is \(p-1\) for odd
\(p\) and \(2\) for \(p=2\).

For an odd integer \(n\ge3\), consider the positive even integers
\(k_j=1-n+w_0p^j\) with \(j\) sufficiently large. Since
\(\omega^{1-n-k_j}=\ind\), the interpolation formula reads
\[
 L_p(1-k_j,\omega^{1-n})
       =(1-p^{k_j-1})\zeta(1-k_j)
       =-(1-p^{k_j-1})\,\frac{B_{k_j}}{k_j}.
\]
As \(1-k_j\) tends to \(n\) in \(\Z_p\), the rational numbers on the
right converge to \(L_p(n,\omega^{1-n})\). We ask whether the limits for
distinct odd integers \(n\ge3\) can satisfy a nonzero polynomial relation
over \(\Q\).

\lead{Two normalizations}
A second description of the same limits comes from the \(p\)-adic
polylogarithms that Coleman studied in 1982 \jc{Coleman}. His
calculation at \(1\) relates the polylogarithmic value to the
interpolated value by a rational factor. We distinguish the two
normalizations by writing
\[
 Z_p(n)=L_p(n,\omega^{1-n}),\qquad
 \zeta_p(n)=(1-p^{-n})^{-1}Z_p(n)\qquad(n\ge2).
\]
Here \(\zeta_p(n)\) is the depth-one value in Furusho's theory of
\(p\)-adic multiple zeta values \jc[Examples~2.19,
equations~(2.2)--(2.3)]{Furusho}. The twist is trivial when
\(n\equiv1\pmod{w_0}\), so in this progression \(Z_p(n)=L_p(n,\ind)\).
For even \(n\) both normalizations give zero, as the pairing of unit
classes in Section~\ref{normal} also shows.

\lead{Irrationality and independence}
Calegari \jc{Calegari} used \(p\)-adic modular forms to prove the
irrationality of \(Z_2(3)\) and \(Z_3(3)\) in 2005. Beukers \jc{Beukers}
subsequently gave a proof by Pad\'e approximation. At weight five,
Calegari, Dimitrov and Tang \jc{CDT} established the irrationality of
\(Z_2(5)\) by an arithmetic holonomicity criterion. Lai, Sprang and
Zudilin \jc{LSZ} obtained another proof using rational approximations in
the spirit of Ap\'ery.

For an arbitrary fixed prime, Sprang \jc{Sprang} used Volkenborn
integrals to construct linear forms in \(p\)-adic \(L\)-values. His
result gives a lower bound of order \(\log s\) for the dimension over
\(\Q\) of the span of \(Z_p(3),Z_p(5),\ldots,Z_p(s)\) as odd \(s\) tends
to infinity. Lai and Sprang \jc{LS} obtained the lower bound
\(\gg_p\sqrt{s/\log s}\) for the number of irrational values in this
list. Lai, Lupu and Sprang \jc{LLS} gave explicit intervals of odd
weights containing an irrational value for each \(p\ge5\).

The two irrational values \(Z_2(3)\) and \(Z_2(5)\) provide a first
test of algebraic independence. Can a nonzero polynomial \(P\in\Q[X,Y]\) satisfy \(P(Z_2(3),Z_2(5))=0\)? We first
treat a single weight and then pass to a finite collection by retaining
one coefficient for each monomial dividing a term of the proposed
relation.

\lead{Main results}
Our three principal results concern a single prime at a time and depend
on the comparison estimates in Section~\ref{inputs}.

\begin{thm}[Individual odd values]\label{single}
Under the assumptions of Section~\ref{inputs}, \(Z_p(n)\) is
transcendental over \(\Q\) for every prime \(p\) and every odd integer
\(n\ge3\).
\end{thm}

For the first extension, we regard finite order characters of
\(\Z_p^\times\) as characters of \(p\)-power conductor, counting each
character once regardless of the modulus used to present it.

\begin{thm}[Several weights and characters]\label{main}
Fix a prime \(p\) and assume the comparison results of
Section~\ref{inputs}.
\begin{enumerate}
\item The numbers \(Z_p(3),Z_p(5),Z_p(7),\ldots\) are
algebraically independent over \(\Qa\).
\item The family
\[
       \bigl(L_p(n,\chi)\bigr)_{\,n\ge2,\ \chi(-1)=1}
\]
is algebraically independent over \(\Qa\), where \(n\) is integral and
\(\chi\) runs over the finite order characters of \(\Z_p^\times\).
\end{enumerate}
\end{thm}

Multiplication by the rational factors above gives the same assertion in
part~(i) for the values \(\zeta_p(n)\). Part~(ii) also includes
\(L_p(n,\ind)\) outside the progression \(n\equiv1\pmod{w_0}\). For
instance, the cyclotomic sum for \(L_7(3,\ind)\) involves a character of
order three. The Galois calculation for Theorem~\ref{single} and
part~(i) is elementary, while part~(ii) uses the regulator theorem
described in Section~\ref{characters}.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<8\baselineskip\newpage\fi
\begin{thm}[Arbitrary conductor and logarithmic coefficients]\label{all}
Fix \(p\) and assume the comparison results of Section~\ref{inputs}. Let
\(\mathcal L_p\) be the field generated over \(\Qa\) by the \(p\)-adic
logarithms of nonzero algebraic numbers, with \(\log_p p=0\). The
numbers
\[
         L_p(n,\chi),\qquad n\ge2,\quad
               \chi\ \text{a primitive even Dirichlet character},
\]
including the values for the character of conductor one, are
algebraically independent over \(\mathcal L_p\).
\end{thm}

The primitive convention removes repetitions arising from Euler factors.
In Part~IV we allow arbitrary conductor away from \(p\) by introducing
two auxiliary primes. These primes also keep the endpoints of the
polylogarithmic integrals away from the singularity at one.

\subsection{Comparison hypotheses}\label{inputs}
We use the following results and estimates from the proofs in OpenAI's
\emph{The \(p\)-adic Schanuel conjecture} \Sch. The numbered links refer
to a fixed revision of that preprint, whose convention counts both real
copies of a complex coordinate.

\begin{enumerate}
\item We use the calculus of lengths, images and restrictions in
\lref{5237}{5296}{Proposition~7.5}, \pinpoint{5590}{5624}{Lemma~7.6} and
\pinpoint{5711}{5732}{Lemma~7.7}, and the metric criteria of
\pinpoint{5837}{5871}{Proposition~7.8} and
\pinpoint{5932}{5956}{Corollary~7.9}.
\item For prescribed expressions we use the distance and volume
comparisons of \lref{6262}{6281}{Theorem~8.1} and
\pinpoint{6407}{6424}{Proposition~8.2}, with simultaneous selection and
support as in \pinpoint{7446}{7467}{Proposition~8.5} and
\pinpoint{7700}{7734}{Proposition~8.6}. Section~\ref{tests} checks the
sampling, arithmetic and approximation hypotheses for our systems.
\item We use \lref{8022}{8079}{Proposition~9.1} on flags,
\pinpoint{8260}{8291}{Proposition~9.2} on Tate lines and
\pinpoint{8674}{8782}{Lemmas~9.3--9.4} on the polylogarithm connection
and monodromy. The proof of \pinpoint{8962}{9167}{Lemma~9.5} supplies
the energy density estimate and integration bounds. We apply the
calibration argument of \pinpoint{9268}{9504}{Proposition~9.6} under the
cap and energy conditions stated at the end of its proof. The
small-argument case suffices for the auxiliary transport.
\item We use the finite label frames and the cyclic difference
bound in \lref{9553}{9769}{Lemmas~10.1--10.2}, the coding results
\pinpoint{10585}{10599}{Lemma~11.5} and
\pinpoint{10842}{10873}{Proposition~11.8}, and when \(p=2\) the
base-five versions of the preparations in
\pinpoint{12203}{12989}{Appendix~A}. The underlying geometric estimates
come from \Ad{} and \Mo{} in the forms used in those proofs.
\end{enumerate}
The exponential graph in \lref{2374}{2389}{Theorem~5.1} has different
endpoints from the cyclotomic graphs used here. In particular, the main
transports fall outside the small-argument and positive-shift hypotheses
of \lref{10032}{10051}{Proposition~10.4}. Part~III derives the estimates
for these endpoints directly and prepares the product system on a single
rational vector space.

\subsection{The comparison in two dimensions}
The case \(p=2,\ n=3\) illustrates the role of the two cyclotomic
levels. In the notation of Section~\ref{normal}, averaging the primitive
\(B_3(x)\) over the second and fourth roots of unity gives, for
\(i^2=-1\),
\[
 B_3(2)=2Z_2(3),\qquad
 B_3(1-i)+B_3(2)+B_3(1+i)=\tfrac92 Z_2(3).
\]
Subtracting three times the first identity from the second leaves
\(-\tfrac32 Z_2(3)\), with coefficients \(1,-2,1\) on
\(B_3(1-i), B_3(2), B_3(1+i)\), respectively. Since the coefficients
sum to zero, the common constant of integration on the arc cancels.
Section~\ref{gal} shows that the same weights retain a nonzero Galois
translation. Combining the levels allows us to meet both requirements
even though the first identity alone recovers the value.

Suppose now that \(Z_p(n)\) is algebraic for a fixed odd \(n\ge3\).
Part~I constructs two Taylor equations whose retained coefficients
multiply a polylogarithmic term and a pure power of a logarithm. At the
common algebraic point, each of the first \(R\) Taylor steps imposes one
condition on the two coefficients. Along an analytic arc the
corresponding equation vanishes on a line.

To exploit this difference, we compare the same space of solutions at
two places above \(p\). The Galois action on cyclotomic radicals carries
the line to two independent lines in that space. Only a short interval
of digits can be prescribed at a time, so we pass to successive
quotients and add their lengths. For the two coefficients,
Theorem~\ref{criterion} then gives
\[
                       \eta(R+n)\le201n,
\]
where \(\eta\) is the weight assigned to the first of the three flags in
Section~\ref{flags}. Since Part~III bounds \(\eta\) away from zero
independently of \(R\), the inequality fails for sufficiently large
\(R\). Section~\ref{onecase} describes how to follow this proof without
the construction for products.

\subsection{From one value to a polynomial relation}
The difficulty with products is to retain a single condition at each
Taylor step, even if the corresponding complex periods satisfy relations
of their own. Part~II replaces selected factors of each monomial by
powers of a common logarithm. Summing over the choices subtracts an
analytic term from each factor, while the same choices give a triangular
system for recovering the retained coefficients at higher steps. The
example in Section~\ref{dormant} illustrates the calculation at weights
three and five.

Hypothesis~\ref{comp} states the simultaneous comparison that the length
argument requires. Theorem~\ref{newtransfer} derives it from
Section~\ref{inputs} and completes the argument for \(p\)-power
conductor. Proposition~\ref{orig} gives a shorter list of auxiliary
equations for a single value and an elementary treatment of a quadratic
twist.

Section~\ref{regular} gives a second proof for the odd \(Z_p(n)\), using
the generating function of Section~\ref{tame} and the comparison in
Part~III. All its endpoints are regular, so this proof bypasses the
singular expansion \eqref{g:factorU}. For arbitrary conductors,
Corollary~\ref{weightone} adds the finite values at weight one over
\(\Qa\). After treating Hurwitz and Dedekind zeta values, we turn in
Section~\ref{functions} to shifts and reflections of the
Kubota--Leopoldt functions. Section~\ref{germs} establishes joint
differential independence of the generating series and the Taylor germs
of derivatives of the \(p\)-adic log gamma functions.
Appendix~\ref{checks} gives finite calculations for the two constructions.

\clearpage
\begingroup\small\tableofcontents\endgroup

\divisionhead{Part I}{Cyclotomic values and a single Taylor equation}

\section{Cyclotomic formulas}\label{normal}
To recover \(Z_p(n)\) from two cyclotomic averages, we use the weights
in Proposition~\ref{g:average} at conductor \(p^2\). For \(|x|_p<1\) we
begin with the power series primitive
\[
 B_n(x)=\frac1{(n-1)!}\int_0^x(-\log(1-v))^{n-1}\frac{\dd v}{v}.
\]
The integral has zero constant term, and the same series defines the
corresponding complex germ at the origin. Let \(\xi\) be a primitive
\(p^2\)-th root of unity and define
\[
     \A=\{1,\ldots,p^2-1\},\qquad
     w_a=\begin{cases}1&p\nmid a,\\-p&p\mid a.\end{cases}
\]
Since \(p(p-1)\) indices have weight \(1\) and \(p-1\) have weight
\(-p\), the weights satisfy \(\sum_{a\in\A}w_a=0\).

\begin{prop}[The two averages]\label{g:average}
For each integer \(n\ge2\) the two cyclotomic averages satisfy
\begin{align}
 \frac1p\sum_{\zeta^p=1}B_n(1-\zeta)&=Z_p(n),\label{g:lev1}\\
 \frac1{p^2}\sum_{\zeta^{p^2}=1}B_n(1-\zeta)
             &=(1+p^{-n})Z_p(n),\label{g:lev2}\\
 A:=\sum_{a\in\A}w_a B_n(1-\xi^a)
             &=(p^{2-n}-p)Z_p(n).\label{g:combination}
\end{align}
The rational multiplier \(p^{2-n}-p\) is nonzero for every \(n\ge2\).
\end{prop}
\begin{proof}
For \(r\ge1\), the Kubota--Leopoldt limit formula \jc[p.~409]{Asakura}
gives
\[
  V_m(r)=p^{-m}\sum_{\substack{1\le j\le p^m\\p\nmid j}} j^{-r}
       \longrightarrow r Z_p(r+1).
\]
An extra power of \(p\) in the conductor merely reindexes the limit, and
the twist converts the principal-unit power to \(j^{-r}\). Splitting the
lifts of a unit class modulo \(p^m\) and expanding their powers gives
\[
 V_{m+1}(r)-V_m(r)=
 \sum_{i\ge1}\binom{-r}i p^{mi}
       \left(\frac1p\sum_{b=0}^{p-1}b^i\right)V_m(r+i).
\]
At the first level \(v_p(V_1(r))\ge-1\) holds for every \(r\ge1\).
Assume inductively that the same bound holds at level \(m\) for all
\(r\). Since \(\binom{-r}{i}=(-1)^i\binom{r+i-1}{i}\) is integral and
the average of the \(b^i\) has valuation at least \(-1\), the \(i\)th
summand has valuation at least \(mi-2\). Thus
\(v_p(V_{m+1}(r)-V_m(r))\ge m-2\ge-1\), completing the induction
uniformly in \(r\), including at \(p=2\).

For \(M=p^k\) with \(k\) sufficiently large, consider the harmonic sum
over units \(H(M)=\sum_{1\le j\le M,\ p\nmid j}1/j\). Translation by
\(M\) in the finite sum of logarithms over units through \(p^m\),
\(m>k\), gives
\[
 p^{-m}\sum_{\substack{1\le a\le p^m\\p\nmid a}}
             \log_p(1+M/a)
   =p^{-m}\sum_{\substack{1\le j\le M\\p\nmid j}}
             \log_p(1+p^m/j).
\]
Expanding the left side and passing to the limit yields
\(-H(M)=\sum_{r\ge1}(-M)^r Z_p(r+1)\). The same harmonic sum occurs in
the cyclotomic average of the identity
\[
     \sum_{r\ge1}(-M)^r B_{r+1}(1-\zeta)
       =\int_0^{1-\zeta}\frac{(1-v)^M-1}{v}\dd v
       =\sum_{j=1}^M\frac{\zeta^j-1}{j}.
\]
For these finitely many \(\zeta\), a closed disk of radius less than one
contains all the arguments in its interior. On it the logarithm is
bounded, so for large \(k\) the exponential expansion converges
uniformly and the primitives converge on a smaller disk. Averaging over
the \(p\)-th roots of unity gives \(-H(M)\), while averaging over the
\(p^2\)-th roots gives \(-H(M)-p^{-1}H(M/p)\). The additional term
contributes the factor \(p^{-n}\) at \(r=n-1\), so comparison of
coefficients as \(M\to0\) gives \eqref{g:lev1}--\eqref{g:lev2}. Subtract
\(p+1\) times the unnormalized first sum from the second to obtain
\eqref{g:combination}.
\end{proof}

The vanishing \(Z_p(n)=0\) for even \(n\) follows by pairing \(j\) with
\(p^m-j\) in the unit averages. For odd \(r=n-1\) this gives
\(2V_m(r)=-\sum_{i\ge1}\binom{-r}{i}(-p^m)^iV_m(r+i)\), which tends to
zero by the uniform bound. When \(p=2\), the two levels reduce the
weighted sum to three terms, giving
\[
 B_n(1-i)+B_n(1+i)-2B_n(2)=(2^{2-n}-2)Z_2(n).
\]
In particular the multiplier at weight five is \(-15/8\).

\subsection{Characters and rational arrays}\label{arrays}
Fix \(q=p^f\), \(f\ge2\), and take \(\xi\) primitive of order \(q\) from
now on. Write \(\A=\{1,\ldots,q-1\}\), shifting the preceding array to
the indices \(p^{f-2}a\) and setting unused entries equal to zero. For
any integer \(n\ge2\), let \(\chi\) run over even characters modulo
\(q\) and put \(\psi=\chi\omega^{n-1}\). If \(\psi\) is trivial, \(n\)
is odd and we use the two-level array. Otherwise let \(f_\psi\mid q\) be
its conductor and write \(\zeta=\xi^{q/f_\psi}\).

\begin{lem}\label{gauss}
For nontrivial \(\psi\), taken at its conductor,
\begin{equation}\label{gaussformula}
 \sum_{a\in(\Z/f_\psi)^\times}\psi^{-1}(a) B_n(1-\zeta^a)
  =-\mathfrak g(\psi^{-1}) L_p(n,\chi),\quad
 \mathfrak g(\psi^{-1})=\sum_a\psi^{-1}(a)\zeta^a\ne0.
\end{equation}
\end{lem}
\begin{proof}
Repeat the unit averages above with the factor \(\psi(j)\). Once the
modulus is divisible by \(f_\psi\) the same factor occurs on all lifts,
so the uniform estimates hold with a fixed change in the lower valuation
bound. The limit for the exponent \(r\) is \(rL_p(r+1,\psi\omega^{-r})\)
by \jc[p.~409]{Asakura}. Translation by \(M=p^k\), \(f_\psi\mid M\),
gives the series with coefficients \(L_p(r+1,\psi\omega^{-r})\) and sum
\(-\sum_{1\le j\le M,\ p\nmid j}\psi(j)/j\), with powers \((-M)^r\) as
before. For a unit \(j\), substitution in the finite Fourier sum gives
\(\sum_a\psi^{-1}(a)\zeta^{aj}=\mathfrak g(\psi^{-1})\psi(j)\). For a
nonunit the sum vanishes by primitivity, since multiplication by a
suitable unit fixing \(\zeta^j\) changes the character. Fourier
inversion therefore gives a nonzero Gauss sum, and comparing the two
series as \(\sum_a\psi^{-1}(a)=0\) proves \eqref{gaussformula} at
\(r=n-1\).
\end{proof}

For a fixed \(n\), all these arrays have sum zero and are linearly
independent. Character orthogonality separates the arrays within each
primitive level, while summing on the primitive \(p^2\) level isolates
the two-level array when present. The span is invariant under
\(\operatorname{Gal}(\Qa/\Q)\), which permutes the primitive characters
of each conductor and parity. Its reduced row echelon basis is therefore
rational, and clearing denominators gives a basis of integer arrays.

Take a finite list of weights, repeating a weight once for each basis
vector, and denote the resulting pairs by \((n_i,(w_{ia})_{a\in\A})\),
\(1\le i\le \rho\). To each such pair we associate the sum and exponent
\begin{equation}\label{values}
       A_i=\sum_{a\in\A}w_{ia}B_{n_i}(1-\xi^a),\qquad
       e_i=n_i-1,\qquad \sum_a w_{ia}=0.
\end{equation}
To prove Theorem~\ref{main}(ii) it suffices to exclude a nonzero
polynomial over \(\Q\) vanishing at the \(A_i\). Every finite list of
characters occurs at a sufficiently high level, and the basis changes
and nonzero factors above are algebraic. Taking the product over all
conjugates of a nonzero relation over a number field gives a nonzero
rational relation at the same point. For Theorem~\ref{main}(i) the
argument simplifies because we need only one two-level array at each
weight.

\section{Independent translations from cyclotomic units}\label{gal}
We use the auxiliary prime \(\ell\) for the finite labels, choosing
\(2\) for odd \(p\) and \(5\) for \(p=2\). Put \(N=\ell^\nu\) and fix
compatible primitive \(N\)th roots \(\epsilon_N\), using \(k\) to index
sheets modulo \(N\) throughout this section. For a nonzero algebraic
number \(u\), write \([u]_N(\sigma)\in\Z/N\Z\) for the exponent in
\(\sigma(u^{1/N})/u^{1/N}=\epsilon_N^{[u]_N(\sigma)}\) when \(\sigma\)
fixes \(u\) and \(\epsilon_N\). Fixing the roots of unity makes this
exponent independent of the choice of radical. For \(k\ne0\bmod N\)
define
\[
 D_{i,k,N}=\prod_a (1-\epsilon_N^{-k}\xi^{a/N})^{w_{ia}},
 \qquad
 S_{i,N}(\sigma)=\sum_{k=1}^{N-1}(-k)^{e_i}[D_{i,k,N}]_N(\sigma)
\]
on the Galois group fixing \(F_\infty=\Q(\xi,\mu_{\ell^\infty})\). The
coprimality of \(N\) and \(q\) gives unique \(N\)th roots in \(\mu_q\).
Multiplication over the lifts of a nonzero \(k\) from \(N\) to \(\ell
N\) gives \(D_{i,k,N}\). Since the lifts of zero have coefficient zero
modulo \(N\), the \(S_{i,N}\) together define continuous homomorphisms
\(S_i\) into \(\Z_\ell\).

\begin{prop}[Independent moments]\label{nonzero}
For every fixed number field \(E\) containing \(\xi\), the map
\[
       S=(S_i)_i\colon G_{E,\infty}
       =\operatorname{Gal}(\Qa/E(\mu_{\ell^\infty}))
                                \longrightarrow \Z_\ell^\rho
\]
has open image for either choice of arrays in Section~\ref{arrays}.
\end{prop}

\subsection{The elementary calculation for the two levels}
For the array at a single odd weight we suppress \(i\), so \(e=n-1\) is
positive and even, and write \(M_N=S_{i,N}\). Since the product below
belongs to \(\Q(\mu_N)\), we first compute \(M_N\) and \(\kappa_N\) on
\(G_{\Q(\mu_{\ell^\infty})}\) before adjoining \(\xi\). For
\(v=\epsilon_N^{-k}\) multiplication over the two sets of primitive
roots yields
\begin{equation}\label{g:prod}
     D_{k,N}=
       \frac{(1-v^{p^2})(1-v)^p}{(1-v^p)^{p+1}} .
\end{equation}
Taking the \(N\)th root permutes each set, and \(\ell\ne p\) ensures
that the denominators are nonzero. Writing \(e=n-1\), reindex by
\(k\mapsto pk\) and \(p^2k\) to get
\begin{align}
 M_N&=(p^{-e}-1)(p^{-e}-p)\,\kappa_N,\label{g:factor}\\
 \kappa_N&=\sum_{k=1}^{N-1} k^e[1-\epsilon_N^{-k}]_N .
\end{align}
When passing from \(\ell N\) to \(N\), the product of factors over the
lifts of \(k\ne0\) is \(1-\epsilon_N^{-k}\). The lifts of zero have
coefficient zero modulo \(N\), so the \(\kappa_N\) define a homomorphism
\(\kappa\) into \(\Z_\ell\). For each auxiliary prime, one small level
suffices to prove nonvanishing.

\lead{Binary labels}
At \(N=4\) both odd residues satisfy \(k^e\equiv1\bmod4\), while
\(2^e\equiv0\bmod4\), so the product representing the Kummer class is
\((1-i)(1+i)=2\). If the tower contained any fourth root of \(2\), it
would contain the positive real one as well, since it contains \(i\). By
Eisenstein's criterion this real root generates a quartic field with
nonreal conjugates, hence a nonnormal extension of \(\Q\). The
cyclotomic tower is abelian, so this proves \(\kappa_4\ne0\).

\lead{Base-five labels}
At \(N=5\) the product represents \(5\) when \(e\equiv0\bmod4\), and the
same nonnormality argument excludes a fifth root in the tower. In the
remaining case \(e\equiv2\bmod4\) the product represents the class of
\[
              U=\prod_{k=1}^4(1-\epsilon_5^{-k})^{k^2}.
\]
At the prime of \(K=\Q(\epsilon_5)\) over \(11\) with
\(\epsilon_5\mapsto3\), the four exponents of \((1-3^{-k})^2\) to base
\(3\) in \(\F_{11}^\times\) are \(2,3,2,4\). The sum of these exponents
with weights \(k^2\) is \(1\bmod5\), which rules out a fifth root of
\(U\) in \(K\).

To see why the class survives in the full tower, consider the action of
complex conjugation. The unique degree-five subextension over \(K\) is
\(K(\mu_{25})\), obtained by adjoining a fifth root of \(\epsilon_5\).
If \(U\) became a fifth power in the tower, its class in
\(K^\times/K^{\times5}\) would span the same line as \(\epsilon_5\), by
elementary Kummer theory. Complex conjugation fixes the class of \(U\)
by reindexing \(k\mapsto-k\), and negates the class of \(\epsilon_5\) in
additive notation. The two lines thus have opposite eigenvalues, which
proves \(\kappa_5\ne0\).

For either auxiliary prime, \(\kappa\ne0\) and the scalar in
\eqref{g:factor} is nonzero in \(\Q_\ell\), even when its first few
reductions vanish. Restriction to the finite-index subgroup
\(G_{E,\infty}\) preserves nonvanishing because the target \(\Z_\ell\)
is torsion-free.

\lead{Separation by weight}
On the Galois group fixing \(F_\infty\) the restriction of each of these
homomorphisms is therefore nonzero. Conjugation of its argument by an
element fixing \(\xi\) with cyclotomic character \(\chi_\ell\)
multiplies the value by \(\chi_\ell^n\). For every array the Kummer
exponent acquires the factor \(\chi_\ell\), while reindexing \(k\)
contributes the remaining factor \(\chi_\ell^{n-1}\). Coprimality of the
conductors gives an element for which \(\chi_\ell\) has infinite order,
so its action separates distinct weights. In particular the two-level
homomorphisms for different odd weights are linearly independent over
\(\Q_\ell\). Their vector image is compact, hence a closed
\(\Z_\ell\)-submodule, and spans the ambient space. It therefore
contains an open lattice, a property preserved under restriction to
subgroups of finite index. This proves the assertion for the zeta
family.

\subsection{The other character components}\label{characters}
The treatment of nontrivial character components serves both
Theorem~\ref{main}(ii) and the extension to arbitrary conductors in
Part~IV. We use the cyclotomic regulator formulas of Huber and
Wildeshaus \jc[Corollaries~9.6--9.7 and Theorem~B.4.8]{HW} in negative
Hodge weight, where the correction \jc{HWC} leaves them unchanged. To
identify the moments at the auxiliary prime, including at two, we spell
out the normalization.

Let \(f_\psi\) be a nontrivial conductor as in Lemma~\ref{gauss} and let
\(\zeta\) have order \(f_\psi\). For \(a\) a unit modulo \(f_\psi\) the
cyclotomic class \(\varepsilon_n(\zeta^a)\) in \(H^1_{\rm
M}(\Q(\zeta),\Q(n))\) has real regulator coordinates
\[
       \Li_n(\sigma\zeta^a)\pmod{(2\pi i)^n\mathbb R}
             \qquad(\sigma\colon\Q(\zeta)\hookrightarrow\C).
\]
For \(n\ge2\) the series \(\Li_n(z)=\sum_{j\ge1}z^j/j^n\) converges
throughout the closed unit disk. With \(e=n-1\), the \(\ell\)-adic
regulator over the cyclotomic tower is represented by the compatible
classes
\[
 \frac{1}{f_\psi^e e!}
       \left(\sum_{\gamma^N=\zeta^a}
                    [1-\gamma]\otimes(\gamma^{f_\psi})^{\otimes e}\right)_N .
\]
After passing to rational \(\ell\)-adic coefficients, we apply the
scalar in this formula and substitute
\(\gamma=\epsilon_N^{-k}\zeta^{a/N}\). In the basis
\(\epsilon_N^{\otimes e}\) the tensor factor has coefficient
\((-kf_\psi)^e\), so the term \(k=0\) vanishes. The resulting Kummer
homomorphism is \(1/e!\) times our moment for the single index \(a\) at
this conductor.

To deduce independence after extending scalars, we use the injectivity
of the rational \(\ell\)-adic regulator after tensoring with
\(\Q_\ell\). Theorem~B.4.8 cited above gives this injectivity for
\(n>1\), including \(\ell=2\). One can work with integers localized at
the primes in the construction and then inflate to the field. By
inflation--restriction, the kernel of restriction to the cyclotomic
tower is the first cohomology of its abelian Galois group acting by the
\(n\)th cyclotomic power. Choose a group element whose character power
differs from one. Evaluating a cocycle on its product with any other
element in both orders expresses the cocycle as a coboundary. On the
tower the twist is trivial, so restriction to the further finite
extension \(F_\infty\) is injective on these rational homomorphisms.

To test the class weighted by \(\psi^{-1}(a)\), extend the real
regulator complex-linearly and use one embedding of the base field. In
the real quotient above we take the real part for odd \(n\) and the
imaginary part for even \(n\), before extension of scalars. Pairing
\(a,-a\) and using \(\psi(-1)=(-1)^{n-1}\) gives, up to a nonzero
scalar,
\[
 \sum_a\psi^{-1}(a)\Li_n(\zeta^a)
       =\mathfrak g(\psi^{-1})\sum_{j\ge1}\frac{\psi(j)}{j^n}\ne0.
\]
Absolute convergence of the Euler product gives nonvanishing at every
embedding of the character values, hence over their number field.
Injectivity therefore supplies nonvanishing for every corresponding
\(\ell\)-adic character component.

At fixed weight, conjugating the argument by a lift fixing
\(\mu_{\ell^\infty}\) and sending \(\xi\) to \(\xi^u\) replaces the
individual index \(a\) by \(u^{-1}a\) in the Kummer evaluation. The
character sums thus belong to distinct eigenspaces, with the two-level
sum in the trivial one when present. The rational basis therefore
retains this independence, and separation by weight followed by the open
lattice argument proves Proposition~\ref{nonzero}.

\subsection{The arithmetic action on the full group}\label{action}
For each nonzero sheet \(k\), the product \(D_{i,k,N}\) is congruent to
one at \(p\). Indeed \(\xi\equiv1\) and \(1-\epsilon_N^{-k}\) is a unit,
so the zero sum of the array applies. Let \(D^*_{i,k,N}\) be its unique
\(N\)th root congruent to one there. For an element \(\sigma\in
G_E=\operatorname{Gal}(\Qa/E)\) write \(\chi=\chi_\ell(\sigma)\) and
define the exponents by
\[
 \sigma D^*_{i,k,N}=\epsilon_N^{b_{i,k}(\sigma)}D^*_{i,\chi k,N},
 \qquad S_{i,N}(\sigma)=\sum_{k\ne0}(-k)^{e_i} b_{i,k}(\sigma).
\]
The product of the starred roots over the lifts of \(k\), raised to the
\(\ell\)th power, equals the starred root at \(k\) by uniqueness. This
proves compatibility and extends \(S_i\) continuously to \(G_E\).
Computing the action of \(\sigma\gamma\) on the chosen roots in the two
orders gives
\[
 S_i(\sigma\gamma)=\chi_\ell(\sigma)S_i(\gamma)
                    +\chi_\ell(\gamma)^{-e_i}S_i(\sigma).
\]
Fix the positive integer \(C\) used to clear denominators in
Section~\ref{slot}. The affine transformations
\begin{equation}\label{affine}
 y_i\longmapsto b_i(\sigma)+\chi^{n_i} y_i,\qquad
 b_i(\sigma)=-\frac{C}{e_i!}\chi^{e_i} S_i(\sigma)
\end{equation}
form an action on \(\Z_\ell^\rho\), since \(C\) is divisible by each
\(e_i!\). On \(G_{E,\infty}\) they contain a full lattice of
translations by Proposition~\ref{nonzero}. We will derive the sign and
powers of \(\chi\) from the finite label frames in
Section~\ref{markings}.

\section{The two centers and their Taylor data}\label{centers}
Fix a positive integer \(R\) and consider the equations at the common
algebraic point and along the arc. We write \(j_l\) for truncation to a
jet of length \(l\), that is, reduction modulo the \(l\)th power of the
maximal ideal. At the common point we evaluate the variables entering
the coefficients by embeddings at both places. On the arc we specialize
a series parameter at \(p\).

\subsection{Constructing the arc}
For the cyclotomic level fixed above we use the notation
\[
   \alpha_*=1-\xi,\quad L(T)=\Phi_q(1-T),\quad
   G(T)=L(T)^R,\quad P=p^{f-1},\quad m_a=p^{v_p(a)}\le P .
\]
The polynomial \(L\) is monic and Eisenstein at \(p\), of degree
\(\varphi(q)\), with \(L(0)=p\). For each index \(a\) choose a
polynomial \(P_a\in\Z[T]\) satisfying
\begin{equation}\label{arcpol}
 T_a(T)=T^{m_a}P_a(T),\qquad D_a(T)=1-T_a(T),\qquad
 D_a(\alpha_*)=\xi^a,\quad p\nmid P_a(0).
\end{equation}
Indeed \(1-\xi^a\) has valuation \(m_a\) in units of the uniformizer
\(\alpha_*\), and \(\alpha_*\) is a unit outside the unique prime over
\(p\). Thus \((1-\xi^a)/\alpha_*^{m_a}\) belongs to
\(\Z[\xi]=\Z[\alpha_*]\) and is a unit at that prime. For
\(p=2,\ q=4,\ \xi=i\) the following three polynomials give explicit
choices
\[
        T_1=T,\qquad T_2=T^2(1-T),\qquad T_3=T(1-T).
\]
At \(T=1-i\) the three values are \(1-i,2,1+i\). To interpolate the
logarithms and weighted primitives, we introduce the functions
\[
 Y_a(T)=\log D_a(T),\qquad
 \B_i(T)=\sum_a w_{ia}B_{n_i}(T_a(T)).
\]
These series at zero have rational coefficients and converge on the open
\(p\)-adic unit disk. At the chosen cyclotomic point these series
satisfy \(\B_i(\alpha_*)=A_i\) and \(Y_a(\alpha_*)=0\).

\begin{lem}[Interpolation at the conjugate centers]\label{rational}
There are polynomials \(Y_a^*,\B_i^*\in\Q[T]\) such that at every root
\(\beta\) of \(L\) one has
\begin{equation}\label{interp}
     j_R Y_a=j_R Y_a^*,\qquad
     j_R(\B_i-\B_i(\beta))=j_R\B_i^*
\end{equation}
over \(\overline{\Q}_p\). At a complex root the same polynomials give
the jets of the local logarithm \(\log(D_a(T)/D_a(\beta))\) and of the
primitive, zero at \(\beta\), of
\[
  \sum_a w_{ia}\frac{(-\log(D_a(T)/D_a(\beta)))^{e_i}}{e_i!}
                        \frac{\mathrm d T_a}{T_a},
\]
respectively.
\end{lem}
\begin{proof}
All \(D_a(\beta)\) are nonidentity roots of unity of \(p\)-power order,
so their \(p\)-adic logarithms vanish. The positive Taylor coefficients
are obtained from \(\dd D_a/D_a\) and the displayed differential by
integration with the given initial conditions. They are algebraic and
equivariant under the full cyclotomic group. Uniqueness in Hermite
interpolation with multiplicity \(R\) gives rational polynomials, and
the same recursions give the complex assertion.
\end{proof}

Use \(T=t^b,\ t_*^b=\alpha_*\) with a positive integer \(b\) chosen in
Section~\ref{choices}. With \(V_a=P_a/P_a(0)\) introduce independent
torus coordinates
\[
             t,\ u,\ h,\ (d_a,v_a)_{a\in\A},
\]
and the graph ideal
\begin{equation}\label{graph}
 \mI=(h-1-uT^P,\ (d_a-D_a(T),v_a-V_a(T))_{a\in\A}).
\end{equation}
Both centers lie on \eqref{graph}, with \(t=t_*\) at the common point
and \(t\) small on the arc. We take jets in the independent coordinates
before passing to the graph. In the one-value argument a further
coordinate \(x\) will be added. Write \(E\) for a fixed number field
containing \(\xi,t_*\), all fixed algebraic coordinates and the ground
field of the Tate preparations used below. We fix an embedding of \(E\)
at infinity and allow the constants to depend on the valuations and
heights of the fixed coordinates. We sample the level-dependent radicals
over \(E\).

\subsection{Division at all roots}
If \(\mathcal P\) is a rational polynomial with \(\mathcal
P(A_1,\ldots,A_\rho)=0\), then
\begin{equation}\label{arcdivision}
                \frac{\mathcal P(\B-\B^*)}{G}
\end{equation}
has no pole at any root of \(L\) in the open \(p\)-adic disk. Here
\(\B-\B^*\) denotes the tuple of differences. Indeed \(\Q_p(\xi)/\Q_p\)
has the full cyclotomic Galois group by the Eisenstein property. Thus
the constant jets at all the roots satisfy this same polynomial
relation, by \eqref{interp}. This step uses no global algebraicity of
any individual \(A_i\).

\begin{lem}[Bounds for coefficients]\label{div}
Consider \eqref{arcdivision}, the quotients \((Y_a^j-(Y_a^*)^j)/G\),
\(1\le j<n_i\), their undivided constituents and fixed rational
polynomial combinations of these series. The same assertion applies if
series with bounded integer coefficients are added to the constituents
and a numerator vanishing through order \(R-1\) at every root is divided
by \(G\). After a fixed integer scaling their coefficients \(a_l\)
satisfy for every prime \(q'\)
\[
  \log^+|a_l|\ll l+1,\qquad
  v_{q'}(a_l)\ge-C_1\lfloor\log_{q'}\max(1,l)\rfloor,
             \qquad v_{q'}(a_l)\ge0\quad(l<q').
\]
\end{lem}
\begin{proof}
The \(i\)th coefficients of \(B_n\) use at most \(n-1\) logarithm
denominators, one integration denominator and the fixed factor
\((n-1)!\). Integral substitution with zero constant and finite products
give the asserted logarithmic bounds before division, after clearing
fixed constants. For \(q'\ne p\), \(G(0)=p^R\) is a unit, so division
preserves the bounds. At \(p\) the numerators vanish to the stated
orders at all roots. At a root \(\beta\) write
\(f(T)=\sum_{l\ge0}b_lT^l\) with \(f(\beta)=0\) and factor each
difference \(T^l-\beta^l\) to obtain
\[
 \frac{f(T)}{T-\beta}
 =\sum_{l\ge1}b_l\frac{T^l-\beta^l}{T-\beta}
 =\sum_{i\ge0}\left(\sum_{j\ge0} b_{i+1+j}\beta^j\right)T^i .
\]
Indeed \(i+1+j\le(i+1)(j+1)\), so the valuation of each inner term is at
least \(-C_2\log_p(i+1)+jv_p(\beta)-C_2\log_p(j+1)-O(1)\), where the
logarithms are real. Since \(v_p(\beta)>0\), the inner sum converges and
its valuation is at least \(-C_2\log_p(i+1)-O(1)\), uniformly in \(i\).
We repeat this division at each root according to its multiplicity, then
increase the fixed scale to clear the first \(p\) coefficients and
enlarge \(C_1\). Positive complex radii of convergence at zero give the
archimedean bound.
\end{proof}

\section{Eliminating the lower polylogarithm values}\label{g:primitive}
For an analytic logarithm \(Y\) of \(d\), or such a logarithm shifted by
a constant, put
\[
    \Psi_n(d,Y)=\sum_{s=1}^{n}
              \frac{(-Y)^{n-s}}{(n-s)!}\Li_s(d).
\]
Only the differential relation \(\dd Y=\dd d/d\) is needed in the
following calculation. We write \(\mathrm d\) for differentiation,
reserving \(d\) for its argument.
\begin{lem}[A primitive with only one integration constant]\label{g:remove}
For compatible branches the polylogarithms in this combination satisfy
the differential identity
\[
       \mathrm d\Psi_n(d,Y)=
         -\frac{(-Y)^{n-1}}{(n-1)!}\,\mathrm d\log(1-d).
\]
On the complex branch near \(d=1\) with \(Y=\log d\) based at \(1\) and
continuation from \(0<d<1\), one has
\[
                 \Psi_n(d,\log d)=\zeta(n)-B_n(1-d).
\]
At \(d=\xi^a\) take \(Y=\log(d/\xi^a)\) based there, so that \(\Psi_n\)
differs from its value at \(\xi^a\) by a function vanishing to order at
least \(n\). Every Taylor coefficient of positive degree belongs to
\(\Q(\xi)\).
\end{lem}
\begin{proof}
On differentiation the contribution of each positive power of \(-Y\)
cancels the one from the next polylogarithm, leaving only the derivative
of \(\Li_1(d)=-\log(1-d)\). At \(1\) all terms with \(s<n\) vanish in
the limit, including the logarithmic one, along the real interval. The
differential has a removable singularity there for \(n\ge2\). At
\(\xi^a\ne1\) the local logarithm has zero constant coefficient, and the
differential gives the stated order and field of definition.
\end{proof}
The logarithm in the final assertion vanishes at the specified root. On
the arc the use of \(Y_a=\log D_a\) based at \(1\) causes the constant
term \(\zeta(n_i)\) to disappear from the weighted sum, by \(\sum_a
w_{ia}=0\).

\subsection{A polynomial input for one factor}\label{slot}
Write \(\tau=2\pi i\) and consider a single factor of type \(i\),
temporarily abbreviating the weight by \(n=n_i,\ w_a=w_{ia}\). All
formal logarithms \(Z_b\) have center \(\log b/\tau\), with \(Z_a\)
abbreviating the coordinate belonging to \(d_a\). Use \(r_i=R+n_i\), and
in the next two formulas abbreviate \(r_i\) to \(r\). Determine the
rational coefficients \(\lambda_j\), \(0\le j<r\), by the system
\begin{equation}\label{g:moments}
      \sum_{j=0}^{r-1}\lambda_j j^l=R!\,\ind_{l=R}
                         \qquad(0\le l<r).
\end{equation}
The matrix is an invertible Vandermonde matrix with the convention
\(0^0=1\). The identities express the \(R\)th derivative at zero on
polynomials of degree \(<r\) as a linear combination of evaluations at
the given nodes. With the notation \(b_{i,l}=\sum_j\lambda_j
j^{R+l}/(R+l)!\), the moment equations give \(b_{i,0}=1\) and
\(b_{i,1}=\cdots=b_{i,n-1}=0\). These vanishing moments remove every
higher term that still involves a polylogarithm of positive order.

In a separate copy for each \(a\), let \(U_a\) be a formal variable with
the same center as \(Z_a\). The input is a tuple of polynomials in
\(U_a\) of degree at most \(n-1\), one per \(a\), of offset \(R+1\). The
offset assigns index \(R+1+l\) to a centered monomial of degree \(l\).
The following operations produce a polynomial in the ordinary logarithm
variables. For \(1\le s'\le n\), apply the first operator to the input
polynomial and substitute \(U_a=Z_a\). Multiply the result by the Taylor
polynomial of the second expression through degree \(R+s'-1\) in the
normalized logarithms.
\begin{equation}\label{ops}
  \frac{(-1)^{n-s'}}{(n-1)!}\partial_{U_a}^{s'-1},\qquad
 Cw_a\tau^{-R-s'}\sum_{j=0}^{r-1}
                      \lambda_j\Li_{R+s'}(d_a h^j).
\end{equation}
Write \(\UU_i\) for the sum of the maps obtained in this way. Choose a
common positive integer \(C\) making all the coefficients and all their
monodromy operations integral, clearing also \((R+s'-1)!\) in each
summand. For each order \(R\) the integer \(C\) depends only on the
fixed data. The derivative in each summand has order \(s'-1\), equal to
the difference \((R+s')-(R+1)\) in \lref{8602}{8648}{the extension
formula}.

The arithmetic input \(E_i=(U_a^{e_i})_a\) takes the following centered
form at the common complex point
\[
       E_i^\circ=((U_a-\theta_a)^{e_i})_a,\qquad
       \theta_a=\log(\xi^a)/\tau\in\Q .
\]
Section~\ref{markings} derives this change of coordinates and explains
why the arc center uses \(E_i\). Denote the chosen input by
\(E_i^\natural\), and put \(z=\log h\), equal to \(\log(1+uT^P)\) on the
graph. In the common calculation use \(Y_a=\log(d_a/\xi^a)\), and on the
arc \(Y_a=\log d_a\) based at one. For the weighted primitive, its
constant and the remaining terms, write
\begin{align}
 \Psi_i&=\sum_a w_{ia}\Psi_{n_i}(d_a,Y_a),&
 \kappa_i&=\sum_a w_{ia}\Li_{n_i}^{\C}(\xi^a),\label{kap}\\
 H_i&=\sum_a w_{ia}\sum_{s'=1}^{n_i}
       \frac{(-Y_a)^{n_i-s'}}{(n_i-s')!}
       \sum_{l\ge n_i} b_{i,l}z^l\Li_{s'-l}(d_a).\label{tails}
\end{align}
The coefficients \(b_{i,l}\) were defined after \eqref{g:moments}, and
the common calculation uses the complex continuation in \eqref{kap}.

\begin{lem}[The one-factor computation]\label{factor}
At each of the two centers the resulting action satisfies
\begin{equation}\label{factoract}
 j_R\UU_i E_i^\natural
       =j_R\left(C\tau^{-r_i} z^R(\Psi_i+H_i)\right).
\end{equation}
On the graph at the common center, \(j_R\Psi_i=j_R(\kappa_i-\B_i^*)\),
while on the arc \(\Psi_i=-\B_i\). When \(h=1\) in the center, the full
polynomial \(\UU_i E_i^\natural\) is divisible by \(Z_h^R\). At the
common center with this replacement it equals \(C\tau^{-n_i}\kappa_i
Z_h^R\).
\end{lem}
\begin{proof}
At orders below \(R\) each Taylor multiplier in \eqref{ops} can be
replaced by its full germ. Expanding in \(z\) with the operator
\(d_a\partial_{d_a}\) and applying \eqref{g:moments} leaves the term of
degree \(R\) followed by terms of degrees at least \(R+n_i\). The
differentiated input supplies the factor
\((-Y_a/\tau)^{n_i-s'}/(n_i-s')!\), giving \eqref{factoract} whenever
\(|z|\) is sufficiently small relative to each \(|1-d_a|\).
Section~\ref{energy} verifies this condition at both centers. The
assertions on the graph follow from Lemmas~\ref{rational}
and~\ref{g:remove}. When \(h=1\) at the center, the Taylor multiplier
itself is divisible by \(Z_h^R\) for each \(a,s'\) after summing in
\(j\). In the common case the differentiated input is centered of degree
\(n_i-s'\). The truncated product is therefore the full Taylor
polynomial through degree \(r_i-1\) of the germ in \eqref{factoract}.
The terms of \(H_i\) start at degree \(n_i\) in \(z\), while each
summand of \(\Psi_i\) agrees with its constant through all degrees below
\(n_i\).
\end{proof}

\begin{lem}[Polynomial identity for a sheet change]\label{g:shear}
On the input \(cZ_a^{n-1}\), a common increment on sheet \(k\) for every
\(j\) in one block adds to the first output the polynomial
\[
        \frac{Cw_a c}{(n-1)!}\,(-k)^{n-1} Z_h^R .
\]
In particular the term on sheet \(k=0\) vanishes for every input of this
form.
\end{lem}
\begin{proof}
By the shear formula in \lref{8757}{8782}{Lemma~9.4}, the sum of the
monodromy polynomials for a fixed \(s\), omitting the differentiated
input and \(Cw_a\), is
\[
 \sum_j\lambda_j\frac{(Z_a+jZ_h-k)^{R+s-1}}{(R+s-1)!}
      =Z_h^R\frac{(Z_a-k)^{s-1}}{(s-1)!}.
\]
The last equality follows by applying \eqref{g:moments} to a polynomial
of degree \(<r\). After multiplication by \(c(-Z_a)^{n-s}/(n-s)!\) and
summation over \(s\), the binomial theorem gives the claimed increment.
\end{proof}
Here and in that identity the input variable is identified with \(Z_a\)
after differentiation. The identity is integral as a polynomial in the
sheet index after the fixed scaling by \(C\).

\subsection{Analytic functions used in the auxiliary equations}\label{hats}
We now express the rational tails in a form suitable for the second
transport. Define \(\widehat H_i(Y)\) by using \(z=\log(1+uT^P)\) in
\eqref{tails}, leaving \(d_a,v_a\) independent, and making the
substitutions
\[
 \Li_{s'-l}(d_a)\rightsquigarrow
       \frac{E_{l-s'}(d_a)}{(T^{m_a}P_a(0)v_a)^{l-s'+1}},\qquad E_0(X)=X,
\]
\[
 E_{j+1}(X)=X((1-X)E_j'(X)+(j+1)E_j(X)).
\]
In this recurrence \(E_j(X)\) denotes a numerator polynomial, and the
substitution is exact on the graph. Since \(z^l\) contains \(T^{Pl}\)
and \(Pl-m_a(l-s'+1)\ge0\), the expansion introduces no pole in \(T\).
Using the interpolating polynomials in the first expression and the
series \(Y_a(T)\) in the second, we set
\begin{equation}\label{gi}
      g_i=C(\widehat H_i(Y^*)-\B_i^*),\qquad
      g_i'=C(\widehat H_i(Y)-\B_i^*).
\end{equation}
Consequently \((g'_i-g_i)/G\) is a sum of products of the divided series
of Lemma~\ref{div} with the same analytic coefficients. The convergence
and bounds needed for coding these products are given in
Section~\ref{code}.

\section{The construction for a single value}\label{onecase}
Suppose that the sum \(A=A_1\) for the two-level array of odd weight
\(n\) is algebraic. The one-factor operations \eqref{ops} suffice to
construct the two equations and compute their ranks. Part~III supplies
the comparisons that transfer these calculations to the two places above
\(p\).

\subsection{A constant jet at the assumed algebraic value}
Adjoin an independent variable \(x\) and use \(x_*=1+p^{M_0}A\), with
\(M_0\) a sufficiently large integer. The number \(A\) belongs to
\(\Q_p\) by \eqref{g:combination}. Let \(f_x\in\Z[x]\) be the primitive
minimal polynomial of \(x_*\), and include \(x_*\) in \(E\). We can
prescribe a series \(X(T)\in1+T\Z[[T]]\) with bounded coefficients
having constant jet \(x_*\) modulo \(G\) at \(p\). Indeed in \(\mathcal
R=\Z_p[T]/G\) the element \(T\) is topologically nilpotent and
invertible after inverting \(p\). Choose \(M_0\) so that
\(x_*\equiv1\bmod p\) and \(p^{M_0}A/T\in\mathcal R\). Expand this
element in powers of \(T\) by reducing repeatedly modulo \(T\), taking
representatives from \(0,\ldots,p^R-1\) since \(\mathcal R/T\mathcal
R=\Z_p/p^R\). Multiplying this series by \(T\) and adding one gives the
prescribed jets by equality in the complete ring.

We take \(x=x_*\) at the common center and \(x=X(T)\) on the arc, with
respective ideals
\[
 I=\mI+(f_x(x)),\qquad
 I'=\mI+(x-X(T),f_x(x)-f_x(X(T))).
\]
The last generator will allow a direct comparison of the two lists. Both
quotients have just \(t,u\) as free coordinates, since
\(f'_x(x_*)\ne0\). The series
\[
       f_x(X)/G,\qquad
       (\B_1-\B_1^*-p^{-M_0}(X-1))/G
\]
meet Lemma~\ref{div}, by the prescribed constant jet.

\subsection{Two outputs}
Write \(r=R+n\) and take one primary extension with input \(c_0
E_1^\natural\) and two polynomial outputs, applying \eqref{ops} only to
the first. After adding the outputs of a separate auxiliary extension,
require the totals to be
\begin{equation}\label{twotot}
                        c_1 Z_h^R,\qquad c_0 Z_h^r.
\end{equation}
Reading the coefficients from the totals gives a convenient description
of the required vector, including its input. It is the combination with
coefficients \(c_0,c_1\) of the constant and linear terms of
\[
                \vct(y)=(E_1^\natural,\ yZ_h^R,\ Z_h^r).
\]
In the arithmetic basis the input is \(E_1\), and on the arc we impose
the additional restriction \(c_1=0\).

With \(a(x)=p^{-M_0}(x-1)\), the two rows defining the auxiliary lists
at the common point and on the arc are respectively
\begin{align}
 \drow&=(z^n,\ Ca(x)-g_1),\label{onerow}\\
 \drow'&=(z^n,\ Ca(x)-g'_1+C(\B_1-\B_1^*-a(X))).\label{onearow}
\end{align}
Throughout the auxiliary construction the logarithm is given by
\(z=\log(1+uT^P)\). Subscripts on the row \(\drow\) denote output
positions, independently of the node weights in \eqref{g:moments}. Every
entry of \((\drow'-\drow)/G\) has the divided form specified in
Section~\ref{hats}. Use the ideal generators in each position and the
column \((-\lambda_2,\lambda_1)^{\rm t}\), or its primed version.
Multiply each column by every monomial of total degree less than \(R\)
in the independent graph variables. The resulting jet span is exactly
the kernel of the row in the quotient by the ideal, because
\(\lambda_1=z^n\) is a unit in the local ring at either nonzero center.
The columns themselves require no inverse of \(z\).

On passing to the quotient by the graph, the first \(R\) steps of the
primary test use the jets of
\[
 \left(\tau^{-R}z^R c_1+C\tau^{-r}z^R(\Psi_1+H_1)c_0,\
                                      \tau^{-r}z^r c_0\right).
\]
At the common point the row in \eqref{onerow} applied to these germs
yields through order \(R-1\)
\begin{equation}\label{onejet}
       \tau^{-r}z^r
       \left(\tau^n c_1+C(\kappa_1+a(x_*))c_0\right).
\end{equation}
Thus exactly one condition remains, even if the coefficient of \(c_0\)
is zero. At the arc point the second row gives \(\tau^{-R}z^r c_1\),
which vanishes identically under the additional restriction \(c_1=0\).

Above step \(R\) the ordinary auxiliary inputs vanish, so the second
total recovers \(c_0\) at the common point. Removing the input lift from
the first total then recovers \(c_1\). The inverses cost at most
\(\exp(O(k^s))\) for \(|u|=\exp(-k^s)\) at infinity. On the two flags
where one can set \(h=1\) in the center, Lemma~\ref{factor} absorbs the
first lift in the change \(c_1\mapsto c_1+C\tau^{-n}\kappa_1c_0\). The
resulting indices are \(R,r\), and the \(c_0\) line on the arc has index
at least \(R\) on both flags. Finally Lemma~\ref{g:shear} gives the
translation in \eqref{affine}, and the zero sheet makes no contribution.
The arithmetic justification of this last assertion is in
Section~\ref{markings}.

\lead{How to read the single-value proof}
In the length and transport arguments take \(d=2\) retained
coefficients, \(o=2\) outputs, \(m=1,\ H=R,\ w_*=n\), \(s_0=n,\ s_1=0\),
with \(e(c_0,c_1)=c_1\). With the preceding ideals and rows, the primary
frame is the ordinary frame of \lref{8602}{8648}{Section~9} augmented by
a second pure output. We can therefore pass directly from this section
to the length argument, omitting Sections~\ref{poly}--\ref{sectorrow}.
With this choice the estimate in Section~\ref{shortsection} becomes
\(\eta(R+n)\le201n\), contradicting the lower bound for \(\eta\) in
Part~III when \(R\) is large.

In the notation for the general construction, \(\calD=\{0,1\}\) and
\(w(0)=0,\ w(1)=n,\ \Sigma=n\). The map on the retained coefficients
then takes the form \(V(\cc)=c_0\vct(0)+c_1(\vct(1)-\vct(0))\). The
matrix on the retained coefficients, apart from its scalar factor, is
\[
          \RR(\sigma)=
          \begin{pmatrix}1&0\\ b_1(\sigma)&\chi^n\end{pmatrix},
 \qquad b_1(\sigma)=-\frac{C\chi^{n-1}}{(n-1)!}S_1(\sigma).
\]
The two pure coefficients give an integral left inverse to \(V\) on the
arithmetic lattice. At infinity the denominators introduced by centering
the input divide \(q^{n-1}\), prime to \(\ell\). Thus the rational
subspace there gives exactly the same pivot description modulo
\(\ell^\nu\), using its intersection lattice.

\begin{example}[The next odd value at two]
In the case \(p=2,n=5\), the three indices in the order \(a=1,2,3\) have
weights \((1,-2,1)\). The algebraicity assumption of
Section~\ref{onecase} concerns the number \(A=-15Z_2(5)/8\). The input
consists of fourth powers, and \eqref{g:factor} gives the following
multiplier on \(\kappa\)
\[
          (2^{-4}-1)(2^{-4}-2)=465/256.
\]
It is divisible by five in \(\Z_5\), so testing just the first five
sheets of the \emph{weighted} moment would give zero. The nonvanishing
of \(\kappa\) in the inverse limit is what matters. Even after
restriction to the chosen number field, the moment is nonzero and hence
detected at a finite depth. Once \(R\) is fixed, that depth and the
valuation of \(C/24\) are constant in the comparison scale. The bound
obtained in this example is \(\eta(R+5)\le1005\).
\end{example}

\divisionhead{Part II}{Products and lengths of solutions}

\section{A polynomial relation and the retained coefficients}\label{poly}
For Theorem~\ref{main}, suppose \(\mathcal P(A_1,\ldots,A_\rho)=0\) for
a nonconstant \(\mathcal P\in\Q[Y_1,\ldots,Y_\rho]\). Since the relation
supplies the equation directly, we omit the point \(x_*\) and coordinate
\(x\) and take both ideals \(I,I'\) equal to \(\mI\). We rescale the
variables and assign weights to the monomials by setting
\[
     F(\yy)=\mathcal P(-\yy/C)=
           \sum_{\alpha\in\mathcal P_0} F_\alpha\yy^\alpha,
       \qquad m=\deg F,\quad H=mR,\quad
       w(\alpha)=\sum_i n_i\alpha_i .
\]
Denote the support by \(\mathcal P_0\) and use the componentwise order
on multi-indices to define
\begin{equation}\label{downset}
  w_*=\max_{\alpha\in\mathcal P_0}w(\alpha),\quad r=H+w_*,
  \quad \calD=\{\delta\colon 0\le\delta\le\alpha
                     \text{ for some }\alpha\in\mathcal P_0\},
   \quad d=|\calD|.
\end{equation}
These sets, \(m,d\) and \(w_*\) are independent of \(R\), though \(C\)
need not be. Of the \(d\) coefficients \(c_\delta\) that we retain, the
map \(e\) discards \(c_0\). We seek a large kernel for \(e\) at each of
\(d\) places above \(p\).

\subsection{Spaces of polynomials}\label{sectors}
For each \(\alpha\) make a list \(I_\alpha\) of \(|\alpha|\) distinct
positions, \(\alpha_i\) of type \(i\). Denote the type of \(j\) by
\(i(j)\), and for \(J\subset I_\alpha\) put \(w(J)=\sum_{j\in
J}n_{i(j)}\). Each pair \(\sigma=(\alpha,J)\) indexes a direct summand,
which we call a sector. Write \(\calS\) for the set of sectors and
\(o=|\calS|\). Positions in \(J\) will be occupied by fixed powers of
\(Z_h\). Each of the other positions can still be an input or can
contribute a polynomial to the output.

Write \(O_{\rm pol}\) for the polynomial space in all ordinary
normalized logarithms through degree \(D_{\rm out}\ge r\), enlarged in
Section~\ref{choices} for the auxiliary expressions. For the input of
type \(i\) take \(\mathcal I_i=\bigoplus_{a\in\A}\Q[U_a]_{\le e_i}\),
using separate copies of the \(U_a\) in different positions with the
centers of Section~\ref{slot}. For each choice of \(L\subset
I_\alpha\setminus J\) take the polynomial space
\begin{equation}\label{block}
 \Q[\mathbf Z]_{\le D_{\rm out}-\sum_{j\in L}r_{i(j)}}\otimes
                  \bigotimes_{j\in L}\mathcal I_{i(j)} .
\end{equation}
In the direct sum over \(L\) the only pure output comes from
\(L=\varnothing\). Assign a monomial of ordinary degree \(l\) and
private degrees \(l_j\) index
\[
                         l+\sum_{j\in L}(R+1+l_j).
\]
The integral lattice is the monomial lattice on each summand. A marker
of \(200\) times the index will be used on all these spaces. In
particular the pure output markers match those on the auxiliary side.
All degrees here remain fixed as \(k\) tends to infinity.

A map \(\UU_j\) on this sector is zero if \(j\notin L\). Otherwise apply
\(\UU_{i(j)}\) to its private input, multiply the result into the
ordinary polynomial and remove \(j\) from \(L\). Subscripts denoting a
position in a sector will always refer to this extended map. Each term
on an input of degree \(l_j\) has ordinary output degree at most
\(R+l_j\), since the multiplier has degree at most \(R+s'-1\) and the
derivative order is \(s'-1\). Thus the target fits in \eqref{block} and
the index drops by at least one. The maps square to zero and commute,
since differentiation acts on the indicated private input only. The same
assertions hold between any of these maps and a map with its multiplier
differentiated in the center, with zero compositions at the same
position.

Let \(g_0\) center the monomials of \eqref{block} in all variables. The
primary frame and its inverse are
\begin{equation}\label{multiframe}
         g=\prod_{j\notin J}(1-\UU_j)\,g_0,\qquad
         g^{-1}=g_0^{-1}\prod_{j\notin J}(1+\UU_j).
\end{equation}
A step of index \(l\) is spanned by the columns of index at least \(l\).
This formula defines a single change of basis, with the tensor notation
in \eqref{block} specifying the polynomial variables and their lattice.

\begin{lem}[Connection and monodromy]\label{contact}
In a basis ordered by degree, the frame \eqref{multiframe} is unipotent.
All nonzero entries of \(g^{-1}\dd g\) lower the index by one and are
fixed linear combinations of logarithmic differentials of the
coordinates and of \(1-d_a h^j\) from \eqref{ops}. A positive circuit on
a given sheet acts by the product over positions of the corresponding
integral shears of \lref{8757}{8782}{Lemma~9.4}. A circuit about zero on
a series branch translates the ordinary and corresponding private
variables together.
\end{lem}
\begin{proof}
Since the operators at distinct positions commute, differentiation with
the formal variables held fixed gives
\[
            g^{-1}\dd g=g_0^{-1}\dd g_0-
                           \sum_j g_0^{-1}(\dd\UU_j)g_0 .
\]
The first term accounts for the ordinary change of center. In each
remaining summand the differentiated Taylor multiplier of order \(R+s'\)
is a centered polynomial homogeneous of degree \(R+s'-1\) times a
logarithmic differential. This follows by canceling successive
derivatives in the Taylor sum, as in \lref{8696}{8731}{Lemma~9.3}.
Centering in the private and ordinary variables agrees under
substitution. Consequently the output degree added to a centered
monomial is exactly \(R+s'-1+l_j-(s'-1)=R+l_j\) if the term survives.
This proves the index assertion, including the case of several
positions.

For a circuit the change of each Taylor polynomial is the negative of
the polynomial in the shear formula. Maps at the same position have
pairwise zero products, while maps at different positions commute. Thus
the circuit multiplies the frame on the left by the product of the
indicated shears. Translations act simultaneously on the input and
output variables because substitution commutes with the joint
translation. In particular the monodromy preserves the integral lattice
at every position. Modulo \(N\) each product of shears has order
dividing \(N\), since we can raise the commuting factors to that power
separately. The action on finite labels thus involves no division by a
nonunit, even when \(\ell\) divides a factorial.
\end{proof}

\subsection{A subspace with an integral left inverse}\label{basis}
Let \(h_\alpha=r-w(\alpha)-R|\alpha|\ge0\) denote the remaining exponent
and introduce a formal parameter \(\yy=(y_1,\ldots,y_\rho)\). In sector
\(\sigma=(\alpha,J)\) take the vector
\begin{equation}\label{vector}
 \vct_{\sigma}(\yy)=
 Z_h^{h_\alpha}\prod_{j\in J}Z_h^{r_{i(j)}}\,
 \prod_{j\in I_\alpha\setminus J}
          \big(E_{i(j)}^\natural+y_{i(j)}Z_h^R\big).
\end{equation}
In expanding a term, the positions using the private inputs are
precisely its set \(L\) in \eqref{block}. Multiplying the remaining
factors into the ordinary polynomial gives an ordinary degree which,
after addition of \(\sum_{j\in L}r_{i(j)}\), is at most \(r\). Define
\(\vct(\yy)\) by these entries in all sectors, and write
\[
        \vct(\yy)=\sum_{\delta\in\calD}\vct_\delta\yy^\delta,
      \qquad V(\cc)=\sum_{\delta\in\calD}c_\delta\vct_\delta .
\]
The primary vector, after adding the auxiliary outputs in the pure
positions alone, must equal \(V(\cc)\). At infinity we take
\(E_i^\natural=E_i^\circ\) at the common center, while the arc and the
arithmetic equations use \(E_i\).

Choose for each \(\delta\) a sector having exactly \(\delta_i\)
positions of type \(i\) outside \(J\), by starting with any
\(\alpha\ge\delta\). Its pure component in \eqref{vector} is
\(\yy^\delta Z_h^{r-w(\delta)}\), so the coefficient of
\(Z_h^{r-w(\delta)}\) in that total recovers \(c_\delta\). These
distinct pivots give an integral left inverse on the entire lattice in
arithmetic coordinates. A basis vector \(\vct_\delta\) is homogeneous of
index \(r-w(\delta)\) there. In common geometric coordinates it can have
terms of lower index, but its pivot is unchanged. Its denominators are
bounded powers of \(q\), prime to \(\ell\), because each \(\theta_a\) is
rational with denominator dividing \(q\). Consequently the induced
markers use the same indices on the intersection lattice. More
explicitly, clearing these denominators gives a sublattice of fixed
index prime to \(\ell\) in that lattice, by the pivot projection, and
gives the very same finite subgroup.

Any transformation sending the top input of every type \(i\) to itself
plus \(b_iZ_h^R\) acts as \(\yy\mapsto\yy+\mathbf b\) on \eqref{vector}.
A change of generator acts by a common \(\chi^{-r}\) accompanied by
\(y_i\mapsto\chi^{n_i}y_i\). Indeed the indices of the two terms in the
\(i\)th factor differ by \(n_i\). In particular the linearization of
\eqref{affine} is the matrix \(\RR(\sigma)\) on the retained
coefficients defined by
\begin{equation}\label{representation}
  \RR(\sigma)(\yy^\delta)_{\delta\in\calD}
   =\left(\prod_i(b_i(\sigma)+\chi^{n_i}y_i)^{\delta_i}
                                                    \right)_{\delta\in\calD}.
\end{equation}
The order ideal property of \(\calD\) makes this an integral
representation over \(\Z_\ell\) with unit determinant in
\(\Z_\ell^\times\). The same formula for \(\calD=\{0,1\}\) applies to
the two-coefficient construction in Section~\ref{onecase}.

\section{One condition for a polynomial of arbitrary degree}\label{sectorrow}
We construct the auxiliary columns for \eqref{vector} by computing the
pure component in each sector. For each sector write \(L_\sigma(\yy)\)
for the pure component after applying the inverse frame, viewed as a
Taylor germ in the ordinary coordinates. Thus it records the effect of
the primary vector before adding the auxiliary lifts. For \(1\le l\le
R\) all nonempty \(L\) in \eqref{block} have index at least \(R+1\). A
test at step \(l\) therefore uses only \(j_l L_\sigma\).

\begin{lem}[Product of the germs]\label{product}
After passage to the graph, through order \(R-1\) one has
\begin{equation}\label{sectorformula}
 L_{\alpha,J}(\yy)=
 \tau^{-r}z^{r-w(\alpha)+w(J)}
 \prod_{j\in I_\alpha\setminus J}
      \big(C(\Psi_{i(j)}+H_{i(j)})+\tau^{n_{i(j)}}y_{i(j)}\big).
\end{equation}
\end{lem}
\begin{proof}
In \eqref{multiframe} the only term taking the summand for \(L\) to the
pure position applies \(\UU_j\) once at each \(j\in L\). The degree
bound in \eqref{block} therefore gives the product of the individual
effects with the existing ordinary polynomial as the required germ. Use
Lemma~\ref{factor} in every position and set \(Z_h=z/\tau\) on the
graph. Each position outside \(J\) then contributes the common factor
\(\tau^{-r_{i(j)}}z^R\), and each position in \(J\) contributes
\((z/\tau)^{r_{i(j)}}\). The initial power of \(Z_h\) makes the exponent
of \(\tau\) equal to \(-r\) in every sector, as asserted in
\eqref{sectorformula}.
\end{proof}

\subsection{Two rows differing by a multiple of the vanishing polynomial}
With \(z=\log(1+uT^P)\) as throughout the auxiliary formulas, the row at
the common point has entries
\begin{equation}\label{mask}
     \lambda_{\alpha,J}=F_\alpha
        z^{w(\alpha)-w(J)}\prod_{j\in J}(-g_{i(j)}).
\end{equation}
For the arc row \(\drow'\), replace every \(g_i\) by \(g'_i\) and make
just one further change. Choose a nonconstant term \(\alpha_0\in\mathcal
P_0\) and subtract
\begin{equation}\label{exception}
              F(-C(\B-\B^*))=\mathcal P(\B-\B^*)
\end{equation}
from the position \((\alpha_0,I_{\alpha_0})\). The corresponding sector
is entirely pure and has germ \(\tau^{-r}z^r\) for \(\vct(\yy)\), with
no \(\yy\)-dependence. The difference of the two rows is divisible by
\(G\) in the sense of Lemma~\ref{div} and Section~\ref{hats}. All
\(T\)-powers from the rational tails are nonnegative. In particular the
operation of removing the proposed relation in \eqref{exception} does
not require a pole on the arc.

\begin{prop}[The residual equation]\label{residual}
Through order \(R-1\) at the common point modulo \(I\),
\begin{equation}\label{roweval}
 \sum_\sigma\lambda_\sigma L_\sigma(\yy)=
      \tau^{-r}z^r F\big((C\kappa_i+\tau^{n_i}y_i)_i\big).
\end{equation}
Modulo \(I'\) on the arc the primed row gives zero at \(\yy=0\). At the
common point the resulting condition on \(\cc\) has rank one at every
step \(1,\ldots,R\).
\end{prop}
\begin{proof}
Multiplying \eqref{sectorformula} by \eqref{mask} equalizes the power of
\(z\) in all sectors. Sum first over the subsets \(J\) of the
distinguished positions in \(I_\alpha\). Distributivity subtracts
\(g_i\) from each factor of type \(i\), including the correct
multiplicities when that type occurs several times. By
Lemma~\ref{factor} the remaining factors on the common graph satisfy
\[
        C(\Psi_i+H_i)-g_i=C\kappa_i
                      \pmod{\text{terms of order at least }R}.
\]
Substitution in the product over the surviving factors gives
\eqref{roweval}. The corresponding expression on the arc before
\eqref{exception}, at \(\yy=0\), is \(\tau^{-r}z^r F(-C(\B-\B^*))\), so
that the indicated change cancels it exactly.

Each retained coefficient pairs with its coefficient of \(\yy^\delta\)
on the right of \eqref{roweval}. The affine substitution is invertible,
and every term of highest total degree retains its nonzero coefficient
up to a power of \(\tau\). After removing \(\tau^{-r}z^r\), a unit at
the nonzero center, the coefficients are independent of the two free
graph variables. Hence the row imposes one condition at every step.
\end{proof}

\subsection{Recovery above the last auxiliary step}\label{higher}
Order the multi-indices by increasing total degree to recover the
retained coefficients successively. For the sector chosen as a pivot for
\(\delta\), the constant jet of \eqref{sectorformula} depends only on
\(c_\beta\) with \(\beta\le\delta\). Its coefficient on \(c_\delta\) is
\((z/\tau)^{r-w(\delta)}\), since \eqref{sectorformula} is exact at the
center for \(R\ge1\). With the auxiliary coefficients zero these pure
components recover all the \(c_\delta\). The inverse at the common
center has norm \(\exp(O(k^s))\), since the dimension is fixed and
\(|z|\asymp |u|=\exp(-k^s)\).

\subsection{The two flags with \texorpdfstring{\(h=1\)}{h = 1} in the center}\label{dormant}
At the common point we first apply the inverse of \eqref{multiframe} to
\eqref{vector}. For each live position Lemma~\ref{factor} gives a
centered input basis vector in each component and an addition
\(C\tau^{-n_i}\kappa_i Z_h^R\) in the output. As a result the centered
expression is \eqref{vector} with homogeneous inputs and \(\yy\)
replaced by \((y_i+C\tau^{-n_i}\kappa_i)_i\). The resulting triangular
change adds lower indices to higher ones, in the sense that a column
indexed by \(\delta\) is altered only in rows \(\beta\ge\delta\), with
index \(r-w(\beta)\le r-w(\delta)\). In the scaled coordinates of
Section~\ref{flags}, both this change and its inverse are bounded, and
the retained indices are precisely \(r-w(\delta)\). On the arc at
\(\yy=0\), each input in the centered basis has index at least \(R+1\)
and each converted polynomial is divisible by \(Z_h^R\). The index of
every resulting term is at least \(r-w(\alpha)\ge H\), which suffices
for a lower bound.

\begin{example}[A mixed product]\label{mixed}
For the monomial \(Y_1Y_2\) at weights three and five, the four sectors
give the following column after removal of \(\tau^{-r}\)
\[
 z^{r-8}X_1X_2,\quad z^{r-5}X_2,\quad
 z^{r-3}X_1,\quad z^r,\qquad
 X_i=C(\Psi_i+H_i)+\tau^{n_i}y_i.
\]
Apart from the coefficient of the monomial, the row has entries
\(z^8,-z^5g_1,-z^3g_2,g_1g_2\), so its product with the column gives
\(z^r(X_1-g_1)(X_2-g_2)\). Here the two first-order subtractions require
different powers of \(z\), even though the same logarithm is used
throughout.
\end{example}

\section{The comparison needed for both constructions}\label{input}
The comparison statement below separates the arithmetic transfer in
Part~III from the length computation in this part. An arithmetic place
above \(p\) used for comparison will be called a receiver. A marking
chooses the roots that identify coordinates at a place, and length
counts both real copies of each complex coordinate. For the definitions
of the underlying objects see \lref{5590}{5621}{Lemma~7.6} and
\pinpoint{5711}{5733}{Lemma~7.7}.

\subsection{Lengths and columns}
At each scale \(k\), the finite coordinates, called wires in \Sch, are
copies of \(\Z/\ell^\nu\Z\) with \(\nu=O(\log k)\). Lengths \(|U|\)
refer to limiting objects on these coordinates. One can restrict to a
subgroup and take the image under a homomorphism, denoted by a subscript
\(!\). Lengths add on products, obey rank--nullity and vanish on
subgroups of logarithmic order \(o(\log k)\). Two nested objects of
equal length therefore agree in the comparison category. The join,
denoted by \(\vee\), takes the image of addition on independent copies
of two objects and gives the smallest object containing both.

An extension with scalar domain \(D_0\) and \(l\) outputs projects onto
\(D_0\) and has vertical kernel \(O^l\), where \(O\) is the fixed output
object. Each such extension determines a column in the quotient modulo
\(O^l\). A collection of columns on independent inputs has rank equal to
the length of the join of its output images less \(l|O|\). For example,
the restriction to zero output on a joint extension has length
\(|D_0|-\rk\) when \(D_0\) is the product domain. When two objects are
matched by equations \(f(y)=g(x)\), the projection to \(x\) depends on
the first object only through its image under \(f\). We apply these
rules to finite lists chosen after fixing the order \(R\).

\subsection{Flags and indices}\label{flags}
A flag is a decreasing sequence of subspaces describing which
coordinates are still available at each order. Its adapted basis
consists of vectors assigned integer indices, and its \(i\)th step is
spanned by the vectors of index at least \(i\). A marker specifies the
scale of a coordinate before imposing this filtration.

At a complex center put \(\ell_q=\log(q)/\tau\) and consider the full
space of polynomials in \(Z_q\), with one variable for each torus
coordinate. To distinguish the list of centers from the prime \(\ell\),
write \(\boldsymbol{\ell}\) for the former. Step \(i\) consists of
polynomials vanishing there to order at least \(i\), and degree \(j\)
carries marker \(200j\). If the marker of a lattice vector is \(m'\),
multiply that basis vector by a power of \(\ell\) comparable to
\(k^{-m'}\) to form the moving basis. A scalar of index \(j\) remains
present through step \(j\). For a scalar effect \(F_0\) the resulting
membership condition is
\[
       \ord_{\boldsymbol{\ell}}(Q+F_0 a)\ge i,
                      \qquad a=0\quad(i>j)
\]
by \lref{8674}{8695}{Lemma~9.3}. The extension lift has a minus sign, so
the effect in the membership test has a plus sign. There are three flags
with respective weights \(\eta,\eta_a-\eta,1-\eta_a\), where
\(0<\eta\le\eta_a\le1\). We call the first flag active and refer to the
remaining two as the dormant flags. For a descending flag \(F_\bullet\)
put \(h(F_\bullet)=\sum_{i\ge1}\dim F_i\) when no indices are negative.
We compute the length of the assignment from the three flags by the
formula
\begin{equation}\label{alloc}
 2\sum_j(J_{\rm band}-m_j)+
 2\big(\eta h(F_1)+(\eta_a-\eta)h(F_2)+(1-\eta_a)h(F_3)\big).
\end{equation}
Here \(m_j\) runs through the markers in an adapted basis of the weight
filtration, and each argument of \(h\) is a full flag. Restriction to a
fixed rational subspace has length at least the value on the induced
flags and weights. Equality is available if, on each factor, a frame
adapted to both the flag and the subspace has norm and inverse norm
bounded, respectively, by \(\exp(O(k^s)),\exp(O(k^a)), k^{o(1)}\) in
moving coordinates. In these frame estimates \(k^s\) and \(k^a\) may
carry subpower factors. The corresponding tolerances for perturbations
of the steps, measured by differences of orthogonal projections, are
\(\exp(-C_0k),\exp(-c_1k^s),\exp(-c_2k^a)\) with \(C_0\) sufficiently
large and \(c_1,c_2>0\) fixed. We write \(w=2\eta\) for the active
weight counted with both orientations, following the length convention
of \lref{8022}{8079}{Proposition~9.1}.

\subsection{Auxiliary lists and the product restriction}\label{lists}
In both constructions let \(o\) denote the number of pure outputs. Use
the common row \(\drow\) and its arc version \(\drow'\) from
\eqref{onerow}--\eqref{onearow} or Section~\ref{sectorrow}. Choose the
pivot \(\pi\) at the first position of \eqref{onerow} or at
\((\alpha_0,\varnothing)\) in \eqref{mask}, where the entry is nonzero
at both centers. For the common list \(\calH\) take both types of
columns below.
\begin{enumerate}
 \item each generator of \(I\) in each output separately,
 \item the columns \(\lambda_\pi\ee_j-\lambda_j\ee_\pi\)
 for \(j\ne\pi\), where \(\ee_j\) is the indicated output vector.
\end{enumerate}
Multiply every listed column by each monomial of degree below \(R\) in
the independent graph coordinates. Use the same rule for \(\calH'\),
with \(I',\drow'\) in place of \(I,\drow\). Additional coordinates for
the integer and logarithmic coding will contribute no jet variables to
these functions.

In the ordinary extension the scalar for each column has index \(R\),
marker \(200R+E_{\rm aux}\), and active effect given by the column times
\(\tau^{-R}Mu\) through step \(R\). Here \(M\) is a common positive
integer, \(E_{\rm aux}\) a fixed extra shift. On the arc the guarded
extension uses the factor \(\tau^{-(R+Q_{\rm cl})}Mu\). A guard is a
scalar domain mapped diagonally to the monomials used to encode
logarithmic powers. Its active indices end at \(R\) as in
\lref{11697}{11757}{Lemma~12.4}, and both kinds of auxiliary lifts split
on the dormant factors. A column may have several entries, all using the
same input.

Write \(U\) for the primary vector on the full register, \(Q'\) for the
pure outputs of the auxiliary extension and \(\iota\) for their
insertion in the pure primary positions. In arithmetic coordinates the
two systems satisfy the same restriction
\begin{equation}\label{test}
                  U+\iota Q'=V(\cc).
\end{equation}
In the one-value case \(V(\cc)\) is the vector defined by \eqref{twotot}
and its input. The coefficients \(\cc\) are read from the pure totals.
Let \(\mathcal Z\) denote the solution including all auxiliary inputs,
and \(K\) its image on \(\cc\). On the arc we impose the additional
equation \(e\cc=0\), leaving only \(c_0\) free. We use the geometric
form of \eqref{test} at each center, with the corresponding
\(E_i^\natural\). The change on the retained coefficients has to be used
also in every further restriction.

\begin{hyp}[Simultaneous comparison at order \(R\)]\label{comp}
Use one assignment with the length and flag rules above and one fraction
\(\eta>0\).
\begin{enumerate}
\item The primary restriction to the pure outputs is exactly
\(O^o\). The auxiliary extensions use this same pure object and have the
required input projections and vertical kernels. The unit column of the
guarded extension has rank \(wR\). Include scalar and vector versions of
the auxiliary lists, the graph pairs and divided functions in
Section~\ref{columns}, and addition and subtraction on shared inputs
modulo the pure output.
\item At \(d\) receivers the ordinary ranks, the common
restriction \eqref{test} and the short digit tests of
Section~\ref{shortsection} have the common complex lengths. On the arc
the solution lengths in the mixed and guarded zero-output tests and in
\eqref{test} with \(e\cc=0\) can only increase. In these statements the
comparisons are made with the witnesses present. The necessary domain
and pure output lengths are conserved.
\item Shared preparations agree at each receiver after their
changes of marking. The common change on \(\cc\) from arithmetic
coordinates to the receiver has matrix \(\RR(\sigma)\) up to a scalar
unit. The common tests share a single change at infinity, while the arc
change preserves the line \(e\cc=0\). The prescribed requests of
Section~\ref{shortsection} are attained through
\(\lfloor\epsilon\log_\ell k\rfloor\) digits for fixed \(\epsilon>0\).
\end{enumerate}
\end{hyp}

We prove this intermediate statement in Part~III under the assumptions
of Section~\ref{inputs}. The next three sections give the implication
from it, at one fixed order.

\section{Equality of the auxiliary images}\label{columns}
For a list of scalar or vector functions let \(a_l\) denote the
dimension of its span in \(l\)-jets. A vector of functions with one
input counts as a single column. Denote the ordinary column of \(g\) by
\([g]\) and the guarded one by \(\langle g\rangle\). At steps \(1\le
l\le R\) the common factor \(Mu\) is a unit in the jet ring at the
nonzero center. Multiplying a column by a nonzero constant does not
change the span. On the dormant factors the auxiliary lifts split, so
setting the output to zero costs no further dimension. By the induced
flag lower bound in \eqref{alloc}, the one-sided arc comparison and
subtraction from the conserved domain length give
\begin{equation}\label{rankbound}
                       \rk\le w\sum_{l=1}^R a_l .
\end{equation}
The same bound holds for mixed lists acting on independent inputs. For
ordinary lists at the common center equality holds when the jet maps
have right inverses on their images with norms \(\exp(O_R(k^s))\).
Indeed the successive quotients of the ambient flag by its steps then
have such inverses on the restricted space. In an adapted ambient frame,
take the orthogonal differences between the successive restricted
kernels. On each difference the projection to its grade has inverse
bounded by the corresponding right inverse. Complete its projected basis
by the orthogonal complement in that grade, and lift the extra vectors
in the ambient frame. In fixed dimension this gives a triangular
simultaneous frame satisfying both bounds of the criterion in
\lref{11321}{11344}{Section~12}.

Let \(b_0'\) be the number of independent graph coordinates, including
\(x\) only in the single-value argument. The dimensions of the ambient
and quotient jet spaces will be denoted by
\[
      N_l=\binom{b_0'+l-1}{b_0'},\qquad b_l'=\binom{l+1}{2}.
\]
The jet ideal in one output has dimension \(N_l-b_l'\), since its
quotient has free coordinates \(t,u\). All its multipliers can be
represented by monomials in the list. In the quotient the remaining
columns span the kernel of the row, by division by \(\lambda_\pi\).
Consequently the two lists have equal dimensions at their own centers,
given by
\begin{equation}\label{crank}
               a_l(\calH)=a_l(\calH')=oN_l-b_l'.
\end{equation}
At the common center these dimensions give exact ranks for the ordinary
list. In ordinary coordinates the local graph change and its inverse
have bounded jet matrices for fixed \(R\). For the coordinate \(x\) this
follows from the simplicity of the chosen root of \(f_x\). In the
quotient ring use \(\lambda_\pi^{-1}\) to recover the coefficients of
the row-kernel generators, and lift the remaining ideal terms using the
graph coordinates. Taking the required derivatives of this inverse,
dividing by \(Mu\) and passing to logarithmic coordinates cost
\(\exp(O(k^s))\). Indeed, \(\lambda_\pi\) is a nonzero constant times a
fixed power of \(z\), and \(|z|\asymp|u|\) at this center. The same
bounds apply to the monomial list alone and to the unit column.

\begin{lem}[Matching the output images]\label{images}
Under Hypothesis~\ref{comp}, the joined output images of \([\calH]\) and
\(\langle\calH'\rangle\) at each receiver agree, including the common
vertical \(O^o\).
\end{lem}
\begin{proof}
First, for every ordinary column \(g\) used here, its output image
agrees with the guarded image of the same function. Adjoin the unit as a
first component and consider \([(1,g)]\) and \(\langle(1,g)\rangle\).
Their joint rank is at most \(wR\) by \eqref{rankbound}, since their
jets are proportional at every step on the arc. Since each first
component already has rank \(wR\), inclusion and equality of length
identify the joined images. Projection to the other components gives the
assertion for \(g\). A guarded column for \(Gq_1\) has rank zero for
each of the divided expressions \(q_1\) used in the difference of the
lists, including the prescribed monomial multiples. To see this, take
the ordinary pairs \([(m_1,Gm_1)]\), one for each monomial of degree
less than \(R\) in the independent graph variables. Their first images
have joint rank \(w\sum_{l=1}^R N_l\) at the common point. Their second
images have rank zero, since \(G\) has a zero of order \(R\) there. When
we adjoin \(\langle(q_1,Gq_1)\rangle\) on the arc, all jets still lie in
the graph of multiplication by \(G\). At step \(l\) this graph has
dimension \(N_l\). By \eqref{rankbound} the joined image retains its
length, so its second projection still has rank zero. Applying the same
argument to each component gives the assertion for vector columns.

Subtracting on the same guarded input identifies the corresponding
columns from the two rows, since every difference has the required
divided form. The two lists share the graph columns in \(\mI\). In the
single-value case the column for \(m_1 f_x(x)\) also agrees with the arc
column for \(m_1(f_x(x)-f_x(X))\). Thus the guarded image contains the
ordinary one. The rank bound \eqref{rankbound} with \eqref{crank} gives
the reverse inequality of lengths, proving equality.
\end{proof}

\subsection{Projection with the witnesses present}\label{eliminate}
Write \(D_{\cal T}\) for the joint auxiliary domain for a list \(\cal
T\) and \(Y_{\cal T}\) for its output image. Forgetting the auxiliary
inputs first gives the product of the primary object with \(Y_{\cal
T}\). The restriction \eqref{test} is a condition only on these
coordinates. Projection from its inverse image commutes with this
restriction by the witness formula of \lref{5590}{5601}{Lemma~7.6}. This
applies also with any further subgroup conditions on \(\cc\), so
Lemma~\ref{images} allows replacement of the auxiliary list at a
receiver.

The kernel of projection from \(\mathcal Z\) to \(K\) has length
\begin{equation}\label{kernel}
                    o|O|+|D_{\cal T}|-\rk\cal T .
\end{equation}
Setting \(\cc=0\) forces every nonpure primary position to vanish and
pairs the remaining \(O^o\) with the negative auxiliary output. By
\lref{5603}{5613}{Lemma~7.6} this pairing has length \(o|O|+(|D_{\cal
T}|+o|O|)-|O^o\vee Y_{\cal T}|\), which reduces to \eqref{kernel} since
\(Y_{\cal T}\) contains \(O^o\). In particular it is the same kernel for
every additional homogeneous restriction on \(\cc\).

\section{The length at the common point and on the arc}\label{length}
For the comparison of the two lengths we use the notation
\[
       s_\delta=w_*-w(\delta),\quad \Sigma=\sum_{\delta\in\calD}s_\delta,
 \qquad B=2(J_{\rm band}-200H)+2\{\eta R+(1-\eta)H\}.
\]
In Section~\ref{onecase} these symbols have the values specified at its
end. Thus in both arguments \(s_0=w_*\), and the marker of the pivot for
\(c_\delta\) is \(200(H+s_\delta)\).

\begin{prop}\label{full}
Under Hypothesis~\ref{comp}, the common object and all its realizations
at the receivers have length
\begin{equation}\label{Klength}
          |K|=dB-400\Sigma+2(1-\eta)\Sigma-wR.
\end{equation}
At each receiver the kernel and image of the projection satisfy
\begin{equation}\label{kerrow}
         |K|_{e=0}\ge B-400w_*,\qquad
         |e_!K|\le |K|-B+400w_* .
\end{equation}
Here \(|K|_{e=0}\) denotes the length of the restriction to the kernel
of \(e\).
\end{prop}
\begin{proof}
Use the pure totals and \(Q'\) as coordinates on the two sets of
outputs. This change is integral with integral inverse and mixes only
equal markers. The totals and the nonpure primary positions together are
now prescribed by \(V(\cc)\), with the pivots established in
Section~\ref{basis} or \eqref{twotot}. The pure \(Q'\) are free before
we impose the step conditions. At each step the auxiliary lifts
determine their low jets, leaving the higher jets free. Thus they
contribute \(o|O|\) before projection, and the pure total equations
involve the sum of the primary and auxiliary effects. This follows also
by adding the two low-jet equations, so it holds with the signs in
\eqref{multiframe}.

\lead{Active steps at the common point}
Up to step \(R\) the auxiliary inputs are available and their image
costs \(a_l(\calH)\) dimensions at step \(l\). Modulo this span the
remaining condition has rank exactly one on \(\cc\) by \eqref{onejet} or
Proposition~\ref{residual}. This exhausts the active conditions through
these steps. For \(l>R\) the ordinary auxiliary coefficients vanish, and
the constant jets recover every \(c_\delta\) by Section~\ref{higher} or
the two outputs of \eqref{twotot}. The active index sum contributed by
the retained variables, after accounting for the auxiliary ranks, is
therefore \((d-1)R\).

To obtain the upper bound we construct a right inverse in the ambient
quotient by each step. First solve for the low jets of the free output
using the auxiliary lift. Equivalently, leave the auxiliary coefficients
free and adjoin the equations that eliminate this output. Up to \(R\),
reduce the resulting total jets by the graph and apply the row. An entry
of maximal total degree in \eqref{roweval}, or the \(c_1\) entry in
\eqref{onejet}, recovers a preimage of the required constant after
dividing by \(\tau^{-r}z^r\). Subtracting its contribution and solving
the remaining system as in \eqref{crank} determines the low jets of the
free output. Above \(R\) first read the auxiliary inputs in the
quotient, subtract their actual lifts, and use the triangular recovery
of the other coefficients. These solutions suffice on the image, so all
further equations there are satisfied. Including the coordinate changes,
each step costs at most \(\exp(O(k^s))\), so we may apply the
simultaneous frame argument following \eqref{rankbound}.

\lead{Dormant steps at the common point}
Here the auxiliary lifts split and one may set \(h=1\) in the center, by
Sections~\ref{lifts} and~\ref{energy}. The retained indices are
\(H+s_\delta\) by Section~\ref{dormant} or Section~\ref{onecase}. To see
the frame bound directly, work in the centered ambient frame, using the
same pure addition on the two outputs. Remove the fixed triangular
change on \(\cc\) described in those sections. We obtain homogeneous
vectors with independent unit pivots at their respective grades.
Complete them within grades by the other coordinate vectors, retaining
the free pure outputs and split auxiliary coordinates. Within each grade
the resulting changes of basis have bounded inverses. A drop of \(j\)
grades in the original frame costs at most \(O(k^{2j})\) before
multiplication by \(O(k^{-200j})\) from the marker ratio, as verified in
Section~\ref{energy}. The marker ratio thus gives tempered frames, from
which we obtain the unprojected length
\[
 o|O|+|D_{\calH}|+dB-400\Sigma+2(1-\eta)\Sigma
                    -w\sum_{l=1}^R(a_l(\calH)+1).
\]
Subtracting \eqref{kernel} and using the exact ordinary rank gives
\eqref{Klength}. The common reading in Hypothesis~\ref{comp} transfers
this computation with the witnesses present.

\lead{The line on the arc}
At a receiver use Lemma~\ref{images} to replace the ordinary auxiliary
image by the guarded one. At the complex arc center, on \(e\cc=0\), the
row calculation leaves no further active condition through step \(R\).
The auxiliary span costs exactly \(a_l(\calH')\) at step \(l\le R\),
since the graph quotient and unit pivot give the same dimension there.
At higher active steps we may set \(c_0=0\). On both dormant factors the
line persists at least through \(H\) with marker \(200(H+w_*)\). Thus
the induced flags give the lower bound
\[
       o|O|+|D_{\calH'}|+B-400w_*
                       -w\sum_{l=1}^R a_l(\calH')
\]
before projection. This uses only the inclusion of the induced
assignment in the restricted object. The one-sided comparison carries
this lower bound to the receiver without a frame estimate on the arc
intersection. At the receiver the guarded list has the ordinary rank by
Lemma~\ref{images}, so \eqref{kernel} cancels the auxiliary terms.
Applying rank--nullity to the remaining projection gives the last
inequality of \eqref{kerrow}.
\end{proof}

\section{Interpolation by projections with independent kernels}\label{shortsection}
For several coefficients each projection drops the coordinate of index
zero and keeps all the others. The gain in length comes from varying the
kernel line among the receivers.

\begin{lem}[Short intervals of digits]\label{short}
In each real copy let \(V_k=(\Z/\ell^\nu\Z)^d\), and consider surjective
integral projections \(E_j\), \(1\le j\le d\), of rank \(d-1\). Suppose
each projection is obtained from \(e\) by an invertible change of basis.
Assume that primitive generators of their kernel lines give a
determinant of bounded \(\ell\)-adic valuation, uniformly in \(k\). For
a partition of the digits into a bounded number of intervals \([a,b)\),
use the restrictions
\begin{equation}\label{cuts}
       \cc\in\ell^a V_k,\qquad
       \{\cc\in\ell^a V_k\colon E_j\cc\equiv0\bmod\ell^b\}.
\end{equation}
Suppose their common lengths equal the corresponding lengths at receiver
\(j\) with \(e\) in place of \(E_j\). It is enough to compare with
witnesses present if the witness kernel cancels in each difference. Then
\begin{equation}\label{packet}
       (d-1)|K^\infty|\ \le\ \sum_{j=1}^d |e_!K^{(j)}|,
\end{equation}
where the superscripts distinguish the common object and its
realizations at the receivers.
\end{lem}
\begin{proof}
Restrict \(K^\infty\) to \(\ell^aV_k\) and project modulo \(\ell^bV_k\),
writing \(U\) for this graded piece. By \lref{5590}{5621}{Lemma~7.6},
the difference of the two lengths in \eqref{cuts} is the length of the
image of \(U\) by the induced \(E_j\). At the receiver it is the
corresponding graded image length for \(e\).

Consider the addition map from the product of \(U|_{\ker E_j}\) to \(U\)
on this interval. It is an arrow because its component maps are
inclusions and the addition map on independent copies is an arrow.
Counting both real copies, elementary divisors bound the order of the
kernel on the ambient kernel lines by \(\ell^{2v_\ell(\det)}\). This
bounded kernel has length zero, giving
\[
    \sum_j |U|_{\ker E_j}\le |U|,\qquad
    \sum_j |(E_j)_!U|\ge (d-1)|U|.
\]
The lengths of the graded pieces sum to the full length. At a receiver
the sum of the graded image lengths is bounded above by the length of
the full image. Summing over the intervals therefore gives
\eqref{packet} by \lref{5614}{5621}{Lemma~7.6}.
\end{proof}

\subsection{The requests}\label{sampling}
For \(g\in G_{E,\infty}\) a primitive generator of the kernel of
\(e\RR(g)\) is the evaluation vector
\(\big((-b(g))^\delta\big)_{\delta\in\calD}\) by \eqref{representation}.
Choose \(e_\ell\ge0\) so that the translation subgroup contains
\(\ell^{e_\ell}\Z_\ell^\rho\), and for each \(\gamma\in\calD\) request
\(g_\gamma\) with \(-b(g_\gamma)=\ell^{e_\ell}\gamma\). The resulting
evaluation matrix has determinant given by the product
\begin{equation}\label{lowerdet}
 \det\big((\ell^{e_\ell}\gamma)^\delta\big)_{\gamma,\delta\in\calD}
       =\ell^{e_\ell\sum_\delta|\delta|}\prod_{\delta\in\calD}
                                     \prod_i\delta_i!\ne0 .
\end{equation}
Indeed factor the powers of \(\ell\) from the columns, then replace each
monomial by the product of the monic falling factorials of its component
degrees. The lower set contains all terms required for this
unitriangular change. In order of increasing total degree the new matrix
is lower triangular, with diagonal \(\prod_i\delta_i!\). The valuation
is fixed in the scale limit even if it depends on \(R,E\). Label the
requests \(g_1,\ldots,g_d\), taking the identity and any nonzero
translation in the single-value case.

Choose \(0<d^2\epsilon<a_+\) with \(a_+\) as in Section~\ref{choices},
put \(m_1=\lfloor\epsilon\log_\ell k\rfloor\) and sample \(z_0\)
uniformly in \(\Gamma_{m_1}=\RR(G_E)\bmod\ell^{m_1}\). Select a lift
\(\widetilde z_0\) in the image by a fixed rule. At receiver \(j\) use
Haar measure on the coset specified by
\[
               \RR(\sigma_j)=\RR(g_j)z_0\bmod\ell^{m_1}.
\]
Conditional on \(z_0\), the density relative to Haar on \(G_\Q\) is
bounded by
\begin{equation}\label{density}
         [E:\Q]\,|\Gamma_{m_1}|
              \le [E:\Q]\ell^{d^2 m_1}\le [E:\Q]k^{d^2\epsilon}.
\end{equation}
One could also bound \(|\Gamma_{m_1}|\) by \(\ell^{(\rho+1)m_1}\) using
the affine parameters in \eqref{representation}. Unconditionally each
marginal is Haar on \(G_E\), since left multiplication permutes the
finite image. Section~\ref{selection} uses the conditional bound
\eqref{density} and this exact marginal law.

Prescribe the raw projections \(e\RR(g_j)\widetilde z_0\) and partition
the digits into consecutive intervals of length at most \(m_1\), taking
the maximum possible length at each step. Since \(\nu=O(\log k)\), the
number of intervals stays bounded as the scale increases. At infinity
the common change \(M_\infty\) from arithmetic to geometric coordinates
gives the projections
\begin{equation}\label{geomrows}
                 E_j=e\RR(g_j)\widetilde z_0 M_\infty^{-1}.
\end{equation}
Right multiplication by a common invertible matrix preserves the
determinant valuation of the kernel generators. On \(\ell^a V_k\) the
second restriction in \eqref{cuts} uses only \(b-a\) digits of the
projection, within the prescribed precision. Comparing the restrictions
in \eqref{cuts} thus suffices without computing induced flags for the
varying subgroups.

\begin{thm}[Contradiction at one order]\label{criterion}
For either construction the comparison in Hypothesis~\ref{comp} entails
the inequality
\begin{equation}\label{obstruction}
         \eta(R+\Sigma)\ \le\ 200(d w_*-\Sigma)+\Sigma .
\end{equation}
\end{thm}
\begin{proof}
By \eqref{kernel} the common differences in Lemma~\ref{short} cancel the
witnesses. With \(K\) denoting any of the common objects of equal
length, \eqref{packet} and \eqref{kerrow} give
\[
          (d-1)|K|\le d(|K|-B+400w_*).
\]
Rearranging gives \(dB-400d w_*\le |K|\), which reduces to
\eqref{obstruction} upon substitution of \eqref{Klength} and
\(w=2\eta\).
\end{proof}
In the two-coefficient case \(d=2\) and \(w_*=\Sigma=n\), the inequality
reduces to \(\eta(R+n)\le201n\). The argument in all dimensions uses
only that the right side of \eqref{obstruction} is fixed before choosing
\(R\).

\subsection{Which comparisons are needed}
The table summarizes how the three comparisons enter the argument while
the auxiliary variables are still present. The symbol \(=\) compares
lengths at a place above \(p\) with the common complex lengths. The
symbol \(\ge\) compares them with the complex lengths on the arc.
\begin{center}\small
\begin{tabular}{@{}p{.42\linewidth}cp{.39\linewidth}@{}}
\toprule
Restriction & Length & Consequence\\
\midrule
Common ordinary lists, zero output & \(=\) &
   The rank in \eqref{crank} is exact.\\[3pt]
Common guard, and guard with unit output set to zero & \(=\) &
   The unit has rank \(2\eta R\).\\[3pt]
Common total equations and digit restrictions & \(=\) &
   All projections in \eqref{packet} use one complex object.\\[3pt]
Arc pairs and divided columns, zero output & \(\ge\) &
   The two auxiliary images coincide by Lemma~\ref{images}.\\[3pt]
Arc total equations with \(e\cc=0\) & \(\ge\) &
   The line length has the lower bound in \eqref{kerrow}.\\
\bottomrule
\end{tabular}
\end{center}
An increase in solution length in the last row survives projection
provided the kernel retains its length. Formula~\eqref{kernel} expresses
that length in terms of the domain, the vertical output and the
auxiliary rank. Part~III recovers the vertical by a separate comparison
and uses the paired tests in the fourth row to recover the rank. The
full output in the second row enters the kernel calculation, although
its constant term already detects the unit at the first step.

\divisionhead{Part III}{Simultaneous comparison}

\section{Preparing the two systems separately}\label{transfer}

\begin{thm}[Cyclotomic comparison]\label{newtransfer}
Assume the comparison results of Section~\ref{inputs} together with
either the single-value assumption of Section~\ref{onecase} or the
polynomial relation of Section~\ref{poly}. The corresponding
construction satisfies Hypothesis~\ref{comp} at every positive order
\(R\), with a lower bound for \(\eta\) independent of \(R\).
\end{thm}

We call a linear operator on the register indexed by the finite labels a
\emph{gate}. A \emph{reading} is a test against a specified template on
those labels. For a subgroup of the vector coordinates the template uses
the partition of the dual group into fibers of restriction. It measures
the size of the corresponding subgroup residue by
\lref{5837}{5871}{Proposition~7.8}. The word \emph{preparation} will
mean an expression for a state before its use in these tests. The order
\(D_*\) of a Taylor gate tends to infinity even with \(k\) fixed. The
order \(R\) of our equations stays fixed throughout the comparison.

\begin{lem}[Reading the product]\label{prodread}
Suppose the primary expression and the joint auxiliary expression are
each of the permitted form in \lref{6135}{6164}{Section~8}, namely
products of seeds followed by bounded compositions of final gates. They
may use different shifts on their input blocks. Equation~\eqref{test},
the guard equations and any restrictions \eqref{cuts} constitute one
subgroup reading on their completed product, subject to the sampling
rule for the test.
\end{lem}
\begin{proof}
Let \(L_0\) denote the integral retraction from the primary register to
the retained vector, using the pure pivots in Section~\ref{basis} or
\eqref{twotot}. Since \(L_0V=1\) in arithmetic coordinates, we can put
\(D=U+\iota Q'\) and write the equations in the form
\begin{equation}\label{wired}
              (1-VL_0)D=0,\qquad \cc=L_0D .
\end{equation}
Intersect with the inverse images under \(L_0D\) of the specified
subgroups and, when needed, with the graphs of the guard maps. The
resulting subgroup lies in a product of bounded rank, and its dual
restriction partition is available before sampling. More explicitly,
elementary divisors give cyclic coordinates for the subgroup and
quotient, with sections of the underlying finite sets selected by a
fixed rule. The dual labels can then be ordered by fiber and position in
the fiber. As in \lref{7373}{7397}{the prescription of subgroup tests},
the reading applies this permutation and then uses two temperature
groups, independently of the sizes of the matrix entries.

Place the input expressions on disjoint registers and take their
product. A gate on either register is tensored with identities on the
other. Thus the number of operations is bounded by the sum for the
factors, and previous mode registers can be left in place. Pad the
reading by origins on all these registers. The product and reading are
now operands on the same based register. By \lref{6239}{6261}{the
product estimates} the product preserves the number of temperatures, the
logarithmic dimension bound and the slope and pole bounds. For the bound
on the normalized mean log determinant we also use \(\det(U\otimes
V)=(\det U)^{\dim V}(\det V)^{\dim U}\). Repeating the test at another
prescribed time changes only the temperatures, preserving all the
preceding bounds.
\end{proof}

Thus \eqref{wired} need not be invariant under individual transport
shears. We will need one invariant partition, namely restriction of an
auxiliary label to the entire vertical output. That partition is used to
identify a kernel, a different question from measuring the joint
solution.

\lead{Order of the tests}
All comparison tests are specified on the original wires, before passing
to the image on \(\cc\). We use the two-sided comparison with all
nonpure coordinates zero to identify the primary pure restriction. On
the arc the auxiliary vertical is identified by three distances using a
preserved partition. Once the vertical has been identified, the two
lists have equal ranks. Subtracting the kernel length \eqref{kernel}
then gives the required bound after projection.

\section{Scales, variables and arithmetic coding}\label{choices}
We choose the parameters within the ranges of
\lref{12991}{13038}{Appendix on parameters}, taking
\[
 \gamma=\tfrac14,\quad\alpha_{\rm ht}=1-\gamma/4,\quad
 c_{\rm ht}=\gamma/8,\qquad a_+=\gamma/1600,\quad a_-=a_+/2 .
\]
Within these ranges we take \(a\in[a_-,a_+]\) and \(1-3a_+\le
s\le1-2a_+\). In exponents of \(k\) the letter \(a\) denotes this real
parameter, while a cyclotomic subscript \(a\in\A\) is an integer. Once
\(R\) and the discrete parameters are fixed, the algebraic coordinates
remain constant. We may therefore use the stated height exponent and
precision \(k^{1+c_{\rm ht}}\) in negative logarithmic norm with density
parameter one. Fix \(s_+=1-a_+\) before choosing \(R\), since the lower
bound in \lref{8022}{8032}{Proposition~9.1} depends on this upper bound
independently of the finite ranks and markers. The specific generic
\(a,s\) can still be selected by the grid procedure there.

Choose the polynomial or the single weight before fixing \(R\). Once
\(R\) is fixed, choose \(C\), the interpolation data, \(M_0,X,f_x\) when
needed and the denominator bounds of Lemma~\ref{div}. Apply
\lref{10842}{10873}{Proposition~11.8} with exponent \(a_-/4\) and choose
\(b\ge b_{\min}\) larger than all the resulting clock exponents. In
degree \(j\) of \(t\), the substitution \(T=t^b\) delays the first
possible denominator at a prime \(q'\) to \(bq'\). Use the finitely many
clock coordinates \(\xi_l=1-t^l\), \(l\in\mathcal D_{\rm cl}\), a guard
with coordinate \(1+g\), and a digit coordinate \(B_{\rm dig}=b_0\),
where \(b_0=2\) for odd \(p\) and \(b_0=3\) at two. The clocks are
nonzero at \(t_*\) since \(|t_*|_p<1\).

Only in the one-value argument do we have the additional coordinate
\(x\) of Section~\ref{onecase}. Substitute the truncation of \(X(t^b)\)
through \(t\)-degree \(\lfloor k^2\rfloor\), plus an independent deep
error. At \(p\) set the error to the tail at \(t_*\), of size
\(O(\exp(-c k^2))\) for some \(c>0\). At infinity we choose the error
depth so that the combined effect of truncation and perturbation on
fixed jets is below the required \(\exp(-C_0 k)\). All other
substitutions preserve the jets exactly. The \(V_a\) have a fixed common
denominator prime to \(p\), contributing a fixed amount to the sum of
the finite slopes and zero at \(p\). The extra stationary unit
\(h=1+uT^P\) has integral coefficients, also with zero slope at \(p\).
The operations \eqref{ops} are independent of \(x\), so replacing \(X\)
on the primary frame affects only the ordinary logarithm. Its change has
the same small order.

\subsection{The registers}
In \lref{6065}{6108}{Section~8} take the negative logarithms of the
complex radii given by
\[
\begin{array}{c|ccccc}
 z& u&u_0,\ (d_{a,0})_{a\in\A}&\text{error in }x&g&t\ \text{on the arc}\\ \hline
 S_z& k^s&C_{\rm deep}k&C_x k&k^a H_k&c_* k^a
\end{array}
\]
Here \(0<c_*<T_*=-\log |t_*|_p=\log(p)/(b\varphi(q))\). For the slowly
growing factor in these radii we take \(H_k=(1+[E:\Q])^2\exp(\sqrt{\log
k})\). The deep starts are independent variables, with separate deep
variables for the private cusps of the seeds. At \(p\) the matched
depths for parameter \(k^a\lambda\) are \(S_z/k^a\), with the rounding
in the cited construction. On each repeated variable we share the same
root, in particular at the specialized arc argument \(t_*\). Roots of
units with constant term one use the determination based at one.

Use the full polynomial output of offset zero in the graph coordinates
and \(B_{\rm dig},(\xi_l)_{l\in\mathcal D_{\rm cl}}\). These stand for
independent formal log coordinates in taking jets. Neither the guard nor
the deep starts add a coordinate to this polynomial space. The auxiliary
polynomial inputs use subsets of this same list. Let \(Q_{\rm cl}\) be a
common bound on the total degree in the clock logarithms in
Section~\ref{code}, and put \(D_g=R+Q_{\rm cl}\). The following are the
indices and markers, with \(j\) the ordinary degree of an individual
basis vector.
\[
\begin{array}{l|cc}
 \text{block}&\text{index }i&\text{marker}\\ \hline
 \text{output}& j &200i\\
\text{primary monomial}&\text{see \eqref{block} and below}&200i\\
 \text{ordinary auxiliary scalar}&R&200R+E_{\rm aux}\\
 \text{clock block of degree bound }l&D_g-l+j&200i+E_{\rm aux}\\
 \text{guard of degree bound }Q_{\rm cl}&R+j&200i+E_{\rm aux}
\end{array}
\]
A clock monomial of degree \(l\) therefore has the same index and marker
as the top guard coordinate, even for \(l=0\). Choose \(D_{\rm
out}\ge\max(r,D_g)\) on every output, including the one used to read the
unit column. Choose the shift \(E_{\rm aux}\) after the polynomial
growth bounds for the auxiliary terms below. Choose the grid range, the
common band and the stability constant using the resulting fixed bounds
in \lref{7991}{8023}{Proposition~9.1}. Only then choose \(C_{\rm
deep},C_x\) large enough for all the stability estimates. The implicit
polynomial powers in the construction of the digit lists are independent
of these depth constants. The band has \(\nu=O(\log k)\) digits and can
be taken wide enough that \(\nu\ge\epsilon\log_\ell k\).

While moving one \(d_a\), keep all other coordinates stationary. While
moving \(u_0\) to \(u\), keep \(h\) at the \emph{final} value
\(1+uT^P\), even at the initial endpoint. The same stationary rule
applies to all other variables. This means that each relative Taylor
derivative is taken before any series substitutions. The independent
Taylor variables in the graph calculation therefore remain independent
even when the endpoint values have been expressed using the same series
parameter.

\subsection{Coding the auxiliary functions}\label{code}
The list to encode consists of all columns in Section~\ref{lists} and
the mixed and divided columns of Section~\ref{columns}. To account for
the dependence on \(u\) in the preliminary denominator bound of
\lref{10742}{10821}{Proposition~11.7}, we truncate at \(K_0=\lceil
k^{4a_+}\rceil\). In the finite products in \eqref{gi} and \eqref{mask}
truncate the coefficients in \(u\) through degree \(K_0\), separating
the fixed series in \(T\) first. For differences of products use the
telescoping sum with one divided difference. We encode the fixed series
\eqref{exception} in \(T\) together with its quotient
\eqref{arcdivision}, treating \eqref{onerow}--\eqref{onearow} in the
same way.

In degree \(l\) of \(u\) only inner powers of \(z\) up to \(l\) occur.
The degrees in \(d_a,v_a^{-1},T\) from these terms are \(O(l+1)\) with
no negative \(T\)-power. The logarithms of a common denominator and of
numerator bounds from this truncation are \(O(K_0\log(2K_0))\). Indeed
\(b_{i,j}\) has denominator dividing a fixed multiple of \((R+j)!\), and
the coefficient of \(v^l\) in \(\log(1+v)^j\) has denominator dividing
\(l!\) by the Stirling number formula. The recursion in
Section~\ref{hats} bounds the absolute coefficient sum of its \(j\)th
polynomial by \(3^j j!\). The powers of \(P_a(0)\) in denominators cost
fixed bases raised to \(O(K_0)\). A fixed number of powers and
factorials therefore suffices even for the whole product.

For convergence, \(|b_{i,j}|\ll C_2^j/(R+j)!\) for a fixed \(C_2\), by
the finite node formula. After division by \(T^{m_a(j-s'+1)}\), the
factor \(z^j\) leaves nonnegative powers of \(T\) and a factor \(u^j\).
The \(d_a\) are bounded and the \(v_a\) bounded away from zero on fixed
neighborhoods of the two sets of centers. These bounds give a fixed
positive radius in \(u\), which we shrink to accommodate the required
derivatives. The resulting tail is \(O(\exp(-K_0 k^s/2))\) uniformly on
the smaller neighborhoods. For a free \(T\)-series use
\lref{10842}{10873}{Proposition~11.8} through degree \(\lfloor
k\rfloor\) in \(t\), followed by the clock jet correction of
\lref{11039}{11107}{Corollary~11.9}. For example the logarithm of the
clock \(\xi_l\) is corrected to the logarithm of \(1-t^l\) by adding the
degree-\(R\) truncation of
\[
                  \log\left(1+\frac{1-t^l-\xi_l}{\xi_l}\right).
\]
Thus derivatives in the independent clock variables vanish to the needed
order. The common denominator for these corrections and the clock
expression has log size \(O_R(k^{a_-/4})\), with numerator log sizes
\(O_R((j+1)k^{a_-/3})\) at \(t\)-degree \(j\). The power-series tails,
including the corrections in derivatives, are \(O(\exp(-C_{\rm err}
k))\) for every fixed \(C_{\rm err}>0\). Indeed, on
\(|t|=\exp(-c_*k^a)\) the gain for degrees beyond \(k\) is of order
\(k^{1+a}\) in negative log modulus, while the cost per degree is
\(O_R(k^{a_-/3})\). The proof uses only the coefficient bounds of
Lemma~\ref{div}, and we may take fixed monomial multiples afterward. The
same finite set of clock exponents and common denominator work for all
the series, including the divided ones.

Write \(D_k\) for the combined denominator, including the fixed integer
scaling of Lemma~\ref{div}. Its bound \(\log D_k=O_R(k^{4a_+}\log
k)=o(k^{5a_+})\) can exceed the preliminary budget in Proposition~11.7.
We use \lref{10585}{10599}{Lemma~11.5} directly with the chosen \(b_0\)
and the maximum of the auxiliary orders. For each monomial coefficient
\(c'_0\) use the integer \(D_kc'_0\). In the digit identity replace the
series variable by
\[
       u^{l+1}t^j h^{e'} x^{e''}
           \prod_a d_a^{i_a}v_a^{i'_a}\prod_\lambda \xi_\lambda^{\mu_\lambda}
\]
omitting \(x\) when that coordinate is absent. Thus a term with ramp
power \(u^l\) acquires the extra factor \(u\) common to all columns. The
lemma supplies a single \(U\) with \(\log U=O_R(K_0\log K_0)\). Choose
\(M=d_{\rm lat}D_kU\), where \(d_{\rm lat}\) is a fixed multiple
clearing the lattice factorials in \pref{8602}{8625}{the extension
formula}, so that \(\log M=o(k^{5a_+})\).

The resulting arguments have ramp exponent \(l'=i(l+1)>0\) for \(1\le
i\le K_0\), and total \(t\)-exponent \(j'=ij\ge0\). In a common term
\(j'=O_R(l')\), and in every term the sum of the absolute other
exponents except for the digit variable is \(O_R(l')\). The digit
exponent is
\[
       O_R\big(l' k^{6a_+}+ j' k^{a_-/2}\big),
\]
with just the first summand needed in the common calculation. This
follows from the last bound of Lemma~11.5 since the logarithm of the
integer to be encoded is \(O_R(k^{4a_+}\log k+(1+j)k^{a_-/3})\). Even
after collecting equal arguments, the number of terms and the
polylogarithm coefficients grow at most polynomially, as required in
\lref{9816}{9838}{Section 10}. For any fixed number of derivatives the
tail of the digit identity is \(O(\exp(-K_0 k^s/3))\). Indeed, digit
orders above \(K_0\) have at least that much ramp degree, and \(t\)
absorbs the additional digits on the arc. Since \(s+4a_+>1\), the
stability threshold on the active factor is met. The congruence modulo
powers of \(B_{\rm dig}-b_0\) in the digit lemma also handles its
independent derivatives.

\subsection{Assembly and exact Taylor lifts}\label{lifts}
To see directly what the coding congruence gives, let \(V\) be any
monomial substituted for the digit variable of
\lref{10585}{10599}{Lemma~11.5}, with \(B_{\rm dig}\) left separate. For
the chosen order \(r_0\) form the sum \(d_{\rm
lat}\sum_{i,j}c_{ij}\Li_{r_0}(V^i B_{\rm dig}^j)\). Its terms of
\(V\)-degree at most \(K_0\), through order \(r_0-1\) in \(B_{\rm
dig}-b_0\), give exactly the desired multiple of \(V\). Indeed
multiplication and substitution preserve the ideal \((B_{\rm
dig}-b_0)^{r_0}\), and any derivative of lower total order still
vanishes there. For a summand of index \(i\) the tail begins at the
first power \(m\) with \(im>K_0\). The bound for the digit exponent
gives
\[
 |V^i B_{\rm dig}^j|^m\le
 \exp\bigl(-im(l+1)k^s/2\bigr)
\]
at the final center, since the free \(t\)-degree on the arc absorbs its
own digit cost. The same estimate at the initial center uses \(C_{\rm
deep} k\) in place of \(k^s\). Every fixed logarithmic derivative
introduces only polynomial factors in \(k,m\). Summing first over \(m\),
then over the polynomial list, gives the error asserted above. All
integer operations satisfy the lattice divisibility of
\lref{8602}{8625}{Section~9}, by the choice of \(d_{\rm lat}\).

Use the same \(M\) and the same digit representation for every
occurrence of a given coefficient at a given order. In particular the
scalar realizing the guarded unit is identical in the common and arc
prescriptions. In the ordinary scalar case the corresponding order is
\(r_0=R\). For the expression \(\sum_\nu
f_\nu\prod_l(\log\xi_l)^{\nu_l}\) after the clock correction, assign to
\(\nu\) the block of degree bound \(j=|\nu|\) and offset \(D_g-j\). Use
\(r_0=D_g-j\) with identity differential operator on this block, and the
digit sum for the coefficient \(f_\nu\). On the designated monomial
\(Z_\xi^\nu\) the combined effect through order \(R-1\) is
\begin{equation}\label{guardlift}
 \sum_\nu \tau^{-(D_g-|\nu|)}Mu f_\nu
               \prod_l(\tau^{-1}\log\xi_l)^{\nu_l}
                  =\tau^{-D_g}Mu f ,
\end{equation}
up to the stated errors. Take an offset-\(D_g\) scalar even when its
digit sum is empty. We use that block to correct the sum on a diagonal.

\begin{lem}[Replacement before restriction]\label{replace}
The full ambient flags admit the exact jet replacements of
Hypothesis~\ref{comp}. On the two \(s\)-dormant factors the auxiliary
extensions may be split. The same replacements are valid on a product
with the primary extension.
\end{lem}
\begin{proof}
The ambient frame is a block triangular matrix with centered monomials
on the diagonal and negative Taylor lifts above it, as in
\lref{8626}{8656}{Section~9}. A centered term in the output of degree at
least the index of an input vector already lies in its step. At lower
degrees, correct the ordinary lift or, in \eqref{guardlift}, the sum of
the lifts on the diagonal. For the latter, insert the entire correction
of degrees below \(R\) in the offset-\(D_g\) scalar lift, leaving its
degrees \(R,\ldots,D_g-1\) unchanged. The coefficient on the designated
diagonal is one, and we may absorb a sign on the scalar into the
correction. The finite list may include several copies of a sum, each
with its own scalar block.

All coefficient errors here are \(O(\exp(-C_{\rm err} k))\), where
\(C_{\rm err}\) can be chosen as large as needed. The powers of \(M\),
the changes between ordinary and logarithmic coordinates at \(u,t\), and
the fixed derivatives cost at most
\(\exp(O_R(k^s+k^a+k^{5a_+}))=\exp(o(k))\). In replacing the center we
also use the estimate for the truncation of \(X\). Centering
polynomials, changing to moving coordinates and undoing those changes
have polynomial norm. The auxiliary extension entries themselves are
\(O(\exp(-c k^s))\) by the positive ramp power. The inverse has the same
bound on that block. Applying the relative change of basis and its
inverse at each step bounds the changes in the orthogonal projections.
The bounds are \(k^{O(1)}\exp(-C_{\rm err} k)\) for correction and
\(O(\exp(-c' k^s))\) for splitting, within the tolerances of
\lref{8022}{8065}{Proposition~9.1}. The primary frame occupies a
separate summand and hence remains unchanged. This proves the assertion
in the same way as \lref{11246}{11310}{Lemma~12.1}, with \(u\) also
allowed among the independent graph coordinates.
\end{proof}

\section{Transport to the two endpoints}\label{energy}

\subsection{Separate paths to a common output}
All systems use the same assignment of Tate lines on a single grid.
Start a logarithmic block at the identity with all roots equal to one.
In a fixed coordinate order transport each of its logarithms separately,
using the translation frame of \lref{9553}{9572}{Section~10}. In
particular prepare the pure output at the final values by this rule
once, and use copies of that expression for each occurrence of \(O\). An
independent copy uses disjoint registers with identical data. At
infinity the two arrows from a pure output to the corresponding
verticals will be inclusions of that same object, one for each
extension.

In a summand \eqref{block} the starting logarithmic transport acts
simultaneously on the ordinary polynomial and on every private
occurrence of the moving coordinate. This translation on the monomial
space preserves each degree bound separately. Its connection is the sum
of the corresponding first derivatives, each lowering the marker by
\(200\). The translation argument therefore applies with a fixed
increase in the coefficient sum. For Section~\ref{onecase} we may take
full input polynomials through degree \(n-1\) at each \(a\). Both the
prescribed input and the differential operator then involve only
\(U_a\).

For the primary extension first use these logarithmic preparations at
the point with all the \(d_a\) at their respective deep starts. Keep
\(h\) and the other stationary coordinates at their final values. Then
move the \(d_a\) one at a time to their final values. In each gate all
the entries of \eqref{multiframe} are evaluated at the current point,
including the factors already transported. The same prescription works
for the single ordinary extension in Section~\ref{onecase}. In this case
the frame is the centered frame with off-diagonal block \(-\UU_1\)
applied to the centered inputs. For every auxiliary preparation take the
pure outputs and input blocks at \(u_0\), then transport that extension
in \(u\) with the other coordinates stationary. Both starts are split up
to the stability tolerance, as verified below. There is no gate between
a primary input and an auxiliary input. In particular there is no change
of marker on an output wire in passing from one use to the next.

Let \(B_{\rm cloud}\) denote the cloud parameter, \(n_*\) the replica
number and
\[
   \lambda=(n_*B_{\rm cloud})^{-1/2},\qquad
   R_*=k\sqrt{\log k},\qquad
   \lambda D_*\asymp R_* k^{-9}.
\]
We choose the jet dimension \(D_*\) to be a power of \(\ell\). For a
meromorphic frame \(\mathcal F\) on the register, define \(U_\alpha\) on
vector polynomials of degree below \(D_*\) by multiplying by \(\mathcal
F\) and taking the relative jet at \(\alpha\). Each end gate \(U_\beta
U_\alpha^{-1}\) uses a fresh mode register at the origin. At an
intermediate point with the same frame and lift, \(U_\gamma
U_\beta^{-1}U_\beta U_\alpha^{-1}=U_\gamma U_\alpha^{-1}\). When
logarithmic endpoints are close, the composition rule of
\lref{9238}{9265}{Section~9} allows calibration through a separated
regular point without changing the arithmetic expression.

\subsection{Transport with fixed monomials}\label{zeroenergy}
\begin{lem}[The primary transports]\label{primeenergy}
Each primary transport admits capped representatives at its two
endpoints with energy \(O_R(k^{-20})\) in squared signal units, also
after recentering. The primary blocks all have zero additional shift in
their markers.
\end{lem}
\begin{proof}
With \(d_a\) moving the only polylogarithm arguments that vary are \(d_a
h^j\) with \(0\le j<\max_i r_i\). The common positive extra shift of
\lref{8896}{8920}{Section~9} will be replaced by the drop of one grade
and a cutoff counting the remaining inputs. At the initial point of the
entire preparation every Taylor multiplier and its prescribed
logarithmic derivatives are \(O_R(\exp(-C_{\rm deep}k/2))\). Replacing
the extension there by the split one meets the stability tolerance upon
increasing \(C_{\rm deep}\).

At the common endpoint every \(\xi^a\) is separated from \(1\). Use
bounded paths with the same continuation for all \(j\) at \(u=0\) and
their small deformations. On the arc the following estimates hold
uniformly over the finitely many pairs \(a,j\)
\[
       1-D_a(T)h^j=T^{m_a}P_a(T)+O(uT^P),\qquad
       |1-D_a(T)h^j|\asymp |T|^{m_a}.
\]
For the chosen phases a path from the real interval reaches \(D_a(T)\)
on the branch of Lemma~\ref{g:remove}, making a bounded turn about
\(1\). When \(h^j\) is close to \(1\) we can deform the last part of the
path along a circle about \(1\). Its radius is comparable to
\(|T|^{m_a}\), whereas the punctures move by only \(O(|uT^P|)\). At
\(u=0\) use the same local logarithm of \(d_a\) for all \(a\), based at
\(1\). The branch-independent continuation of \(\Psi_n\) over this disk
gives the same constant for every index, so the weighted sum cancels it.

For the lift of order \(R+s'\) only derivatives up to \(R+s'-1\) of
\(\Li_{R+s'}\) enter. They involve orders down to \(\Li_1\), and hence
are \(O(1+k^a)\). Higher fixed derivatives needed for changing the
center or bounding the error are at most \(\exp(O(k^a))\), by the
rational expressions at nonpositive orders. Thus the dormant replacement
\(h=1\) has error \(O(\exp(-c k^s))\) for a fixed \(c>0\). For a drop of
\(j\ge1\) grades the triangular frames and their inverses have entries
\(O(k^{2j})\) before the marker ratio \(O(k^{-200j})\). For a term of
order \(R+s'\) with \(l<R+s'\) Taylor derivatives, even the largest
choice \(l=R+s'-1\) leaves one grade of drop. Each further drop allows
another factor from centering the logarithms. The estimate holds
uniformly at intermediate endpoints because each transported monomial
remains stationary in all later gates. Bounds for a product giving a
drop of \(j\) grades multiply with grade drops summing to \(j\), so the
estimate applies to the two triangular products in \eqref{multiframe}.
In moving coordinates both frames are bounded, as are their inverses. A
change of \(h\) by \(O(|u|)\) for the dormant flags at the terminal
point changes every projection by \(O(\exp(-c' k^s))\), by the
derivative bound above. Here we change the center of \(h\) independently
of the center of \(u\).

Use the grid nodes \(W_{i,-N_0}\) on the columns of index \(i\) in the
frame \(g\widetilde D\). Here \(g\) denotes the centered extension
frame, and \(\widetilde D\) agrees with the marker matrix at the
endpoints. Combine this field with its conjugate by the higher
comparator. The boundedness of the endpoint frame and inverse in moving
coordinates identifies these values with the single-flag assignments.
The adjacent-entry estimate and the product inequality in
\lref{8962}{9102}{the proof of Lemma~9.5} bound the energy by a constant
times the integral, in a conformal coordinate, of
\[
 \big\|\widetilde D^{-1}g^{-1}\dd g\,\widetilde D\big\|^2
                     +\big\|\widetilde D^{-1}\dd\widetilde D\big\|^2 .
\]
These estimates concern only the adjacent grid indices and the rescaled
connection. The argument does not require a power series representation
at the terminal point. Write \(v=d_a\) and let \(\mathcal V\) consist of
\(0,\infty\) and the points \(h^{-j}\) in this transport. Denote the
largest negative logarithm of the chordal distances to these points by
\(d_{\mathcal V}\). To cut off the contribution near these points we use
the function
\[
 f_A(t)=(1+(t-k^3)_+/A)^{-1}.
\]
On each column of index \(i\) multiply its marker multiplier by
\begin{equation}\label{cutoff}
 f_{k^{50}}(|\log |v||)^i\,
                 f_{k^{51}}(d_{\mathcal V}(v))^{|L|}.
\end{equation}
For the ordinary extension \(|L|=1\) on the input and \(|L|=0\) on the
output. In the product case \(L\) is the set in \eqref{block}. By
Lemma~\ref{contact}, ordinary centering leaves \(|L|\) unchanged, and
every other term reduces it by one. The latter entries therefore acquire
exactly one factor of the second cutoff, as well as the first cutoff and
the factor \(O(k^{-200})\). This verifies the cutoff rule even for a
term between two nonpure summands.

Integrating the squared first logarithmic gradient on the cylinder costs
\(O_R(k^{-50})\), while the ordinary entries contribute
\(O_R(k^{-400}(k^3+k^{50}))\). For the second cutoff the integrated
squared logarithmic gradient is \(O_R(\#\mathcal V/k^{51})\), since the
exponent is bounded by \(m\). For every finite puncture \(v_0\) the
integral of the squared norm of \(f_{k^{51}}(d_{\mathcal
V})\dd\log(v-v_0)\) is \(O(1+k^3+k^{51})\). We obtain this bound by
applying the individual radial estimates at \(v_0\) and at infinity, as
in \lref{9108}{9166}{the cutoff calculation}. With no additional shift,
even the upper bound \(k\) for both the number of terms and the
coefficient sum gives an extra cost of at most
\[
                O_R\big(k^{-50}+k^{-398}(1+k^3+k^{51})\big).
\]

Both cutoffs are one on the doubled endpoint disks of radius
\(\exp(-k^4)\). At the final common point this follows from fixed
separation, and at the deep and small arc endpoints the maximum chordal
depth is \(O_R(k+k^a)\). For large \(k\) the two endpoint disks in each
transport are separated by more than ten radii, regardless of the
distances between moving punctures. The cutoffs cancel the linear growth
of the logarithmic differentials in cusp depth. The Lipschitz bound on
the doubled disks is \(\exp(O_R(k^2))\) as in \lref{9168}{9196}{the
filling argument}, since the connection there has the same bound. Radial
collapse to the center on the inner disk, extended linearly to the outer
circle, costs \(O_R(\exp(-2k^4+O_R(k^2)))\). Restriction to the band,
cutoff on a trivializing cover and recentering introduce an arbitrarily
small further error at fixed \(k\), giving the asserted bound.
\end{proof}

\subsection{Calibration}
Choose \(q_0\ge1\) so that \(k^{q_0}\) bounds both the number of
auxiliary punctures and the sum of absolute coefficients after factoring
the monomials in the logarithmic differentials. Such a choice of \(q_0\)
is possible by Section~\ref{code} because the orders are fixed. Use
\(E_{\rm aux}\ge 2q_0+1\), enlarged to absorb the endpoint frame bounds.
Every argument of ramp degree \(l\) is bounded by \(\exp(-lk^s/2)\) at
the end and by \(\exp(-l C_{\rm deep} k/2)\) at the start, so
\lref{8918}{8956}{Lemma~9.5} applies in its stated range. The stationary
\(h\) is bounded above and away from zero, and the estimates in
Section~\ref{lifts} give the initial split extension with the required
accuracy.

The meromorphic frames in Section~\ref{radical} have precisely the
monodromy on the finite labels specified by the integral actions of the
extension and translation matrices. The fixed \(k\) cover, pole orders
and compact-subset bounds required in \lref{9198}{9216}{Section~9} are
independent of representation multiplicities. In using the calibration
proof in \lref{9268}{9283}{Proposition~9.6} the two normalized errors
for each extension therefore satisfy
\[
 \frac{O_R(k^{-20} R_*^2)}{\lambda D_* R_*}=O_R(k^{-11}),
 \qquad \frac{\lambda k^4D_*}{R_*}=O(k^{-5}).
\]
Here one includes the lifts of both holes in the finite realization, and
imposes the energy estimate to accuracy \(k^{-20}\) at fixed \(k\). In
unit-circle modes the truncated multiplication operators of the frame
and inverse have log norm \(O_k(1)+O(\log D_*)\) by the bounds on the
doubled disks. Passing to relative modes, translating, and inserting or
removing the pole at the other endpoint costs \(O(k^4D_*)\) in log norm.
Indeed the endpoint moduli, their separation and the disk radii have
absolute logarithms \(O(k^4)\), and the required binomial and
negative-binomial coefficients are at most \(2^{2D_*}\). These bounds
verify the endpoint norm conditions required in \lref{9345}{9367}{the
calibration argument}.

For the tail estimate the band gives the same lower and upper anchors
for every endpoint. Include both cap tests and the signed swaps of an
endpoint with each of \(m\) fresh copies of the lower anchor. The middle
shear of the swap is fixed by the lower cap and the reverse shear is
tested by moving the anchor to the upper cap and back. The geodesic mean
of the swapped products has distance \(d(x,c)/\sqrt m\) from the
all-anchor product, where \(x\) is the endpoint state and \(c\) the
lower anchor. The cap tests bound \(d(x,c)\) uniformly, so finitely many
such tests at each accuracy suffice for \lref{9397}{9486}{the
quadratic-tail argument}. Its conclusion explicitly permits other capped
endpoints with the same estimates. Baselines and readings invariant
under monodromy also admit the calibration, by \pinpoint{9488}{9504}{the
partition argument}. In particular it applies to the vertical reading of
each auxiliary extension.

At every fixed recentering depth the preparations thus achieve arbitrary
signal accuracy with each new mode returned to the origin. The
transports add only a bounded number of errors, since they are
isometries after local centering. The estimates are simultaneous for
each finite family once the endpoint geometry, including the phases, has
been fixed.

\section{Arithmetic at the cyclotomic endpoints}\label{radical}
We first estimate the coefficients of the gates and their inverses
before imposing the sampling conditions. Write \(Z\) for the list of
series parameters in this section, and \(n_v\) for the normalized local
degrees. For a gate or its inverse \(\sum_I C_I Z^I\), use the bounds
\begin{equation}\label{cost}
 I_z\ge-m_z,\qquad
 \log^+\|C_I\|_v\le b_v+\sum_z h_{z,v}(I_z+m_z),\qquad
                       H(z)=\sum_v n_v h_{z,v}.
\end{equation}
These are operator norms, Euclidean at infinity and sup norms at finite
places. The indices belong to a fractional mesh fixed at each \(k\). The
poles, offsets and slopes will be used in Section~\ref{selection}. At
the common endpoint an exceptional factor is a nonunit at \(p\), while
the corresponding sheet on the arc has a zero at the origin. These two
cases require different local expansions.

\subsection{Arithmetic expansions near the moving endpoint}\label{g:near}
For the label modulus we take \(N=\ell^\nu\) with \(\log N=O(\log k)\).
Write \(b'\) for a sheet in \(\Z/N\Z\), to avoid confusion with the
scale \(k\) and the substitution exponent \(b\). For a permutation
\(G_0\) of order dividing \(N\), set
\[
 y^{[G_0]}=\sum_{l=0}^{N-1}
       \left(N^{-1}\sum_{i=0}^{N-1}\epsilon_N^{-li}G_0^i\right)
       (y^{1/N})^l .
\]
For the primary gates let \(G_{a,j,b'}\) denote the simultaneous
operation of Lemma~\ref{contact} on polynomial vectors, or the ordinary
shear of Section~\ref{onecase}, on that sheet for \(d_a h^j\). The frame
formula uses the dual permutation of this operation. Set
\(r_{\max}=\max_i r_i\), omitting the terms with \(j\ge r_i\) in each
factor of type \(i\). With translation on the right, the remaining part
of the frame is the product of commuting factors
\begin{equation}\label{g:frame}
 \prod_{0\le j<r_{\max}}\prod_{b'\bmod N}
  \big(1-\epsilon_N^{-b'}d_a^{1/N}h^{j/N}\big)^{[G_{a,j,b'}]} .
\end{equation}
Taking \(d_a\) as the moving coordinate gives the finite cover and
monodromy of \lref{9555}{9649}{Lemma~10.1}. We need estimates for both
signs of this product. The Taylor variable \(v\) replaces the moving
coordinate by \(d_a(1+v)\), with \(h\) fixed.

\lead{Deep start}
To apply cyclic differences to a product, allow all additions generated
independently at one position by the monomial operations with integral
coefficients. Any two such off-diagonal maps have zero product, and the
groups of additions in different positions commute. Equivalently we can
use the direct product of these abelian groups, acting by multiplication
of their permutations. A character of its image pulls back to a product
of characters on the separate groups. The entries for a single position
are integral polynomials in \(b'\) of degree at most \(r_{\max}-1\), by
the choice of \(C\). The character exponents are therefore polynomials
modulo one of at most this degree. Indeed expand the integral addition
in powers of \(b'\) and apply the character to each coefficient, in the
group enlarged to contain these coefficients if necessary. A character
on a subgroup extends to the enlarged group by divisibility of
\(\Q/\Z\). Each group has exponent dividing \(N\), so the powers are
periodic modulo one. Their \(r_{\max}\)th cyclic differences are
integral, also for the inverse action. This proof avoids estimating the
entries of the product as if it were a single additive shear.

Applying \lref{9671}{9685}{Lemma~10.2} and \pinpoint{9749}{9768}{the
subsequent projector argument} gives a summed slope \(O(\log N/N)\) in
\((d_{a,0}h^j)^{1/N}\), hence \(O(1+\log N)\) in the actual deep
variable. The stationary factor of a term of degree \(l\) is
\(h^{jl/N}\). Its unit estimates are charged to \(l/N\) in the deep
variable and to the ordinary slopes in the ramp and arc variables. All
finite slopes obtained in this way vanish at \(p\).

\lead{Common endpoint}
Put \(s_{a,b'}=\epsilon_N^{-b'}\xi^{a/N}\), using the root in \(\mu_q\).
The scalar under a radical in \eqref{g:frame} is
\[
 (1-s_{a,b'})
 \left(1-\frac{s_{a,b'}}{1-s_{a,b'}}
    \big((1+v)^{1/N}(1+u\alpha_*^P)^{j/N}-1\big)\right).
\]
If \(b'\ne0\) then \(1-s_{a,b'}\) is a cyclotomic unit, since the order
of \(s_{a,b'}\) has two distinct prime divisors. If \(b'=0\) its
possible nonunit valuations are at \(p\) and bounded independently of
\(N\). At all complex embeddings \(|1-s_{a,b'}|\gg_q N^{-1}\), whereas
the perturbation in parentheses after the fraction is \(O((|v|+|u|)/N)\)
on a fixed sufficiently small bidisk. Thus the parenthesized unit has
powers with bounded archimedean slopes. At the finite places use the
binomial estimate
\[
 \log^+\left|\binom{\gamma}{j}\right|_q
 \le \begin{cases}
       j(\log N+\log\ell/(\ell-1)) & q=\ell,\\
       0 & q\ne\ell
     \end{cases}
                  \qquad(\gamma\in N^{-1}\Z).
\]
Including the fixed valuations at \(p\), this gives summed slopes
\(O(1+\log N)\). The constant radical is included in the offset and is
chosen independently of \(j\).

\lead{Arc, nonzero sheet}
Take the binomial roots of \(D_a(T)\) and \(h\) at \(1\), then factor
out \(1-\epsilon_N^{-b'}\), a \(p\)-unit for \(b'\ne0\). The same
argument applies to the remaining unit using the bound
\[
  |D_a(T)^{1/N}(1+v)^{1/N}h^{j/N}-1|
            \ll (|T|^{m_a}+|v|+|u|)/N
\]
over \(\C\) near zero and \(|1-\epsilon_N^{-b'}|\gg N^{-1}\). The only
possible nonunit valuation of \(1-\epsilon_N^{-b'}\) occurs at \(\ell\),
with additive valuation at most \(1/(\ell-1)\). In particular the
resulting finite slopes vanish at \(p\).

\lead{Arc, zero sheet}
To isolate the zero on the singular sheet, rescale \(v=T^{m_a}V\) and
factor the resulting power series as
\begin{equation}\label{g:factorU}
 \begin{split}
 1-D_a(T)^{1/N}(1+T^{m_a}V)^{1/N}(1+uT^P)^{j/N}
       &=\frac{T^{m_a}P_a(0)}{N}\,U_{a,j}(T,u,V),\\
 U_{a,j}(0,0,0)&=1 .
 \end{split}
\end{equation}
The inequality \(m_a\le P\) ensures divisibility by the displayed power
of \(T\). Since \(P_a(0)\) and \(N\) are \(p\)-units, \(U_{a,j}\) and
all its powers with exponents in \(N^{-1}\Z\) have \(p\)-integral
coefficients. At other finite places division by \(T^{m_a}\) shifts the
total degree by a fixed amount. In each positive total degree \(d\) one
may bound \(d+m_a\) by \((1+m_a)d\), so this shift is absorbed in slopes
of summed size \(O(1+\log N)\). The outer binomial expansion preserves
such a bound because \(U_{a,j}-1\) has positive total degree. Over
\(\C\), after multiplication by \(N\) the numerator is uniformly
\(O(|T|^{m_a})\) on a fixed small polydisk. After division, the units
with constant term one are uniformly close to one on a smaller polydisk,
by Cauchy's estimates. This gives the same uniform control of powers
with exponent of modulus at most one, including the negative powers.

Taking the \(N\)th root in these coordinates gives the expression
\[
       t^{bm_a/N}\,(P_a(0)/N)^{1/N} U_{a,j}^{1/N}.
\]
After specialization to \(u=V=0\), all the units become independent of
\(j\). Undoing the rescaling of \(v\) costs a pole \(t^{-bm_a i}\) at
Taylor order \(i\). In the product use one rescaled variable for the
whole block. The order is the \emph{total} Taylor order, so the cost is
\(O(D_*)\) for the first \(D_*\) coefficients. The prefactors and their
inverses add only a fixed-\(k\) pole on the root mesh, so the pole order
has no term proportional to \(ND_*\).

\lead{From the scalar factors to the gates}
The Fourier projectors cost only fixed-\(k\) offsets, since their
entries are averages of permutations and the group is fixed before
replication. At infinity apply Cauchy's estimate on a smaller polydisk
to the full product and its inverse. At finite places use a common local
majorant for each factor. Taylor extraction up to \(D_*-1\) and
re-expansion between the two endpoints use the ordinary binomial
coefficients and Laurent powers of the endpoints in
\pref{9238}{9265}{the Taylor gate formula}. The unit powers of
\(D_a(T)\) of size \(O(D_*)\) cost \(O(D_*)\) in archimedean offset,
with integral expansions at \(p\). The expansions are regular in each of
the error coordinates. The resulting additional summed offset has the
form
\[
              C_k+O\big(D_*(1+\log N)+\log(2D_*)\big),
\]
where \(C_k\) does not depend on the replication parameters. The
\(t\)-slope contributed here is \(O(1+\log N)\) in the weighted sum and
zero at \(p\). With the order of limits of
\lref{6165}{6238}{Theorem~8.1}, the fixed-\(k\) offsets and pole orders
disappear first. The normalized offset is then \(O(k^{-9}(1+\log N))\),
the matched pole contribution is \(O(k^{-8})\), and the pole at \(t_*\)
costs \(O(k^{a-9})\). Bounding both signs also bounds the normalized
logarithm of the absolute determinant as in
\lref{9992}{10006}{Lemma~10.3}.

For calibration we continue the frame on the finite cover obtained by
adjoining the coordinate roots and the indicated radicals. We work on
the component containing the initial germ. These roots and their
inverses are regular away from the punctures and meromorphic on the
smooth completion. A zero of the sheet argument in \eqref{g:frame} is
simple in the moving root coordinate, and the positive loop acts by its
shear. A loop about zero acts by translation and permutes the sheets by
conjugation, as in \lref{9591}{9626}{Lemma~10.1}. At fixed \(k\) the
pole divisors of the frame and inverse are bounded by the sums for this
finite list. Their compact-subset bounds follow by expanding the
projectors as finite sums of norm-one permutations. An arithmetic choice
of radicals at the endpoint need not be on that component.
Section~\ref{markings} compares the two endpoint germs by an external
constant permutation, so the calibration only uses the component on
which it was proved.

\subsection{Other gates and simultaneous bounds}
For a pure logarithmic transport the translation frame involves only
powers \(z^{i/N}\), \(0\le i<N\), with the opposite signs for its
inverse. At a series unit with constant one the corresponding binomial
series has zero slope at \(p\). For \(\xi_l,D_a,V_a\) and, when used,
the truncated \(X(t^b)\) plus its error, a fixed polydisk about zero
keeps these units in a compact neighborhood of one independently of
\(k\). The binomial denominators at \(\ell\) cost \(O(1+\log N)\) per
degree, and the same bound applies to \(1+g\).

For an auxiliary monomial let \(l\) be its positive ramp degree, \(j\)
the \(t\)-degree and \(d_B\) its digit exponent. A term of degree
\(h_0\) in the marked \(N\)th root of that monomial contributes
\(lh_0/N\) in the ramp. The cyclic difference bound used above therefore
costs \(O_R(\log N/l)\) per ramp degree. On a block of clock polynomials
a shear coefficient is an integral linear combination of the
coefficients of \((Z_m-a)^{r_0-1}P_\nu\), with \(P_\nu\) a lattice basis
vector. It is polynomial in the sheet index \(a\) of degree at most
\(r_0-1\). On a character of the finite abelian group of additions the
exponent modulo one consequently has vanishing cyclic difference of
order \(r_0\). Use the maximum of the finitely many possible orders
after combining repeated monomials.

At the common point, a stationary algebraic factor \(q^e\) costs
\(|e|\,|\log|q|_v|/l\) per ramp degree. Summing over places gives
\(2|e|\operatorname{ht}(q)/l\), with all the heights fixed in advance.
In the series substitutions the stationary powers have exponents
\(O_R(lh_0/N)\), except for the separated digit and \(t\) powers. Their
archimedean costs are bounded by a fixed multiple of \(lh_0/N\) by
Cauchy's inequality on the fixed polydisk. At finite places one uses
binomial coefficients as above. In particular this works for
\((1+uT^P)^\theta\) with \(|\theta|\ll_R lh_0/N\) while the moving
variable has value \(u_0\). The archimedean cost is charged to \(u_0\),
and the price for coefficients of positive \(u\)-degree is charged to
\(u\). At the final endpoint we first take relative derivatives in the
two-variable estimate and then restrict to the diagonal.

Write \(L_N=1+\log N\) and restrict each sum to the variables present.
The bound on \(d_B\) gives the following simultaneous majorants for the
final gates in either direction
\begin{equation}\label{major}
\begin{aligned}
 H(u)+H(u_0)&\ll_R k^{6a_+}+L_N,&
 \sum_a H(d_{a,0})+H(\text{error})&\ll_R L_N,\\
 H(t)&\ll_R k^{a_-/2}+L_N &&\text{on the arc},\\
 H(g)&\ll_R L_N,&
 \sum_v n_v b_v&\le C_k+O_R(D_*L_N+\log(2D_*)).
\end{aligned}
\end{equation}
We charge the \(j k^{a_-/2}\) cost on the arc to \(jh_0/N\) in \(t\),
while at the common point \(j=O_R(l)\). For the long products one takes
a common local majorant and uses the maximum inequality at finite
places. At infinity shrink each radius once by a fixed factor, then
bound the entire product on these circles. The number of factors affects
only the offset \(C_k\), independently of \(n_*,B_{\rm cloud}\), leaving
the slopes unchanged.

In taking a relative Taylor coefficient of order \(i\), a monomial of
total moving degree \(\theta\) is multiplied by \(\binom{\theta}{i}\).
Its finite cost is at most \(O(iL_N)\) at \(\ell\) and zero elsewhere. A
relative circle of radius \(1/2\) at infinity costs \(O(i)\) plus a
constant times the degree, which the slopes absorb. The change of
relative basis has the explicit coefficients
\[
        \binom ji\left(\frac{\beta-\alpha}{\alpha}\right)^{j-i}
                      \left(\frac\beta\alpha\right)^i,
                     \qquad 0\le i\le j<D_* .
\]
Expanding gives powers of the ratio with absolute coefficient sum at
most \(4^{D_*}\). At an algebraic endpoint the height cost is
\(O_R(D_*)\), and the preceding argument with exponent \(O(D_*)\) gives
the same bound for a series unit. The arrays of Taylor coefficients have
operator norm at most \(D_*\) times the maximal block norm at infinity,
giving the logarithmic term in \eqref{major}. This is the calculation of
\lref{9919}{9964}{Lemma~10.3} with the extra stationary unit and the
primary endpoint included. Poles can occur only in
\(t,u,u_0,(d_{a,0})_a\), with orders \(O_R(D_*+1)\) apart from
fixed-\(k\) terms. In particular the error coordinates remain regular.
At the specialized arc place every final gate and inverse has integral
coefficients after these poles are cleared. In particular \(P_a(0)\) is
a \(p\)-unit, the digit base is a \(p\)-unit and every projector
denominator is a power of \(\ell\). Translations of the monomial
lattices are realized by permutations and introduce no denominators. For
the gates on the arc we may therefore take all local slopes and offsets
at this place to be zero.

\section{Computing the change of marking}\label{markings}
Following the conventions of \lref{8757}{8782}{Lemma~9.4} and
\pinpoint{9591}{9642}{Lemma~10.1}, we compute the action on vector
coordinates and use the contragredient permutations on labels. The
translation \(T_d\) sends a polynomial in normalized logarithms to its
translate by \(-d\), and \(S_\chi\) on an offset-\(D_0\) block sends
\(P(Z)\) to \(\chi^{-D_0}P(Z/\chi)\). On \eqref{block} use
\(D_0=|L|(R+1)\) and include every private variable, translating it by
the displacement belonging to the corresponding \(d_a\). For the shear
at \(d_a h^j\), put \(b'\) for the sheet index. The basic conjugations
are
\[
 \begin{aligned}
 T_vG_{a,j,b'}T_v^{-1}&=G_{a,j,b'+v_a+jv_h},\\
 S_\chi T_v S_\chi^{-1}&=T_{\chi v},&
 S_\chi G_{a,j,b'} S_\chi^{-1}&=G_{a,j,\chi b'}^{\chi}.
 \end{aligned}
\]
They hold on each position by substitution and homogeneity as in
Lemma~9.4. The other private variables are untouched by the given
addition. Passing to the product preserves the power on the right by
commutation.

\subsection{Changes of the relative germs}
Write \(v_x\) for the displacements of the coordinate roots at an
endpoint \(x\), in units of the reference generator, and \(v_{\rm st}\)
for the stationary part. Write \(\chi\) for the power taking the
reference generator to the embedded one. For an endpoint \(x\) of a
transport, combine the two changes in the operator
\(C_x=S_\chi^{-1}T_{v_x}\). In a primary transport moving \(d_a\), write
\(u_{a,b'}\) for the additional exponent in reference units of the
radical on the embedded sheet \(b'\) at its final endpoint. For this
definition the reference sheet has first been reindexed for the
coordinate displacement and generator. We will verify below that the
additional exponent is independent of \(j\). We can now express the
change of the entire frame as
\begin{equation}\label{changegerm}
 H_x=\prod_{j,b'}G_{a,j,b'}^{u_{a,b'}/\chi},\qquad
 \cF'_x=H_x C_x\cF_x T_{-v_{\rm st}}S_\chi .
\end{equation}
Take \(H_x=1\) at the deep start and at both ends of all pure
logarithmic and auxiliary gates. The first product acts in embedded
labels, and omitting \(H_x\) recovers the reindexing in
\lref{9615}{9643}{Lemma~10.1}. Multiplying a radical by the \(l\)th
power of the embedded generator multiplies the frame on the left by
\(G_{a,j,b'}^l\). The ratios are constant as relative germs by
uniqueness once the constant roots are prescribed. Because the
correction is constant, it acts in the same way on every Taylor mode.
The right factor in \eqref{changegerm} is identical at both ends, so
cancels on the vector polynomial of degree below \(D_*\). The left
factors operate on labels alone in every Taylor mode. Thus the gate from
\(x\) to \(y\) changes by \(H_y C_y\) on the left and \((H_x C_x)^{-1}\)
on the right. At a logarithmic start all roots are one, and the change
of generator on an index-\(i\) line is the corresponding Tate change. At
adjacent endpoints the \(C_x\) cancel, and the extra factor from a
completed primary gate commutes with every later gate in embedded
coordinates. Indeed the shears commute, and a later moving translation
in \(d_{a'}\) with \(a'\ne a\) fixes the sheet index for \(d_a h^j\).
Hence the permutations commute with each projector and with the
subsequent Taylor matrices. They act on labels in each mode, so this is
true also with all earlier modes present. This gives the single terminal
change back to reference coordinates
\begin{equation}\label{conj}
             T_{-v}S_\chi\prod_{a,j,b'}G_{a,j,b'}^{-u_{a,b'}/\chi}
\end{equation}
with the terminal displacements \(v\). These formulas compare arithmetic
and coherent analytic germs without demanding that a single continuation
realize the arithmetic radicals.

Applying the product in \eqref{conj} first gives the increment
\(\Delta_i Z_h^R\) on the top input of type \(i\), where
\begin{equation}\label{increment}
  \Delta_i=-\frac{C}{e_i!\chi}
                    \sum_{b'}(-b')^{e_i}\sum_a w_{ia}u_{a,b'} .
\end{equation}
Lemma~\ref{g:shear} applies at every position with \(\chi^{-1}\) read
modulo \(N\), and the choice of \(C\) makes the formula integral. On the
product of the factors the same operations replace \(y_i\) by
\(y_i+\Delta_i\) everywhere, since at each position only one addition
survives. In particular this includes all the terms where several
positions are replaced, with their proper multiplicities. The operations
fix pure outputs pointwise before translation and scaling. The latter
two actions agree on the pure outputs of both systems. They also act on
their totals in \eqref{test}, because the insertion \(\iota\) commutes
with them.

\subsection{The common point at infinity}
Use \(\theta_a\) in the chosen complex embedding, with the bounded
continuation fixed in Lemma~\ref{primeenergy}. The displacement between
the arithmetic \(N\)th root of \(\xi^a\) in \(\mu_q\) and the reference
root \(\exp(\tau\theta_a/N)\) is \(v_a\equiv-\theta_a\bmod N\). If the
first root has argument \(\theta_a'\) in turns, then
\(N\theta_a'-\theta_a\) is an integer and \(q\theta_a'\) is integral.
The congruence follows since \(q\) is prime to \(\ell\). The \(h\)-root
is based at one, so \(v_h=0\) and the normalized arithmetic input
becomes \(\chi^{-r_i}E_i^\circ\) under \(T_{-v}S_\chi\).

At \(u=0\) the reference radicals agree across \(j\) for each \(a,b'\),
by using the same path for all these terms. The arithmetic roots also
agree across \(j\), including in the zero sheet. After reindexing, the
quotients remain constant along the deformation in \(u\) and in the
Taylor variable, proving independence from \(j\). For the polynomial
family and for the single input of Section~\ref{onecase}, the effect of
\eqref{conj} is
\begin{equation}\label{infty}
 \vct_{\rm arith}(\yy)\longmapsto
     \chi^{-r}\vct_{\rm common}
             \big((\chi^{n_i}(y_i+\Delta_i))_i\big).
\end{equation}
The unrestricted subspace at infinity is fixed and rational, with the
intersection lattice described in Section~\ref{basis}. All requests have
the same invertible change \(M_\infty\) on the retained coefficients,
given by \eqref{infty}. The internal entries \(\Delta_i\) require no
bound when reading \eqref{cuts}.

\subsection{The arc at infinity}
The root of \(D_a(T)\) is based at one, so \(v_a'=0\). For \(b'\ne0\)
take the constant root of \(1-\epsilon_N^{-b'}\) independent of \(a,j\).
On continuation from the interval \(0<d<1\) the ratios to these roots at
\(d=1\) also agree for all \(a,j\). One may use a sufficiently small
neighborhood for the nonzero sheets since \(|T|\) decays faster than any
power of \(N^{-1}\). Any such common multiplier contributes zero in
\eqref{increment} by \(\sum_a w_{ia}=0\). On sheet zero the ratios can
depend on \(a\), but are independent of \(j\) by \eqref{g:factorU} and
the common path at \(u=0\). On that sheet the factor \((-b')^{e_i}\)
annihilates all the terms because \(e_i>0\). Displacing the root of
\(t\) by any turn at level \(N\) leaves the polynomials in the
restriction unchanged. The resulting arc action therefore preserves the
line \(e\cc=0\). The same action preserves the guard equations because
the clock and guard roots are based at one and all designated monomials
have equal total index.

\subsection{Specialization at the receiver}
Evaluate the arc parameter at \(t_*\) with a fixed compatible root. As a
value of a parameter, this root is independent of the request. For the
algebraic constant in the common system the embedding is applied also to
its prescribed roots. The field \(E\) contains all fixed endpoint
values, including \(x_*\) if used, but need not contain the
level-dependent radicals. At \(t_*\) the binomial \(N\)th root of
\(D_a(T)\) is \(\xi^{a/N}\), by uniqueness of the root congruent to one.
At \(u=0\) on sheet \(b'\ne0\) choose the common-point radical
\[
     \delta_{b',N}
       \left(\frac{1-\epsilon_N^{-b'}\xi^{a/N}}
                  {1-\epsilon_N^{-b'}}\right)^{1/N},
       \qquad \delta_{b',N}^N=1-\epsilon_N^{-b'} .
\]
Use the same \(\delta_{b',N}\) on the arc and the root of the ratio
congruent to one at \(p\). The series for the ratio converges throughout
the open unit disk, and the value at the center determines the radical.
The choices therefore agree with the arc series to every Taylor order.
For the zero sheet the value of \(t^{1/N}\) and the root of \(P_a(0)/N\)
can change a scalar root, independently of \(j\) at \(u=0\). At the
matched \(p\)-adic ramp radius the perturbation is smaller than
\(|1-\xi^{a/N}|_p\). The relative derivatives there come from the same
germ up to the constant already eliminated on sheet zero.

The action of \(\sigma\in G_E\) carries the reference generator to
\(\epsilon_N^\chi\). In the common product over \(a\) with exponents
\(w_{ia}\), the zero sum of the weights cancels both the factors
\(\delta_{b',N}\) and their conjugates. Before conjugation the product
is exactly \(D^*_{i,b',N}\) of Section~\ref{action}. In the arc
calculation only the coefficients are conjugated, including
\(\delta_{b',N}\), and \(t\) is then evaluated at the fixed \(t_*\). The
near-one factor there uses \(\epsilon_N^{-\chi b'}\), and its weighted
product is \(D^*_{i,\chi b',N}\). Since \(v_a=v_h=0\), the resulting
formula for \(b'\ne0\) is
\[
               \sum_a w_{ia}u_{a,b'}=b_{i,b'}(\sigma)\pmod N .
\]
After removing \(\chi^{-r}\), the change of parameter in \eqref{infty}
has constant term
\[
         \chi^{n_i}\Delta_i=-\frac{C}{e_i!}\chi^{e_i}
                           S_{i,N}(\sigma)=b_i(\sigma)\pmod N.
\]
The inverse terminal permutations account for the minus sign, while the
sign in \((-b')^{e_i}\) in \eqref{increment} persists even when \(n_i\)
is even. This proves that the common change on the retained coefficients
is
\begin{equation}\label{placeaction}
              M_\sigma=\chi^{-r}\RR(\sigma)\pmod N .
\end{equation}
For the arc we use the embedded series roots themselves in reference
indexing. The only change on the retained coefficients is the diagonal
with entries \(\chi^{-r+w(\delta)}\), which preserves \(e\cc=0\).

\lead{Shared registers}
The values of \(u,u_0,d_{a,0}\) and the private seed variables are
shared, as are their chosen roots. Use the same root of the digit base
and the series roots of \(h,D_a,V_a,\xi_l\) on the arc. In the one-value
case \(x=x_*\) exactly at the specialization by the prescribed error.
Root translations in \(t,v_a,x,\xi_l\) for the common system do not
enter the prescribed polynomials. In particular a common guard test uses
only its scalar and the guard variable. The additional monomials of a
guarded arc test use clocks with split roots. Every auxiliary argument
at \(p\) has positive valuation at both ends, by its positive ramp power
and the units just listed. Thus its sheet factors are on the binomial
branches there.

After \eqref{changegerm} the matrices of shared gates coincide entry by
entry, including relative Taylor coefficients. This uses exactly the
same earlier mode placements, the same seeds and the same passive
factors, before the metric limits, as in \pref{10186}{10223}{the
identification after Proposition~10.4}. This isometry of labels
identifies the primary object, the pure outputs and all ordinary
auxiliary columns shared by the two calculations.

Finally at receiver \(j\), \(e\RR(g_j)\widetilde z_0\) agrees modulo
\(\ell^{m_1}\) with \(e M_{\sigma_j}\) up to a unit. On \(\ell^a V_k\)
the discrepancy is invisible modulo \(\ell^b\) when \(b-a\le m_1\).
Every change preserves divisibility of the full vector, giving the
correspondence with \eqref{geomrows} for the tests prescribed before
sampling the embeddings.

\section{Selecting the comparisons simultaneously}\label{tests}
To identify the inputs and outputs at \(p\), we prescribe tests for the
structural maps along with the lengths of the extensions.

\subsection{The three families}
Write \(\COne,\CTwo,\Arc\) for Common~1, Common~2 and Arc in
\lref{5981}{6024}{Section~8}. Use one number field \(E\) as in
Section~\ref{centers}, with a fixed complex embedding extending the one
needed for the constant seed families. The embeddings of the growing
fields at infinity are otherwise unrestricted. Use \(d^2\epsilon<a_+\)
and the short precision \(m_1=\lfloor\epsilon\log_\ell k\rfloor\) of
Section~\ref{sampling}. All decisions depending on \(z_0\) are given by
rules for every possible request. No other choice of a test will depend
on the sampled data.

\lead{The common tests without the guard}
Include the pure final outputs, the primary system with its logarithmic
starting blocks, every ordinary auxiliary extension and domain and the
split starts. Take the pure inclusions and the auxiliary input
projections, together with the inclusions of individual inputs and their
outputs into the joint extension. For vector outputs also take the
projections onto the component extensions. Test the simultaneous
vanishing of all nonpure primary positions and zero input in each
ordinary extension. For the ordinary ranks include zero outputs for
\(\calH\), the ideal list separately, the monomials, the columns \(Gm\),
the unit and their paired versions in Section~\ref{columns}. Use the
full product of the primary and ordinary auxiliary systems subject to
\eqref{wired}. For each interval of a fixed partition also take the
intersections with the two conditions in \eqref{cuts}. The partition has
boundedly many intervals, each containing at most \(m_1\) digits. Only
the row tests use the specified coset, so \(\COne\) applies to the whole
family.

\lead{The common tests with the guard}
Take the pure guard system and its restriction to the top monomial,
together with the offset-\(D_g\) scalar and its unit extension. Include
the two structural arrows and the vertical restriction. For the
zero-output test equate the scalar to the top guard coordinate. Here the
output is the \emph{full} polynomial block, including \(t,h,d_a,v_a\),
the clocks and \(x\) if used. The point, all digit codes, the integer
\(M\), the degree cutoff, the full output preparation and the test are
fixed before the random \(z_0\). Since these data are independent of the
request and of any varying approximation, \(\CTwo\) applies to the full
system. The enlargement in \lref{11899}{11968}{the proof of
Proposition~12.5} is needed there to accommodate a varying point.

\lead{The arc tests}
Include the matched primary and ordinary expressions and all their
structural arrows. For each auxiliary expression below take its full
extension on unrestricted blocks, the split start and the pure final
input and output. Include the structural arrows and the three distance
comparisons of Section~\ref{vertical}. Include the full guard and the
simultaneous graph from its top coordinate to the designated monomials,
with either sign as required. Include zero-output restrictions on the
following joint extensions, with every indicated guard graph imposed.
\begin{enumerate}
\item the ordinary and guarded pairs \((1,g)\), separately and
together, for each ordinary vector \(g\) in the proof of
Lemma~\ref{images}.
\item the ordinary pairs \((m,Gm)\) on independent inputs,
together with the guarded pair \((q,Gq)\) for each divided series and
each required monomial multiple.
\item the guarded list \(\calH'\), the corresponding guarded
copies of the common columns, their components and the shared-input sums
and differences expressing the changes of rows and ideal generators.
\end{enumerate}
All pairs, including \((1,g)\) for a vector, have a fixed number of
output positions. Include the arc product of the primary extension and
the guarded extension for \(\calH'\), with the guard graphs,
\eqref{wired} and \(e\cc=0\). None of these tests in series coordinates
depends on a projection request. In the one-value case the error in
\(x\) specializes to the integral tail. In particular no comparison
couples the guard to a requested digit test.

\lead{Metric tests for the calculus}
For each family take disjoint copies as needed, on each product using
the same instructions for a repeated factor. Include identity
comparisons between repeated preparations on the named wires. For each
state or starting product take the distances to cold, both full anchor
rays and the two self-shears. Add the joint lower and upper controls
with fresh testers and the shear for each specified arrow. A shear for a
map \(f\) is the label permutation induced by \((x,y)\mapsto(x,y+f(x))\)
on the product of its source and target. Include the subgroup readings
at every positive integer time, both orders of increments, a dense
countable set of thresholds and the accuracy and placement tests of
\lref{7373}{7445}{Section~8}. Use two disjoint placements of the
auxiliary registers of every prepared state. This includes the starting
and ending states and the reading and its translate in
Section~\ref{vertical}. For comparisons with a product, pad unused
registers by origins and keep all passive factors common. Close each
prescription under the finite equation and subquotient operations used
in the proof with fixed choices of sections. This is a countable family
of sequences of finite tests. Operations on already obtained images or
joins at a receiver use the length calculus there and require no further
arithmetic sampling.

For the joint auxiliary extension, operations on a given input are the
identical sums used for that input separately, with zero operations on
unrelated outputs. This makes each individual inclusion an actual flag
map in the bounded-winding marking. The coordinate changes act
diagonally on input blocks, and the shears into the outputs restrict to
the individual shears. These identities make the diagrams commute in
arithmetic labels. For the vertical inclusions and input projections,
the block triangular frame also gives commutativity, allowing us to
prescribe the arrow tests in advance. For the primary inclusion only the
pure output is used, fixed by all the additional shears. The proof of
Section~\ref{markings} gives the common identifications on this
subspace.

\subsection{Checking the comparison estimates}\label{selection}
\begin{prop}[One choice for all the tests]\label{choose}
Under the inputs of Section~\ref{inputs}, the preceding expressions have
supported realizations at all \(d\) receivers for one common complex
realization. The common reading distances agree and the arc reading
distances can only decrease. The specified arrows transfer, and repeated
shared formulas agree after the changes of Section~\ref{markings}.
\end{prop}
\begin{proof}
To check the arithmetic, sampling and approximation conditions, we first
collect the bounds for the final gates in the quantity
\[
 \delta=\sum_v n_v\left(\frac{\lambda b_v}{R_*}
                +\sum_z\frac{h_{z,v}+\mathbf1_{v\mid\infty}}{S_z}\right).
\]
At fixed \(k,n_*\) the offset \(C_k\) of \eqref{major} costs \(o_{B_{\rm
cloud}}(1)\) here. The other offsets contribute \(O_R(k^{-9} L_N)\)
after this limit, uniformly in \(n_*\). The contribution from the pole
orders satisfies the bound \(\lambda\sum S_z m_z/R_*=O_R(k^{-8})\). At
\(p\), with \(T_*=(\log p)/(b\varphi(q))\), the normalized actual pole
term of \(t\) is \(O_R(k^{a-9})\). All remaining poles are matched, and
the same bounds hold for the inverse operators.

For \(\COne\), condition on \(z_0\) and use \(\mathcal
D_1\le[E:\Q]k^{d^2\epsilon}\) from \eqref{density}. The required bound
in \lref{6165}{6238}{Theorem~8.1} follows from
\[
 \mathcal D_1 k^a(k^{-1}+\delta)
 \ll_{R,E} k^{d^2\epsilon+a}
      \left(k^{-1}+k^{-9}L_N+
                    \frac{k^{6a_+}+L_N}{k^s}\right)=o(1).
\]
For \(\CTwo\) we first average over \(z_0\). Since the tests are fixed
and \(\mathcal D_2=[E:\Q]\) is an exact marginal bound, the additional
weighted term is \(O_R([E:\Q]L_N/H_k)=o(1)\). On the arc one needs
\(\delta=o(1)\) without either density factor. The extra \(t\)-term is
\(O_R((k^{a_-/2}+L_N)k^{-a})\), which tends to zero since \(a\ge a_-\).
At the specialized place the local slopes vanish and the error variables
are regular, giving \(h_{t,v}\le T_*-c_*\) and \(k^a h_{z,v}/S_z=o(1)\)
for \(z\ne t\).

To check the determinant condition in the same source let
\(\beta=\lambda\) at infinity and \(k^a\lambda\) at \(p\). For common
gates discard places where the normalized offsets or the slope-to-depth
ratios with this parameter exceed a tolerance tending to zero
sufficiently slowly. Markov's inequality and the weighted bounds just
proved give vanishing discarded probability with the indicated
conditioning. The complex embedding has only a fixed density loss for a
fixed list. On the remaining places, summing \eqref{cost} by geometric
series at infinity and taking maxima at finite places bounds
\(\beta\log^+\|U^{\pm1}\|_v/R_*\) by \(o(1)\). The contribution from the
mesh vanishes in the cloud limit. For the arc at \(p\) use the actual
pole estimate and integrality instead. For a matrix of dimension
\(d_U\), these two inequalities imply
\[
             \frac{\beta}{d_U R_*}\big|\log|\det U|_v\big|=o(1).
\]
In particular local centering of the final gates has vanishing effect.
This argument estimates gates at their arithmetic values, before any
isometry changing the marking.

For the Tate preparations we use \lref{8260}{8291}{Proposition~9.2} on
the entire finite set of indices and markers. Since the seeds depend
only on private deep variables and fixed data, we can estimate them
separately before applying the final gates. Their mode counts satisfy
\(\lambda D_{\rm seed}\le 2\sqrt{\log k}\) and their normalized matched
pole bound is \(O(1)\). The errors in the separate comparison tend to
zero even after the \(\COne\) loss, by \pinpoint{13143}{13312}{the seed
estimates in Appendix~B}. For instance at the specialized arc place the
cusp contribution for a depth \(C_{\rm cusp} k\) satisfies
\[
 \frac{k^a h_{{\rm cusp},v}}{C_{\rm cusp} k}\ll k^{a_+-1}(1+\log k),
       \qquad \frac{k^a\lambda b_v^{\rm seed}}{R_*}
                             =o_{B_{\rm cloud}}(1).
\]
Taking the maximum of the slopes separately for each variable leaves the
slope in \(t\) and the absence of error poles unchanged. We include the
internal comparisons of seed expressions among the common tests. For odd
\(p\) we use binary preparations and permutations, while for \(p=2\) we
use the base-five construction of \pinpoint{12203}{12249}{Appendix~A}.
The chosen radix applies to both orientations and to every factor.

At fixed accuracy and recentering interval, the number of seeds, gates
and temperature groups is bounded, and the signal registers have log
dimension \(O_R(n_* B_{\rm cloud}\log k)\). At fixed \(k,n_*\) the
finitely many mode registers together contribute \(o_{B_{\rm
cloud}}(B_{\rm cloud})\). The remaining templates have temperatures
\(O_R(k)\) with constants depending on the finite tests. The arithmetic
field at a given \(k\) can include all the finite radicals, seed fields
and roots for the prescribed meshes. Increasing the mode and replica
numbers uses rational operations over this same field. The closed
exponent ranges give the same bounds for all retained rational exponent
pairs and dyadic seed amplitudes. The estimates for products and
inverses in Lemma~\ref{prodread} thus also cover the bounded row
presentations used at each fixed accuracy.

\lead{Sampling and the order of the limits}
At infinity sample an extension of the fixed embedding and uniform
angles on the root circles, sharing each variable wherever it recurs. At
a receiver we use the law of Section~\ref{sampling} and the conditional
distributions of local functionals in \lref{7469}{7507}{the proof of
Proposition~8.5}, with common generic phases at \(p\). In particular the
law of the functional given the embedding does not depend on \(z_0\).
For the probability argument the only change is the joint law of the
requests. For each row the expectation bound of
\lref{6407}{6424}{Proposition~8.2} is \(O(k^{-1}+\delta)\) at infinity
and \(O(k^a(k^{-1}+\delta))\) at the matched \(p\)-adic radii, after the
cloud limit. The specialized upper bound on the arc is pointwise. For a
\(\COne\) row the bound is uniform after multiplication by \(\mathcal
D_1\) conditional on \(z_0\). For a \(\CTwo\) row the unconditional
bound is multiplied only by \(\mathcal D_2\).

For a fixed finite list and tolerance \(\varepsilon_0>0\), Markov's
inequality on each row and then on the exceptional private angular
measure costs at most a factor \(\varepsilon_0^{-2}\). Summing over the
rows and all \(d\) receivers gives a total failure probability tending
to zero, regardless of dependencies among the receivers. The failure
bounds, the fixed field and the uniform format meet the hypotheses of
the selection argument in \lref{7446}{7467}{Proposition~8.5}. It gives
one complex embedding and all \(d\) embeddings at \(p\), with successful
tests at arbitrarily large dyadic replica levels. The embeddings, the
local functionals and the shared nonprivate phases stay fixed through
the cloud limit.

Before sampling, we enlarge the finite lists slowly, including finite
rational meshes of exponents and the dyadic amplitudes. Take the cloud
limit first for fixed \(k,n_*\) in the row estimates. With the selected
data and the grid known, choose generic limiting \(a,s\) approached by
the retained mesh values. Let the seed amplitude tend to zero
sufficiently slowly. At each \(k\) choose a sufficiently high successful
replica level and take the cloud limit there. The scale limit precedes
removal of the fixed approximation tolerance and recentering bounds, as
in \lref{13320}{13460}{Appendix~B}. This order permits variation of the
finite fields, compactness constants and covering degrees with \(k\). It
also keeps the lower bound on \(\eta\) independent of the order \(R\).

\lead{Passage to supported states}
For each finite accuracy the seed approximations are simultaneous in
mean square over the private phases. The seeds can be averaged over
disjoint ancillary placements before the final gates. For \(q\)
placements the ideal ancillary contribution to the distance from the
origin is reduced by \(q^{-1/2}\), and convexity bounds the
approximation error by the mean of the errors. We fix the number \(q\)
of placements for each prescribed accuracy. The calibrations of
Section~\ref{energy} are independent of the private phases, act
trivially on all earlier auxiliary registers and return each new mode to
the origin within the prescribed error. Thus the geometrical
approximation hypotheses in \lref{7700}{7734}{Proposition~8.6} hold for
the whole list, including products, the controls and both placements.
The continuity in private angles is that of the unaltered seed actions.
By \lref{6262}{6281}{Theorem~8.1} the two common comparisons give
equality of the distances and the arc gives the upper bound.
Proposition~8.6 removes the auxiliary registers by its support argument.
The full anchors, arrow tests and controls now give the assertions of
\lref{5837}{5871}{Proposition~7.8}, including equal total sizes. The
identities of Section~\ref{markings} persist in this passage because the
common copies used the same seeds and placements.
\end{proof}

\section{Exactness of the inputs and outputs}\label{vertical}
We now use the metric comparisons to identify the images of the
structural maps. The transport of an object by any finite group
isomorphism is part of \lref{5237}{5267}{Proposition~7.5}. We need
height estimates when computing the induced flag in marked coordinates,
while the marking itself acts by permutation. In this section all
objects refer to the same choice of the data. We establish first the
exactness of the extensions on their full inputs, then the validity of
the restrictions to guards.

\begin{prop}[Vertical kernels]\label{vert}
Every full auxiliary extension with input object \(I_0\) and \(l\)
outputs has an exact column at each receiver, with projection \(I_0\)
and vertical \(O^l\). In the primary system the restriction to all
nonpure coordinates zero is \(O^o\). All copies of \(O\) agree after
identification of the markings.
\end{prop}
\begin{proof}
For the auxiliary case write \(U\) for the extension and \(B_0'\) for
the full wire of its \(l\) outputs. At infinity the block triangular
formula gives the flag maps \(O^l\to U\to I_0\) by inclusion and
projection. The vertical is exactly \(O^l\), since a basis of centered
output polynomials followed by the lifted input basis is simultaneous
with the vertical. Section~\ref{energy} gives tempered bounds for this
frame and its inverse in moving coordinates, so \(|U|=|I_0|+l|O|\).
Proposition~\ref{choose} preserves the arrows and total lengths, so the
zero-input restriction contains \(O^l\) and the projection lies in
\(I_0\).

\lead{The primary extension}
The pure subspace in \eqref{multiframe} consists of all the
\(L=\varnothing\) summands. The restriction of \(g\) there is the
ordinary centering matrix and its columns in those positions span that
very subspace. Thus the moving frame of Lemma~\ref{primeenergy} is
simultaneously adapted to this subspace and the ambient flag. By the
exact residue rule the pure restriction has length \(o|O|\), including
in the two-output case. Moreover the pure inclusion preserves flags and
markers and gives an arrow by \lref{8022}{8079}{Proposition~9.1}. The
additional multipliers in \eqref{conj} fix the pure vectors, and the
remaining changes agree with the pure logarithmic ones.
Proposition~\ref{choose} therefore transfers both this arrow and the
length of the restriction by the common two-sided test. Strict
monotonicity turns the inclusion into equality with \(O^o\). The shared
matrices of Section~\ref{markings} then identify the arc restriction at
the same receiver.

For an ordinary auxiliary system the common zero-input test likewise
identifies the vertical, and rank--nullity gives equality for the input
projection. The arc system uses the same ordinary column under this
identification.

\lead{The unrestricted auxiliary extensions on the arc}
For the remaining extensions the one-sided comparison suffices to
identify the vertical and the input projection. Take the preparation
\(S\) at \(u_0\) consisting of the separate input and output objects on
disjoint registers, including an unused mode register at the origin. The
last gate \(T\) takes this very preparation to \(TS\). For a positive
integer time let \(V\) be the template for restriction of the label to
\(B_0'\), padded by origins on the modes and auxiliary registers. The
following three pairs have the permitted formats of Section~\ref{tests}
\begin{equation}\label{three}
                        (S,V),\qquad (TS,V),\qquad (TV,V).
\end{equation}
The last comparison uses a single final gate on a template. A shear acts
on dual coordinates by \((o,i)\mapsto(o,i-C^{\rm t}o)\), while
translations and changes of generator permute the output labels. These
maps preserve the partition of the label set by output restriction. By
the invariant-reading calibration the last distance in \eqref{three}
vanishes in the geometric limit, hence also at the receiver.

Center \(T\) locally after evaluation, writing \(\widehat T\) for the
resulting isometry. The determinant bound makes this change negligible
on both operands. Already on the padded representatives at the receiver
we have
\[
       \big|d(\widehat T S,V)-d(S,V)\big|\le d(\widehat T V,V).
\]
The first two distances therefore have the same limit, directly from the
identity on padded representatives. The two placements and support
conclusion of Proposition~\ref{choose} identify \(S\) in the limit as
the split product and \(TS\) as \(U\). The output at \(u_0\) has the
same length as the terminal \(O\) by \eqref{alloc} and conservation.
Since this argument holds at every prescribed integer time,
\lref{5932}{5956}{Corollary~7.9} gives \(m_U(0\oplus B_0')=l|O|\). The
vertical inclusion and input projection now give equality as before.

Finally, the pure final output was prepared separately once for each
actual choice of the center. Its arrows into all the extensions were
included in the comparison, and the two preparations of this pure object
coincide in reference labels at the receiver. Thus the equalities just
proved identify the verticals as actual copies of the same object.
\end{proof}

\subsection{The guard and its unit}
Let \(V_g\) denote the pure polynomial system in the normalized
logarithm \(Z_g\) of \(1+g\), of offset \(R\) and degree bound
\(Q=Q_{\rm cl}\). Write \(U_g\) for the restriction to the coordinate
\(Z_g^Q\) and denote its marker by \(m_g=200D_g+E_{\rm aux}\).

\begin{lem}[The guard]\label{guard}
At each of the \(d\) receivers the length of the guard is
\begin{equation}\label{guardsize}
          |U_g|=2(J_{\rm band}-m_g)
                  +2\bigl(\eta_a R+(1-\eta_a)D_g\bigr).
\end{equation}
It maps simultaneously to the designated clock monomials on the arc. The
unit on this domain has rank \(wR\) modulo the full output.
\end{lem}
\begin{proof}
With \(z_g=\tau^{-1}\log(1+g)\), the constant term of \(Z_g^Q\) in the
centered basis is \(z_g^Q\). Replacing the centered constant vector by
this monomial gives a frame with both norms bounded by
\(k^{O(1)}\exp(O(Qk^aH_k))\). On the first and middle factors the bounds
of \lref{8022}{8050}{Proposition~9.1} hold by \(H_k=k^{o(1)}\), and the
resulting index is \(R\). On the third we may set \(z_g=0\), which gives
index \(D_g\). Thus the exact residue and the \(\CTwo\) comparison give
\eqref{guardsize}.

On the first two factors the target block for \(\nu\) starts at
\(D_g-|\nu|\ge R\). On the third factor at the arc point, each clock
logarithm is \(O(\exp(-c_* k^a))\). Replacing these logarithms by zero
gives the designated monomial index \(D_g\). The markers agree, so the
maps preserve the flags and weights. To specialize all maps, intersect
\(V_g\) with the top coordinate and impose all their graph equations in
the product with the target blocks. Projection to the top coordinate is
injective on this subgroup, and the arrows identify its image at
infinity with \(U_g\). At the receiver the image can only grow in
length, yet it lies inside \(U_g\) of the same conserved length. Hence
the image is the full guard for either choice of signs, as in
\lref{11697}{11757}{Lemma~12.4}.

To compute the rank of the unit, take the scalar of offset \(D_g\) and
the code for \(1\) without a nonconstant clock monomial. In the product
of its extension with \(V_g\), put the output equal to zero and identify
the scalar with the guard top. This subgroup is a line with the two
nonzero coordinates of marker \(m_g\). On the first factor its component
on the centered constant polynomial of the full output is
\(\tau^{-D_g}Mu\), up to the sign of the lift. Lemma~\ref{replace}
permits exact evaluation of this component, whose inverse has size
\(\exp(O_R(k^s))\). All other coordinates in the adapted frame are at
most this large. Replacing the constant output vector by the line
generator gives a simultaneous frame with the same bounds in both
directions and active index zero. On the middle factor the extension
splits, so we replace the centered guard constant by the line generator,
including the scalar coordinate. As in the preceding calculation, the
resulting vector has index \(R\). On the third factor the two
coordinates have identical index \(D_g\) and marker, and a bounded
diagonal change suffices. If \(Q=0\) these calculations use just the
constant coordinate of the guard.

By the residue rule the line restriction has length \(|U_g|-wR\). The
entire calculation, including the chosen \(M\) and every coordinate of
the full output, was prescribed in \(\CTwo\), so equality holds at all
\(d\) receivers. Proposition~\ref{vert} identifies this quantity with
the kernel length of the unit column on \(U_g\), so subtraction from
\eqref{guardsize} gives its rank.
\end{proof}

\subsection{Mixed expressions and shared inputs}
Each full auxiliary extension can now be pulled back to the simultaneous
graph just obtained. It gives a column on the whole guard, with the same
output kernel, by \lref{5711}{5736}{Lemma~7.7}. For an ordinary scalar
the identity is used as input map. A joint auxiliary extension has the
individual columns as restrictions, by the prescribed inclusions and the
exactness in Proposition~\ref{vert}. Indeed each individual column maps
into its restriction, and projection and the common vertical give equal
sizes. A column on a product domain is determined by its restrictions to
the individual inputs. Therefore independent inputs give the join of the
output images. Projections to components give the corresponding columns
by the same inclusion and size argument.

For a difference on a shared guard use two disjoint lists of operations
in the same unrestricted extension, and map the guard to their
designated monomials with signs \(+,-\). The two input inclusions
followed by addition of outputs give an inclusion of the difference in
this pullback. Both project onto \(U_g\) with identical vertical, so the
inclusion is equality. Taking both signs positive in the same
construction gives the sum of the columns. All such graph tests were
included on the original wires, with intermediate coordinates uniquely
determined.

To check the rank estimate, impose the graph equations and zero output
in the ambient product. Before we set the output to zero, each graph
carries the induced guard flags with marker \(m_g\). The guard requires
each of these steps, and every designated monomial admits it. Thus the
baseline for a zero-output solution is the sum of the domain lengths,
counting each guard once. At steps \(1\le i\le R\) every active scalar
is available, so Lemma~\ref{replace} identifies the remaining
codimension with the dimension of the span of their \(i\)-jets. The
factors \(\tau^{-R}\) and \(\tau^{-D_g}\) rescale entire columns, while
multiplication by the common unit \(Mu\) preserves the full jets,
including derivatives in \(u\). The clock corrections remove the
artificial variables from these jets. Above \(R\) the active guard
coordinate and all its designated copies vanish. On both dormant factors
the extensions split, so zero output costs nothing further.

The induced solution flag maps into the actual restriction by the last
assertion of \lref{8066}{8079}{Proposition~9.1}. This needs only a fixed
rational subgroup, which here is given by signed diagonal and zero
equations. One-sided comparison and subtraction from the conserved
domain length give precisely \eqref{rankbound}. Applied to a shared
difference with zero jets, they give rank zero, hence equality of
columns modulo the output. This proves the required mixed and shared
rules without assuming that the guarded auxiliary rank is conserved by
one-sided specialization.

\section{Completion of the argument}\label{end}
\begin{proof}[Proof of Theorem~\ref{newtransfer}]
Fix the exponent intervals of Section~\ref{choices} before choosing
\(R\). At the chosen order a single grid covers all the required ranks
and markers. By \lref{8022}{8033}{Proposition~9.1} the active weight
\(\eta\) satisfies \(\eta\ge\eta_*(1-a_+)>0\), a bound independent of
the growth of the output degree with \(R\) and of \(E_{\rm aux}\).

For the first part of Hypothesis~\ref{comp} we use the common output and
exact columns of Proposition~\ref{vert}, with the replacement of
Lemma~\ref{replace}. The guard calculation and the shared operations of
Section~\ref{vertical} supply the remaining identifications. The length
and residue rules are those of the grid at infinity. Each joint
extension that computes a rank uses only auxiliary operations and allows
any fixed number of output components per column. The primary pure part
is identified separately. For the second part, Proposition~\ref{choose}
identifies the common restricted lengths and gives the lower
inequalities on the arc. For the final product this applies to the
subgroup of Lemma~\ref{prodread}, including the entire graph of each
guard. The graph contributes no extra kernel in passing to the domain
since its other coordinates are determined by the top coordinate.
Keeping the witnesses in the comparison, we apply the mixed rank
inequalities and Lemma~\ref{images} at the same receiver. The joined
auxiliary output images coincide there and have the ordinary rank.
Formula~\eqref{kernel} therefore subtracts exactly the witness
contribution used in \eqref{kerrow}.

Finally Section~\ref{markings} gives the third part in this same
realization. All \(d\) projections act on one complex object, and the
divisibility tests use only the requested digits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{single}]
Fix \(p\) and odd \(n\ge3\), and use only the two cyclotomic levels and
the elementary moment calculation. If \(Z_p(n)\) were algebraic then so
would be \(A\), by \eqref{g:combination}. Choose the order \(R\) large
enough to satisfy the inequality
\[
                   \eta_*(1-a_+)(R+n)>201n .
\]
Theorem~\ref{newtransfer} applied to the construction of
Section~\ref{onecase} now contradicts Theorem~\ref{criterion}.
Multiplication by a nonzero rational number gives the same conclusion
for \(\zeta_p(n)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For part~(i), fix any finite collection of distinct odd weights and use
one two-level array at each weight. For part~(ii) take the finite list,
its completion at level \(q\) and the rational arrays of
Section~\ref{arrays}. In either case a dependence would supply a
nonconstant rational polynomial \(\mathcal P\) as in Section~\ref{poly}.
The independent translations required for this polynomial follow from
Proposition~\ref{nonzero}. With \(m,w_*,\calD,d,\Sigma\) fixed, choose
an order \(R\) large enough that
\[
       \eta_*(1-a_+)(R+\Sigma)>200(d w_*-\Sigma)+\Sigma .
\]
Theorem~\ref{newtransfer} supplies the scale limit for this fixed
system, contradicting \eqref{obstruction}. This excludes a polynomial
relation for every finite subfamily in either assertion.
\end{proof}

\subsection{A shorter auxiliary list and a quadratic twist}\label{oldform}
In the two-output construction, the second total determines the
coefficient of a single auxiliary column at every Taylor order. This
observation allows us to dispense with the monomial multiples of that
column and to treat each cyclotomic index separately.

Fix an odd integer \(n\ge3\), take \(q=p^2\) and write \(\zeta=\xi^p\).
Besides the array in \eqref{g:combination}, we consider, for
\(p\equiv5\bmod8\), the array supported on \(pa\), \(1\le a<p\), with
weights \(w_{pa}=\psi(a)\), where \(\psi\) is the Legendre symbol modulo
\(p\). Since \(\psi\) is even, Lemma~\ref{gauss} gives
\[
 A_\psi=\sum_{a=1}^{p-1}\psi(a)B_n(1-\zeta^a)
           =-\mathfrak g(\psi)L_p(n,\psi\omega^{1-n}).
\]

For either array give each active index \(a\) its own primary extension
with two outputs. Take \(c_0U_a^{n-1}\) as the input in arithmetic
coordinates, centering it as in Section~\ref{slot} at the common point.
Apply \eqref{ops} to the first output of each pair and add the pairs
componentwise. After addition of the auxiliary pair, prescribe the two
totals in \eqref{twotot}.

Use the ideals \(I,I'\) of Section~\ref{onecase} with the chosen value
in place of \(A\), and form the rows \eqref{onerow} and \eqref{onearow}
with the corresponding weights. In each output keep the ideal generators
multiplied by all monomials of degree less than \(R\). Adjoin just one
column to each list, respectively
\[
 W=\frac{z^R}{u}(-\lambda_2,\lambda_1)^{\rm t},
 \qquad W'=\frac{z^R}{u}(-\lambda'_2,\lambda'_1)^{\rm t}.
\]

\begin{prop}\label{orig}
Assume the comparison results of Section~\ref{inputs}. If the selected
sum \(A\) or \(A_\psi\) is algebraic, the preceding pairs and lists
satisfy the two-receiver comparison of Hypothesis~\ref{comp} at every
order \(R\ge1\). The weight \(\eta\) admits a positive lower bound
independent of \(R\). In particular, for \(p\equiv5\bmod8\) the value
\(L_p(n,\psi\omega^{1-n})\) is transcendental for every odd \(n\ge3\).
\end{prop}
\begin{proof}
We first verify the changes to the comparison that apply to both arrays.
For each primary pair take the two structural arrows and the zero-input
test of Proposition~\ref{vert}. Its proof for an ordinary extension
gives the full projection and vertical at the common point, which the
arc identification preserves. Replacing one pair by the sum of all pairs
is an integral change of coordinates with integral inverse. In the
subgroup restriction we read \(c_0\) from the second total and use it in
every input. Since the first outputs add, the calculation in
\eqref{increment}--\eqref{placeaction} gives, in the order \((c_1,c_0)\)
and after removal of the scalar \(\chi^{-R}\),
\[
       (c_1,c_0)\longmapsto
       \left(c_1-\frac{C}{(n-1)!}\chi^{-1}S_1(\sigma)c_0,\
                                   \chi^{-n}c_0\right).
\]
Thus we can use the identity and any nonzero translation for the two
requests of Section~\ref{shortsection}.

Since \(z=\log(1+uT^P)\), the factor \(z^R/u\) has \(u\)-order \(R-1\)
and contains only nonnegative powers of \(T\). Truncating one order
further before division by \(u\) gives the bounds of Section~\ref{code},
and \(W'-W\) retains the required factor \(G\). At either center the
second entry \(z^{R+n}/u\) is a unit in the jet ring. Consequently each
column contributes one dimension modulo the ideal at every step, giving
in place of \eqref{crank}
\[
              a_l(\calH)=a_l(\calH')=2(N_l-b_l')+1
                    \qquad(1\le l\le R).
\]
At the common point we recover the scalar of \(W\) from the constant
term of the second entry and solve the remaining ideal equations as in
Section~\ref{columns}. The inverse of that constant costs
\(\exp(O_R(k^s))\), since \(|z|\asymp|u|\) there. With these dimensions
and inverse bounds the argument of Lemma~\ref{images} applies to the
shorter lists, including their mixed tests.

In the product restriction the second total forces the scalar of \(W\)
to be \(-\tau^{-n}c_0/M\), since its second entry carries the auxiliary
factor \(\tau^{-R}Mu\). Substitution in the first position leaves
\eqref{onejet} divided by the unit \(z^n\). On the arc the corresponding
expression vanishes when \(c_1=0\), as in Section~\ref{onecase}. The
pairs left free by the change to the total have separate low jet
equations with the same inverse bounds. Their pure outputs contribute
equally to the solution and the projection kernel in \eqref{kernel}, so
the length difference is unchanged. These columns and mixed tests add
finitely many preparations at fixed \(R\) in Section~\ref{tests}, with
the same markers and flag weights. For the two-level array the required
translation and interpolation now follow from Proposition~\ref{nonzero}
and Section~\ref{onecase}.

\lead{The quadratic moment}
For the second array we give an elementary proof of nonvanishing over
\(F=\Q(\xi,\mu_{2^\infty})\), using \(\psi(2)=-1\). In exponents of
\(\zeta\) we interpret fractions by inverting their denominators modulo
\(p\). We express the relevant Kummer class in terms of the products
\[
  W_0=\prod_{a=1}^{p-1}(1-\zeta^a)^{\psi(a)},\qquad
  V_0=\prod_{a=1}^{(p-1)/2}
            (\zeta^{a/2}-\zeta^{-a/2})^{\psi(a)} .
\]
Since \(\psi\) is even and nontrivial, its sum over \(1\le a\le(p-1)/2\)
is half the complete sum and hence zero. Pairing \(a\) with \(-a\) now
gives \(W_0=V_0^2\), since
\((1-\zeta^a)(1-\zeta^{-a})=-(\zeta^{a/2}-\zeta^{-a/2})^2\) and the
signs cancel. Complex conjugation negates each difference in \(V_0\), so
the same cancellation gives \(\overline{V_0}=V_0\). Doubling the
representatives and reducing up to sign permutes the half-system and
multiplies the exponents by \(\psi(2)=-1\). By Gauss's lemma an odd
number of representatives change sign. Since every exponent is odd, the
automorphism \(\zeta\mapsto\zeta^2\) therefore sends \(V_0\) to
\(-V_0^{-1}\). Choose the sign of \(V_0\) so that it is positive at one
real embedding, leaving \(W_0\) unchanged. A square root in \(F\) would
be real at that embedding and hence at every embedding, since \(F/\Q\)
is abelian. The negative conjugate of \(V_0\) rules out such a root.

At \(N=8\), the product over odd \(k\) of \(D_{k,8}\) is
\[
    \prod_{a=1}^{p-1}(1+\zeta^{a/2})^{\psi(a)}
       =W_0^{1-\psi(2)}=W_0^2 .
\]
In this calculation we have used the cyclotomic identity
\(\prod_{k\ {\rm odd}\bmod 8}(1-\epsilon_8^{-k}x)=1+x^4\). The product
for \(k=2,6\) similarly equals \(\prod_a(1+\zeta^{a/4})^{\psi(a)}
=W_0^{\psi(2)-\psi(4)}=W_0^{-2}\). For odd \(k\) one has
\(k^{n-1}\equiv1\bmod8\), whereas \(4^{n-1}\equiv0\bmod8\). At \(k=2,6\)
both exponents vanish modulo eight for \(n\ge5\). For \(n=3\) they are
both \(4\bmod8\), so the joint contribution is
\((W_0^{-2})^4=(W_0^{-1})^8\), trivial in \(F^\times/(F^\times)^8\).
Thus the moment at level eight is the Kummer class of \(W_0^2=V_0^4\).
This is nonzero, since \(x^8=V_0^4\) in \(F\) would give
\(x^2/V_0\in\mu_4\) and \(\mu_8\subset F\), making \(V_0\) a square.
Restriction to any further fixed finite extension preserves nonvanishing
of the inverse-limit homomorphism, exactly as in Section~\ref{gal}.

\lead{Interpolation for the twist}
Suppose now that \(A_\psi\in\Q_p(\xi)\) is algebraic over \(\Q\). At
\(T=1-\xi^{u'}\), for every unit \(u'\bmod p^2\), prescribe the constant
jet \(1+p^{M_0}\psi(u')A_\psi\). Reindexing the defining sum shows that
these jets are equivariant under the local Galois group, so they
determine a class in \(\Q_p[T]/G\). After subtracting one and dividing
by \(T\), the class is integral for sufficiently large \(M_0\). The
construction in Section~\ref{onecase} now gives \(X\). The minimal
polynomial vanishes at all the prescribed constants by conjugacy, and
the same reindexing gives the prescribed values of \(\B_1\). Thus both
divided numerators vanish to the required order. Since \(m_{pa}=p=P\)
throughout the support, the analytic and arithmetic estimates apply with
the same bounds.

For either array, \eqref{obstruction} with \(d=2\) and \(w_*=\Sigma=n\)
now gives \(\eta(R+n)\le201n\). The uniform lower bound for \(\eta\)
contradicts this inequality for large \(R\), and the nonzero Gauss sum
gives the asserted transcendence of the twist.
\end{proof}

\divisionhead{Part IV}{Dirichlet characters and logarithms}

\section{Two additional prime factors in the conductor}\label{tame}
We now allow arbitrary conductor away from \(p\) and enlarge the
coefficient field to include logarithms of algebraic numbers. Two
additional primes keep the new polylogarithm arguments away from the
singular sheet, even at finite places other than \(p\). This permits a
proof independent of the expansion \eqref{g:factorU}.

Write \(\C_p=\widehat{\overline{\Q}_p}\) and use the logarithm
normalized by \(\log_p p=0\) to define the enlarged coefficient field
\[
                 \mathcal L_p=\Qa\big(\log_p a\mid a\in\Qa^\times\big)
                             \subset\C_p .
\]
We prove a joint form of Theorem~\ref{all}. Choose finitely many
\(\Q\)-linearly independent logarithms of algebraic numbers and finitely
many distinct pairs \((n,\chi)\) from the theorem. Together the
logarithms and the corresponding values are algebraically independent
over \(\Qa\). An algebraic relation over \(\mathcal L_p\) would already
use finitely many logarithms. Passing to a basis of their rational span
and clearing denominators gives a polynomial relation of this kind. The
polynomial is nonzero because at least one coefficient is nonzero at the
given logarithms.

\subsection{A generating function at an unramified root}
For a root of unity \(\zeta\ne1\) of order prime to \(p\) put
\[
 B_{n,\zeta}(x)=
       \int_1^x\frac{(-\log v)^{n-1}}{(n-1)!}
                    \dd\log(1-\zeta v) \qquad(n\ge2).
\]
This is a power series primitive in \(x-1\) with zero constant term.
Since \(1-\zeta\) is a unit at \(p\), the series converges for
\(|x-1|_p<1\) and also defines a complex germ at one. If \(M\) is a
positive multiple of the order of \(\zeta\) and \(v_p(M)\) is large,
then
\begin{equation}\label{tamepower}
 \sum_{e\ge1}(-M)^e B_{e+1,\zeta}(x)
 =\int_1^x (v^M-1)\dd\log(1-\zeta v)
 =\sum_{j=1}^M\zeta^j\frac{x^j-1}{j}.
\end{equation}
The second equality follows by differentiating and using \(\zeta^M=1\).
Convergence for \(M\to0\) holds on any fixed smaller disk as in
Proposition~\ref{g:average}. In complex coordinates the same primitive
admits the representation
\begin{equation}\label{tamepsi}
 \Psi_n(\zeta x,\log x)=\Li_n(\zeta)-B_{n,\zeta}(x).
\end{equation}
Indeed the two derivatives agree by Lemma~\ref{g:remove} and the
constants agree on continuation from the series disk.

For a fixed finite list choose \(q=p^f,\ f\ge2\) and \(m_0\) prime to
\(p\) so that every conductor in the list divides \(m_0 q\). Include all
even characters of these levels at the chosen weights, with conductors
always taken primitive. For \(e=n-1\) write
\[
                \psi=\chi\omega^e=\psi_0\psi_p ,
\]
where the two factors have conductors \(m_1\mid m_0\) and \(q_1\mid q\).
We assign conductor one to a trivial factor, and the evenness of
\(\chi\) gives \(\psi(-1)=(-1)^e\). Choose two distinct primes
\(l_1,l_2\) coprime to \(m_0p\ell\), and put \(m_2=m_0 l_1l_2\). At each
divisor \(m_1\mid m_0\) use the roots
\[
       \zeta=\zeta_{m_1}^{\,a}\zeta_{l_1}^{\,a_1}\zeta_{l_2}^{\,a_2},
\]
with fixed primitive roots of the indicated orders and independent unit
indices at each modulus. For the factor of order one the only root is
\(1\). For each \(\zeta\) we include every residue \(c\bmod q\),
including zero, and use the argument \(\zeta\xi^c\).

\begin{lem}\label{tameav}
At the indicated conductor \(m_1\) we use the weights
\[
 W_{\zeta,c}=\psi_0^{-1}(a)\varpi_c,\qquad
 \varpi_c=\begin{cases}
 \psi_p^{-1}(a')& q_1>1,\ c=(q/q_1)a',\ a'\in(\Z/q_1)^\times,\\
 1&q_1=1,\ c=(q/p)a',\ a'\in(\Z/p)^\times,\\
 1-p&q_1=1,\ c=0,\\
 0&\text{otherwise}.
 \end{cases}
\]
The weights vanish off this conductor, and for each \(\zeta\) they
satisfy \(\sum_c W_{\zeta,c}=0\). With \(A_p=\mathfrak g(\psi_p^{-1})\)
for \(q_1>1\) and \(A_p=-p\) otherwise, one has
\begin{equation}\label{tameavf}
 \sum_{\zeta,c}W_{\zeta,c} B_{n,\zeta}(\xi^c)=
 -\mathfrak g(\psi_0^{-1})A_p
  \prod_{l\in\{l_1,l_2\}}(1-\psi(l)l^{1-n})\, L_p(n,\chi).
\end{equation}
All the factors multiplying the \(L\)-value are nonzero. Here
\(\mathfrak g(\ind)=1\) for conductor one, and the Gauss sums use the
same primitive roots as the corresponding indices.
\end{lem}
\begin{proof}
Summing \(\varpi_c\xi^{cj}\) over \(c\) gives \(A_p\psi_p(j)\) for every
unit \(j\) at \(p\) and zero otherwise. For a nontrivial local character
this follows by Fourier inversion at its conductor. For the trivial
character it follows by summing over all \(p\)th roots of unity. The
weighted sum of \(\zeta^j\) is
\[
       \mathfrak g(\psi_0^{-1})\psi_0(j)
            \prod_{l\in\{l_1,l_2\}}(l\ind_{l\mid j}-1).
\]
These formulas prove the zero sum and evaluate the right side of
\eqref{tamepower} after weighting.

For the harmonic sum with character we use the notation
\(H_\psi(M)=\sum_{1\le j\le M,\ p\nmid j}\psi(j)/j\). For \(M=m_1 l_1
l_2 p^k\), and also when either or both auxiliary primes are removed,
the translation of the logarithm sum gives
\[
             H_\psi(M)=-\sum_{u\ge1}(-M)^u
                                     L_p(u+1,\psi\omega^{-u}).
\]
In detail, use the average over \(1\le j\le m_1 p^h\) with \(p\nmid j\),
multiplied by \(\psi(j)\), dividing by \(m_1 p^h\). The period of
\(\psi\) divides both translation lengths for \(h>k\) large. Expanding
in \(M\) before passage to the limit gives the uniform difference bounds
of Lemma~\ref{gauss} and the primitive conductor formula of
\jc[p.~409]{Asakura}. Changing the \(p\)-part of the conductor merely
reindexes \(h\). For each auxiliary prime the term \(l\ind_{l\mid j}\)
replaces \(H_\psi(M)\) by \(\psi(l)H_\psi(M/l)\). Comparison of the
coefficients of \((-M)^e\) in \eqref{tamepower} gives \eqref{tameavf},
and primitivity together with \(n>1\) gives the final nonvanishing.
\end{proof}

\subsection{Rational coordinates and conjugation}\label{sym}
At each fixed weight the arrays are linearly independent for the
following reasons. Distinct tame conductors have disjoint support, and
summation against a tame character separates the primitive characters
within a level. The nontrivial \(p\)-parts are likewise separated by
conductor and character, and the trivial \(p\)-part is detected at
\(c=0\). As in Section~\ref{arrays}, rational descent gives a basis of
integer arrays \(w_{i,\zeta,c}\) at each weight. The corresponding
values in the rational basis are the sums
\[
                   A_i=\sum_{\zeta,c}w_{i,\zeta,c}B_{n_i,\zeta}(\xi^c).
\]
The new basis retains the zero sum over \(c\) for each \(\zeta\), and we
keep the full index set in the construction.

Apply the polynomial norm argument of Section~\ref{arrays} after the
changes of basis. We may assume that a nonconstant rational polynomial
in the \(A_i\) and the chosen logarithms vanishes. Permuting
\((\zeta,\xi^c)\) by separate power automorphisms on the two levels
preserves the spans of the arrays. On each character array the effect is
scalar, since the auxiliary indices are summed without weights. It
follows that the resulting changes on the \(A_i\) are invertible
rational matrices, obtained by taking coordinates in the rational basis.
Replace the polynomial by the product of its transforms under this
finite group, leaving the logarithm variables fixed. The new polynomial
\(\mathcal P\) is nonzero and vanishes on every such transform of the
tuple, with the same logarithms. This last precaution will allow
division at \emph{all} the places over \(p\).

\section{The shifted moments and the logarithm coordinates}\label{shifted}
Use a fixed complex embedding compatible with the chosen
\(\epsilon_N=\exp(\tau/N)\). For each \(\zeta\) choose a rational turn
\(\theta_\zeta\), so \(\zeta=\exp(\tau\theta_\zeta)\), and put
\[
 \lambda_{\zeta,N}=\exp(\tau\theta_\zeta/N),\quad
 \gamma_{\zeta,c,k}=\epsilon_N^{-k}\lambda_{\zeta,N}\xi^{c/N},
 \quad J_i=m_2^{e_i}.
\]
As before \(\xi^{c/N}\) is the root inside \(\mu_q\). The index \(k\) in
this section ranges over all sheets modulo \(N\), including zero. The
order of every \(\gamma_{\zeta,c,k}\) is divisible by \(l_1 l_2\), since
its \(N\)th power is \(\zeta\xi^c\). It follows that
\(1-\gamma_{\zeta,c,k}\) is a global unit on every sheet. Indeed, for a
primitive \(d\)th root the cyclotomic product formula gives the norm
\(\Phi_d(1)=1\) when \(d\) has at least two distinct prime factors. The
same argument covers the index \(c=0\).

Let \(E\) contain \(\mu_{m_2q}\), the given algebraic arguments of
logarithms and the other fixed data, with finite enlargement allowed.
For \(\sigma\in G_E\) put \(\chi=\chi_\ell(\sigma)\), now denoting the
cyclotomic character. In reference turns the displacement of
\(\lambda_{\zeta,N}\) is
\[
 v_\zeta(\sigma)=(\chi-1)\theta_\zeta\bmod N,\qquad
          k_\sigma=\chi k-v_\zeta(\sigma)\bmod N .
\]
If the order of \(\zeta\) is divisible by \(\ell\), the first expression
is understood using the full \(\ell\)-adic character before reduction.
The displacement belongs to \(\Z_\ell\) because \(\sigma\) fixes
\(\zeta\). Equivalently, the action on roots of order \(m_2 N\) gives
\(\sigma\gamma_{\zeta,c,k}=\gamma_{\zeta,c,k_\sigma}\). To specify the
radical and its Galois action we write
\begin{equation}\label{starred}
 U_{\zeta,c,k}=
       \left(\frac{1-\gamma_{\zeta,c,k}}
                  {1-\gamma_{\zeta,0,k}}\right)^{1/N}_{\!*},
 \qquad
 \sigma U_{\zeta,c,k}=\epsilon_N^{u_{\zeta,c,k}(\sigma)}
                                     U_{\zeta,c,k_\sigma}.
\end{equation}
The star denotes the unique root congruent to one at \(p\), which exists
since the ratio is congruent to one and \(p\nmid N\). In terms of these
exponents the weighted moment at the finite level is
\begin{equation}\label{bigmoment}
 S_{i,N}(\sigma)=
    \sum_{\zeta,c,k} w_{i,\zeta,c}\,
             J_i(\theta_\zeta-k)^{e_i} u_{\zeta,c,k}(\sigma).
\end{equation}
Since \(J_i(\theta_\zeta-k)^{e_i}\) is an integral polynomial in \(k\),
the finite test involves no division by \(\ell\).

\begin{prop}\label{allmom}
The moments \eqref{bigmoment} define continuous functions \(S_i\colon
G_E\to\Z_\ell\) satisfying the cocycle identity of Section~\ref{action}.
On \(G_{E,\infty}\) these functions are independent homomorphisms. They
remain independent together with the Kummer homomorphisms of elements of
\(E^\times\) whose \(p\)-adic logarithms are rationally independent.
\end{prop}
\begin{proof}
The product of the ratios in \eqref{starred} over the \(\ell\) lifts of
\(k\) from \(N\) to \(\ell N\) is the ratio at \(N\). The \(\ell\)th
power of the product of the roots is therefore the root at \(N\), by the
star condition. Reindexing by \(k_\sigma\) respects the fibers, so the
weighted exponents are compatible under reduction. For the composition
law we use the identity
\[
     J_i(\theta_\zeta-k_\sigma)^{e_i}
              \equiv \chi^{e_i}J_i(\theta_\zeta-k)^{e_i}\pmod N .
\]
Reindexing in the second summand for \(\sigma\gamma\) gives the factor
\(\chi_\ell(\gamma)^{-e_i}\) as before. On the kernel of the cyclotomic
character this is an additive law.

For independence fix a weight \(n\) and extend the classes of
Section~\ref{characters} to \(\Q(\mu_{m_2 q})\). For each root
\(\zeta\xi^c\) of exact order \(d_0\) use the primitive class at that
order. The roots occurring in the regulator are precisely the
\(\gamma_{\zeta,c,k}\), and
\[
        \gamma_{\zeta,c,k}^{d_0}
                   =\epsilon_N^{d_0(\theta_\zeta-k)} .
\]
Here \(d_0\theta_\zeta\) is integral, and in \jc[Corollary~9.7]{HW} the
factor \(d_0^{e_i}\) cancels upon passage to rational coefficients. The
contribution of the denominators in \eqref{starred} is zero at every
level by the zero sum over \(c\). Thus the weighted regulator on the
cyclotomic kernel equals \(S_i/(J_i e_i!)\). One can see the
cancellation integrally by multiplying all formulas by a common multiple
of the \(d_0^{e_i}J_i e_i!\) before taking coordinates. No coprimality
of \(d_0\) with \(\ell\) is needed in that corollary.

For the character array \(W\) the first complex regulator coordinate, up
to the parity factor in Section~\ref{characters}, is
\begin{equation}\label{regtame}
 \sum_{\zeta,c} W_{\zeta,c}\Li_n(\zeta\xi^c)=
 \mathfrak g(\psi_0^{-1}) A_p
 \prod_{l\in\{l_1,l_2\}}(1-\psi(l)l^{1-n})
       \sum_{\substack{j\ge1\\p\nmid j}}\frac{\psi(j)}{j^n}.
\end{equation}
This follows by absolutely convergent summation using the two Fourier
identities in Lemma~\ref{tameav}. Every factor is nonzero by the Euler
product and \(n>1\). At the embedding indexed by
\(v\in(\Z/m_2q)^\times\) the same coordinate is multiplied by
\(\psi(v)\), by changing all the unit indices. Since the characters on
that group are distinct, the real regulator vectors become linearly
independent upon complexification. This proves independence of the
rational classes and, by the injectivity and restriction argument of
Section~\ref{characters}, of the \(\ell\)-adic moments. The argument
uses pullback to the same field on both sides of the regulator formulas,
so it also covers the term \(c=0\).

For the extra logarithms choose a finite set \(S\) of places containing
the archimedean places and supporting all divisors of their arguments.
For the finitely generated group of units outside these places, the
Kummer map from its tensor product with \(\Z_\ell\) into
\(H^1(G_E,\Z_\ell(1))\) is injective. Indeed if an \(S\)-unit is an
\(N\)th power in \(E\), the root is again an \(S\)-unit, as seen from
the valuations. Use the finite Kummer injection modulo \(N\) and pass to
the inverse limit. Independence of the logarithms implies multiplicative
independence modulo torsion, hence independence of the classes over
\(\Q_\ell\). Restriction to the cyclotomic kernel is injective after
rationalization by the commuting-pair argument of
Section~\ref{characters}, here with exponent one. Conjugating by an
element of \(G_E\) whose cyclotomic character has infinite order
separates all the weights, including weight one.
\end{proof}

For use in \eqref{representation} the translations in the new indices
are
\begin{equation}\label{bigaff}
  b_i(\sigma)=-\frac{C}{J_i e_i!}\chi^{e_i}S_i(\sigma)
      \quad (n_i\ge2),\qquad
  b_i(\sigma)=[x_i]_N(\sigma)\quad (n_i=1)
\end{equation}
at level \(N\), with \(C\) divisible by every \(J_i e_i!\). In the last
formula \(x_i\) is an algebraic unit at the specified place, congruent
to one there. We use its compatible starred roots and define the bracket
by \(\sigma x_i^{1/N}/x_i^{1/N}=\epsilon_N^{[x_i]_N(\sigma)}\) even when
the generator moves. Together with this weight-one cocycle, the
transformations \(y_i\mapsto b_i(\sigma)+\chi^{n_i}y_i\) define an
action containing a full lattice of translations. Passing from an
argument to a positive power and removing a power of \(p\) allows the
indicated local normalization without altering rational independence of
the logarithms.

\section{An arc through the prescribed local field}\label{field}
The character indices can all be treated over a cyclotomic field. The
arguments of the logarithms can generate a more general extension at
\(p\). We describe how to use one parameter even in this case. The
construction also explains how the coefficients in a number field can be
supplied to the rational coding theorem.

\subsection{A polynomial with constant term \texorpdfstring{\(p\)}{p}}
Take a finite Galois extension \(K/\Q_p\) containing the arguments and
\(\mu_{qm_2}\). Let its residue field have order \(p^{h_0}\) and put
\(B_0=p^{h_0}-1\). Take \(\vartheta\) primitive of order \(B_0\),
\(F_0=\Q(\vartheta)\) and \(K_0=\Q_p(\vartheta)\). The field \(K_0\) is
the maximal unramified subfield of \(K\), and \(m_2\mid B_0\). Each
completion of \(F_0\) above \(p\) can be identified with \(K_0\). For
every such place \(v\) choose one embedding into \(K_0\), taking the
given one at the distinguished place. Extend each to \(F_0(\xi)\) by
sending \(\xi\) to the same fixed \(\xi\) in \(K\). This is possible
since \(K_0(\xi)/K_0\) is totally ramified of degree \(\varphi(q)\),
equal to the global degree.

\begin{lem}\label{uniformizer}
There is \(L\in\mathcal O_{F_0}[T]\) of degree \([K:K_0]\), constant
term \(p\) and leading coefficient a unit at every place over \(p\),
Eisenstein up to this leading coefficient at each such place. For each
chosen embedding it has a root \(\beta_v\in K\) that is a uniformizer.
With \(\beta\) the distinguished root, \(F_0(\beta)\) contains \(\xi\)
and there are extensions of the chosen embeddings sending
\((\beta,\xi)\) to \((\beta_v,\xi)\). For each \(c\bmod q\) there is a
polynomial \(D_c^*\in F_0[T]\), integral at the places over \(p\), with
\[
            D_c^*(0)=1,\qquad D_c^*(\beta)=\xi^c .
\]
\end{lem}
\begin{proof}
Take a uniformizer of \(K\) and its minimal polynomial over
\(K_0(\xi)\), of degree \(e'=[K:K_0(\xi)]\). The polynomial is
Eisenstein, so multiplication by a unit makes its constant term
\(1-\xi\). Apply the Chinese remainder theorem over \(\mathcal
O_{F_0(\xi)}\) to choose a polynomial \(A(T)\) of degree \(e'\) with
this constant term. We can approximate the remaining coefficients of the
scaled polynomial arbitrarily closely at all the chosen places. The
places are distinct above distinct places of \(F_0\), with the indicated
completions. By Hensel's lemma at the simple root we get uniformizers
\(\beta_v\) in \(K\) for sufficiently close approximations. The local
leading coefficients are units, so we may now form the product of the
conjugates of \(A(T)\) over \(F_0\). Its constant term is
\(\Phi_q(1)=p\), and each conjugate has unit leading coefficient and
reduces to a monomial at every place above \(p\). The product \(L\) thus
has the asserted local properties, which in particular imply
irreducibility over \(F_0\). Since \(A(\beta)=0\) has degree \(e'\) over
\(F_0(\xi)\), the two degree bounds
\[
 [F_0(\xi,\beta):F_0]\le e'\varphi(q)
          =[F_0(\beta):F_0]
\]
give equality. The same local argument at every place, or the
irreducibility of \(A\) over \(F_0(\xi)\), gives the simultaneous
embeddings.

The element \((\xi^c-1)/\beta\) is integral in all these completions.
Its representative polynomial of degree below \(\deg L\) in \(\beta\)
has integral coefficients there. Indeed \(1,\beta_v,\ldots,\beta_v^{\deg
L-1}\) form an integral basis over the integers of \(K_0\), as is seen
by the distinct fractional parts of the valuations in the \(K_0\)
normalization. Multiplying this polynomial by \(T\) and adding one gives
the desired representative. For the constant case \(c=0\) we simply take
\(D_0^*=1\).
\end{proof}

\subsection{Integral representatives with constant logarithm jets}
For the fixed order \(R\) write \(G=L^R\) and work in the complete ring
\[
    \mathcal R=\prod_{v\mid p}\mathcal O_{F_0,v}[T]/(G).
\]
It is finite free over \(\prod_{v\mid p}\mathcal O_{F_0,v}\), \(T\) is
topologically nilpotent, and reduction modulo \(T\) has quotient
\(\mathcal O_{F_0}/p^R\mathcal O_{F_0}\). Lift each residue from a fixed
finite set and divide the remainder by \(T\). Iterating gives a power
series representative over \(\mathcal O_{F_0}\) with coefficients
bounded in every complex embedding. Apply this to \((D_c^*-1)/T\) and
multiply back, to obtain \(D_c\in 1+T\mathcal O_{F_0}[[T]]\) with the
same jets as \(D_c^*\) at every root. For the zero index the required
representative is the constant series \(D_0=1\). This assertion follows
by passing to the local Taylor quotients after tensoring with \(K\). The
series converge at the roots with all fixed derivatives.

For each logarithm take a nonzero \(p\)-adic unit argument, after
powering and removing powers of \(p\) as needed. We can replace it by a
further power \(x_{i,*}\) arbitrarily close to one. For each chosen
\(v\) prescribe the constant \(R\)-jet \(x_{i,*}\) at \(\beta_v\), and
its conjugate constant jets at the conjugate roots under \(K/K_0\).
Since \(K_0(\beta_v)=K\), these data are equivariant and determine a
class in \(\mathcal R[1/p]\). By taking the power large enough,
subtracting one and dividing by \(T\) gives a class in \(\mathcal R\).
Indeed interpolation and this division are continuous linear maps on
finite-dimensional spaces, with \(T\) invertible after inverting \(p\).
We can therefore take
\[
           X_i\in 1+T\mathcal O_{F_0}[[T]]
\]
with bounded coefficients realizing the indicated jets. These arguments
need not lie in the global field \(F_0(\beta)\). Take \(f_i\in\Z[X]\) to
be a primitive minimal polynomial of \(x_{i,*}\), and include
\(x_{i,*}\) and \(\beta\) in the enlarged ground field \(E\). Then
\(f_i(X_i)\) vanishes through order \(R-1\) at every root in every
completion. The logarithm series \(\log X_i\) have the corresponding
constant jets \(\log_p x_{i,*}\) and their local conjugates, since the
arguments lie in the disk of convergence.

The powers may be chosen separately after fixing \(R\). In \(\mathcal
P\) one compensates by dividing each affected logarithm variable by its
fixed nonzero integer multiplier. This preserves the support of the
symmetrized polynomial and therefore all its combinatorial parameters.

\subsection{The divided series over the unramified coefficient field}\label{overF}
For each index with \(n_i\ge2\) the logarithmic and polylogarithmic
series are
\[
  Y_c=\log D_c,\qquad
  \B_i=\sum_{\zeta,c}w_{i,\zeta,c} B_{n_i,\zeta}(D_c).
\]
At any root of \(L\) the specified \(D_c^*\) specialize simultaneously
to \(p\)-power roots of unity, whose \(p\)-adic logarithms vanish.
Construct \(Y_c^*,\B_i^*\in F_0[T]\) by the interpolation of
Lemma~\ref{rational}, using \(D_c^*\) and the differential
\[
     \sum_{\zeta,c}w_{i,\zeta,c}
         \frac{(-Y_c)^{e_i}}{e_i!}\dd\log(1-\zeta D_c).
\]
The polynomials have zero constant jets of order one at all roots and
reproduce the positive coefficients through degree \(R-1\). In this
assertion one uses the local logarithms based at the respective roots.
These coefficients come from algebraic operations over the splitting
field and are equivariant over \(F_0\), proving the field assertion. The
prescribed congruence of \(D_c\) with \(D_c^*\) gives the same
coefficients for the series.

\begin{lem}\label{divtame}
At every place over \(p\) each of the series
\[
 \frac{D_c-D_c^*}{G},\qquad
 \frac{Y_c^j-(Y_c^*)^j}{G},\qquad
 \frac{f_i(X_i)}{G},\qquad
 \frac{\mathcal P(\B-\B^*,(\log X_i)_{n_i=1})}{G}
\]
is analytic on \(|T|_p<1\) after removal of the singularities at the
roots of \(L\). The second quotient is used for the finitely many powers
in the tails. For all these series and their constituents, the rational
coefficients in the power basis of \(\vartheta\) satisfy Lemma~\ref{div}
after one fixed scaling.
\end{lem}
\begin{proof}
To check the last vanishing, consider the prescribed jets at the
conjugate roots. At the chosen root for each \(v\) the weighted values
are obtained from \(A_i\) by a simultaneous substitution of the tame
roots by conjugates. The root \(\xi\) is the one prescribed there, and
the constant jets of the logarithms recover the chosen logarithms. Thus
the vanishing follows from Section~\ref{sym} for that embedding of the
tame field. At each conjugate root apply the corresponding local
automorphism to this identity. The components have constant jets to
order \(R\), hence the whole numerator vanishes to that order.

Away from \(p\) the integrand for \(B_{n,\zeta}\) has geometric
denominators that are powers of \(1-\zeta\), a global unit. Thus the
only growing denominator losses are the fixed number of logarithm and
integration denominators as in Lemma~\ref{div}. All fixed polynomials
can be scaled once. Division by \(G\) away from \(p\) preserves the
estimates since \(G(0)=p^R\). At every place over \(p\) use the repeated
root division proof of Lemma~\ref{div}, also accounting for the unit
leading coefficient. The archimedean radii at zero are positive at all
embeddings by boundedness of the digit representatives. Since \(\mathcal
O_{F_0}=\Z[\vartheta]\), an integrality bound in this ring at all places
over a rational prime holds for every power-basis coordinate. The
finitely many complex changes of basis preserve the exponential bounds.
\end{proof}

\section{The common comparison with weights one and higher}\label{finishall}
In extending the polynomial construction of Part~II, we assign a weight
\(n_i\) of one to each independent logarithm. We incorporate the new
variables into the polynomial by setting
\[
    F(\yy)=\mathcal P\big((-y_i/C)_{n_i\ge2},(y_i)_{n_i=1}\big).
\]
The support, its lower set \(\calD\), the number of positions and their
weights are fixed before \(R\). The polynomial coefficients, \(C\), the
arguments and their digit representatives can be fixed afterwards.
Choose \(C\) satisfying the previous lattice conditions with \(C/J_i\)
in place of \(C\) on each higher-weight operation. If a proposed
relation involves only logarithms, include weight three as an unused
weight when choosing the auxiliary field and the bounds on degrees. This
unused weight occupies no position, so the primary space consists
entirely of pure outputs and requires no polylogarithm transport.

\subsection{Rational functions and independent coordinates}
Introduce a stationary torus variable \(y_\circ\) for \(\vartheta\). For
a series over \(F_0\) write \([f]\) in this subsection for its
power-basis lift, a polynomial in \(y_\circ\) of degree below
\(\varphi(B_0)\) with rational series coefficients. The power-basis lift
respects multiplication after reduction modulo \(\Phi_{B_0}(y_\circ)\).
Put \(G_\circ=[L]^R\), so its order at the common point is at least
\(R\) in the independent variables. In this part only, use \(T=t^{b_{\rm
arc}}\), \(t_*^{b_{\rm arc}}=\beta\), and \(z=\log(1+u)\). Use the
common equations
\begin{equation}\label{tamegraph}
 \begin{gathered}
  \Phi_{B_0}(y_\circ)=0,\qquad h=1+u,\qquad
  d_{\zeta,c}=[\zeta D_c^*],\qquad v_{\zeta,c}=1-d_{\zeta,c},\\
               f_i(x_i)=0\quad(n_i=1).
 \end{gathered}
\end{equation}
Take \(x_i=x_{i,*}\) at the common point. All displayed coordinates are
independent before quotienting, and the quotient again has just \(t,u\)
free.

For the arc replace the right side of the \(d_{\zeta,c}\) equation by
\[
       [\zeta D_c^*]+G_\circ[\zeta(D_c-D_c^*)/G]
\]
and impose
\[
       x_i=[X_i],\qquad
       f_i(x_i)-G_\circ[f_i(X_i)/G]=0 .
\]
The second equation is redundant after the first and the cyclotomic
equation. At \(y_\circ=\vartheta\) the prescribed values are \(\zeta
D_c(T)\) and \(X_i(T)\). Writing the equations in this form makes the
differences of corresponding generators exact multiples of \(G_\circ\)
even before passage to the quotient. The two free coordinates remain,
and the transverse changes are invertible at their respective centers.
Indeed, the algebraic equations are separable and the remaining
equations are linear in the variables they eliminate.

On both graphs we form the analytic tails \eqref{tails} using
\(d_{\zeta,c}\) with denominator \(v_{\zeta,c}^{\,l-s'+1}\) in the
substitution of Section~\ref{hats}. In \(g_i\) of \eqref{gi} use
\([\B_i^*]\) and \([(Y_c^*)^j]\) for the powers of the local logarithms.
For the corresponding \(g'_i\) use
\[
           [(Y_c^*)^j]+G_\circ[(Y_c^j-(Y_c^*)^j)/G]
\]
instead of the latter powers. At the logarithm positions we take
\(g_i=g'_i=0\) in both rows. Define the two rows by \eqref{mask} with
these functions and, for the arc, subtract in the fully occupied
position of \eqref{exception} the expression
\begin{equation}\label{tameexception}
          G_\circ\big[\mathcal P
          (\B-\B^*,(\log X_i)_{n_i=1})/G\big].
\end{equation}
This has the required value on the arc graph. All differences are again
exact multiples of \(G_\circ\) as independent functions, with divided
expressions supplied by Lemma~\ref{divtame}. Take the columns with all
their monomial multiples from Section~\ref{lists}, using \(G_\circ\) in
the ordinary pairs for division.

\subsection{Positions and the residual rank}
For \(n_i\ge2\) take a private variable \(U_{\zeta,c}\) for each
argument, as in Section~\ref{slot}. Replace the top inputs in arithmetic
and common complex coordinates by
\begin{equation}\label{shiftedinput}
  E_i=\big(J_i(U_{\zeta,c}-\theta_\zeta)^{e_i}\big)_{\zeta,c},
   \qquad
  E_i^\circ=\big(J_i(U_{\zeta,c}-\theta_\zeta-\theta_c)^{e_i}
                                                  \big)_{\zeta,c},
\end{equation}
where \(\exp(\tau\theta_c)=\xi^c\) and \(\theta_c\) has denominator
dividing \(q\). On the complex arc take \(E_i\), and in \eqref{ops}
replace \(C\) by \(C/J_i\). The resulting input belongs to the
arithmetic lattice. In the geometric common expression only powers of
\(q\) can remain in the denominators. The operations themselves still
lower the index and satisfy Lemma~\ref{contact}. The center of
\(U_{\zeta,c}\) on the arc is \(\theta_\zeta+\log D_c/\tau\), and at the
common point it is \(\theta_\zeta+\theta_c\). Choose the branches by a
bounded path starting in the series disk, with any necessary full turns
taken near zero. Near each fixed \(\zeta\) use the same path for every
\(c\), followed by a short final deformation.

Consequently differentiation of \eqref{shiftedinput} cancels the new
denominator \(J_i\), and gives precisely the powers of the logarithm
based at the required root. This gives \eqref{factoract} and the
corresponding dormant calculation, with common constant
\(\kappa_i=\sum_{\zeta,c}w_{i,\zeta,c}\Li_{n_i}(\zeta\xi^c)\) for the
chosen continuations. On the arc, \eqref{tamepsi} gives \(\Psi_i=-\B_i\)
because the sum in \(c\) vanishes for each \(\zeta\).

For a position of weight \(n_i=1\) the factor is already a pure
polynomial, requiring neither a private input nor a polylogarithm
operation. Outside \(J\) take the pure factor
\begin{equation}\label{logposition}
                     Z_h^R(Z_{x_i}+y_i)
\end{equation}
in \eqref{vector}, while a position in \(J\) contributes \(Z_h^{R+1}\).
The sets \(L\) in \eqref{block} now contain only pending positions of
weight at least two. A sector without such positions has the full output
space, and these rules preserve the bound on ordinary degree. In a
sector with type counts \(\delta\) outside \(J\), the coefficient of the
pure monomial \(Z_h^{r-w(\delta)}\) remains \(\yy^\delta\). Indeed,
selecting \(Z_{x_i}\) would introduce a second variable into the
monomial. The integral retraction and leading marker calculations of
Section~\ref{basis} still apply, since lower powers in
\eqref{shiftedinput} have smaller markers.

Modulo the graph a logarithm position contributes the factor \(\log
x_i+\tau y_i\) after removing \(\tau^{-R-1}z^R\) in
\eqref{sectorformula}. By separability, \(x_i\) is constant in the
common quotient, so the residual polynomial of \eqref{roweval} becomes
\begin{equation}\label{tamerank}
     F\big((C\kappa_i+\tau^{n_i}y_i)_{n_i\ge2},\
             (\log x_{i,*}+\tau y_i)_{n_i=1}\big).
\end{equation}
The logarithms in this expression use the chosen complex determinations.
Each leading coefficient remains nonzero up to its fixed scale. On the
arc at \(\yy=0\), before subtraction, the polynomial gives exactly the
value of \eqref{tameexception}. Thus the same rank-one condition is
obtained at the common point and no condition on \(c_0\) remains on the
arc. Triangular recovery is unchanged because the coefficient of the
highest monomial on each pivot still comes from selecting \(y_i\)
everywhere. In the dormant calculation the extra shift is \(\log
x_{i,*}/\tau\) from ordinary centering. On the arc \eqref{logposition}
has the required factor \(Z_h^R\). This proves all the geometric rank
and marker assertions used in Section~\ref{length}.

\subsection{The transport estimates for the new graph}\label{tamebound}
 Choose \(b_{\rm arc}\) by the clock bound
of Section~\ref{choices} using Lemma~\ref{divtame}, and use
\(T_*=-\log|\beta|_p/b_{\rm arc}>0\). Before taking the scale limit we
fix the stationary coordinates, and all coordinates at the common point
have fixed height. On the arc truncate each \(D_c(T),X_i(T)\) at
\(t\)-degree \(\lfloor k^2\rfloor\) and add a separate deep error,
shared whenever the series occurs as a coordinate value. For the
constant \(D_0=1\) the error is zero. We substitute the resulting
\(\zeta D_c\), \(1-\zeta D_c\) and \(X_i\) for the endpoint coordinates
and use the exact tails at \(p\). Boundedness of the coefficients gives
\(O(\exp(-c k^2))\) for these tails and the error estimates of
Section~\ref{lifts} at infinity. In the Taylor equations the exact
series are used by the same ambient stability argument. All the
substituted units are bounded away from zero on a fixed complex polydisk
at the origin for sufficiently large \(k\), uniformly over the finitely
many embeddings. At the common point the analogous assertion holds for
the algebraic coordinates and for small \(u\).

The polynomials in \(y_\circ\) for the free series have bounded degree.
Encode each rational coefficient series with the same clocks after one
fixed scaling. Products can be expanded by multiplying the corrected
expressions, increasing the fixed clock degree if needed. Alternatively
collect the finitely many free products first and apply
Lemma~\ref{divtame}. In the coefficient of \(u^l\) the powers of
\(d_{\zeta,c}\) and \(v_{\zeta,c}^{-1}\) from the tails are \(O(l+1)\).
The bounds in Section~\ref{code} now follow directly with
\(z=\log(1+u)\). The ramp-degree estimate for a common term uses only
fixed powers of \(t,y_\circ\) apart from these tails. Digit costs, the
error of the lifts and the auxiliary shift thus satisfy exactly the
bounds used in Sections~\ref{lifts} and~\ref{energy}. The local
coordinates in \eqref{tamegraph} have bounded Jacobian and inverse on
the transverse directions at the common point. This verifies the inverse
estimates for \eqref{crank}, including the extra variables in the
monomial list.

For the primary transports move \(d_{\zeta,c}\) separately, keeping
\(h\) and \(v_{\zeta,c}\) at their final values. All terminal arguments
are now separated from one, even on the arc, by a positive constant for
the finite set of roots. Thus every required endpoint derivative is
bounded and the proof of Lemma~\ref{primeenergy} applies with the same
cutoff \eqref{cutoff}. The private constants in \eqref{shiftedinput}
belong to the prescribed subspace and do not enter the connection.

The arithmetic estimates at the deep start require no change of
variables. On sheet \(k'\) we factor out \(1-\gamma_{\zeta,c,k'}\) at
the common endpoint and \(1-\gamma_{\zeta,0,k'}\) at the arc origin.
Section~\ref{shifted} shows that both factors are global units. At every
complex embedding their moduli are \(\gg 1/N\), with a constant
depending on the fixed orders. On a sufficiently small fixed polydisk
the term subtracted from one changes by
\[
           O\big((|v|+|u|+|T|+\|\mathrm{errors}\|)/N\big),
\]
where \(v\) denotes the relative Taylor variable. At the common endpoint
we omit \(T\) and the errors. This follows by taking the logarithm of
the near-one factors and dividing by \(N\). At the finite places use
integrality of the coefficients of the truncated series and the binomial
estimate of Section~\ref{g:near}. All sheets are thus regular, including
in the error coordinates. The factor \(1-d_{\zeta,c}\) used as a
stationary coordinate has unit constant \(1-\zeta\) on the arc and is a
unit at the common point. Its positive and negative powers have the
estimates of Section~\ref{radical}. Thus the offsets and slopes in
\eqref{major} hold for this fixed larger list, with all local slopes
zero for final gates at the specialized place. In particular the bounds
used for both signs of every determinant and for the two densities in
Section~\ref{selection} still tend to zero.

\subsection{The finite markings, including even conductors}\label{tameactions}
The arithmetic coordinate root for \(d_{\zeta,c}\) is
\(\lambda_{\zeta,N}\xi^{c/N}\) at the common point and
\(\lambda_{\zeta,N}D_c^{1/N}\) on the arc, using the binomial
determination for the near-one factor, with truncation and error
understood. The common arithmetic radical above sheet \(k'\) at \(u=0\)
is
\[
        \delta_{\zeta,k'}U_{\zeta,c,k'},\qquad
        \delta_{\zeta,k'}^N=1-\gamma_{\zeta,0,k'}.
\]
At the arc origin choose the same \(\delta_{\zeta,k'}\) for each \(c\)
and use the unit factors to extend the roots to germs. Throughout this
continuation the \(h\)-root is based at one. Choose compatible roots
also for \(v_{\zeta,c}\) and \(y_\circ\), which do not occur in the
retained vectors. For the logarithm coordinates take the starred roots
at the common point and the binomial roots on the arc.

At infinity, the analytic turns in \eqref{shiftedinput} give the
displacements
\[
    v^{\rm arc}_{\zeta,c}=(\chi-1)\theta_\zeta,\qquad
    v^{\rm common}_{\zeta,c}=(\chi-1)\theta_\zeta-\theta_c
                                             \pmod N .
\]
Here too the first term is computed before reduction. For the second
term this follows from the same calculation as in
Section~\ref{markings}, since the \(p\)-power root is chosen in
\(\mu_q\). Thus \(T_{-v}S_\chi\) sends the arithmetic input to the
indicated complex input times \(\chi^{-r_i}\) in either case. To check
this when \(\ell\mid m_2\), first multiply the linear polynomial by
\(m_2\), use the congruence for its constant coefficient and then take
the \(e_i\)th power. This uses only integral polynomial identities on
the finite lattices.

On a fixed sheet the sum over \(j\) in the shear formula now yields
\(Z_h^R(Z_{\zeta,c}-k')^{s'-1}/(s'-1)!\). Multiplying by the
differentiated input as in Lemma~\ref{g:shear} gives the increment
\begin{equation}\label{tshear}
      \frac{Cw_{i,\zeta,c}}{e_i!}
             (\theta_\zeta-k')^{e_i}Z_h^R .
\end{equation}
The analytic radicals for the different \(j\)'s coincide at \(u=0\), and
their ratios to the reindexed choices are constant as germs. At the arc
origin those ratios also agree for every \(c\) with the same \(\zeta\),
since all continuations end together there. They remain equal on the arc
by the fixed-polydisk bound in Section~\ref{tamebound}. Hence their
contributions to \eqref{tshear} vanish after summing in \(c\), even for
\(k'=0\). The arithmetic logarithm roots on the arc are based at one, so
their displacements at infinity vanish and the arc line is preserved. At
the common point at infinity all shifts from \eqref{tshear} are internal
translations of the polynomial parameters. In a logarithm position a
displacement \(v_i\) gives \(y_i\mapsto v_i+\chi y_i\) after removal of
the common power of \(\chi\), directly from \eqref{logposition}. The
unrestricted geometric subspace and the single \(M_\infty\) therefore
have the required form.

At a receiver both coordinate displacements for \(d_{\zeta,c}\) are
\(v_\zeta=(\chi-1)\theta_\zeta\), since \(D_c(\beta)=\xi^c\) and the
normalized root there is in \(\mu_q\). After reindexing by \(k'_\sigma\)
the specialized near-one factor in the arc radical is
\(U_{\zeta,c,k'_\sigma}\). Relative to this factor, the common radical
has the extra exponent \(u_{\zeta,c,k'}(\sigma)\) of \eqref{starred}
plus a term independent of \(c\). This term comes from the
\(\delta_{\zeta,k'}\) and cancels separately for each \(\zeta,k'\). The
coordinate changes at intermediate endpoints cancel as in
\eqref{changegerm}, leaving the following shifts on the retained
parameters
\[
 -\frac{C\chi^{n_i}}{e_i!\chi}
           \sum_{\zeta,c,k'} w_{i,\zeta,c}
                   (\theta_\zeta-k')^{e_i} u_{\zeta,c,k'}(\sigma)
       =-\frac{C\chi^{e_i}}{J_i e_i!}S_{i,N}(\sigma).
\]
Since the specialized logarithm roots are the near-one roots of
\(x_{i,*}\), their common displacement is the corresponding Kummer
exponent. This verifies exactly \eqref{bigaff} and \eqref{placeaction},
while the arc action again has no translation. All terminal identities
are identities of germs and thus hold at every Taylor order in the
comparison.

\begin{proof}[Proof of Theorem~\ref{all}]
Given a finite relation, take the data and symmetrized polynomial of
Section~\ref{sym}, with the permitted rescalings of the logarithm
arguments. We choose \(R\) with \(\eta_*(1-a_+)(R+\Sigma)>200(d
w_*-\Sigma)+\Sigma\) before fixing the sizes of the coefficients that
realize the jets.

Proposition~\ref{allmom} gives the full lattice used to choose the \(d\)
projections. The graph and the test of \eqref{tamerank} have the rank
and marker properties of Sections~\ref{columns}--\ref{length}.
Sections~\ref{tamebound} and~\ref{tameactions} verify the changed
hypotheses in the preparation and the selection proof. In particular the
full-output guard test remains independent of the request, and all
differences are available on the same guarded input. The purely
logarithmic factors act in the pure outputs and impose no further
condition on the vertical. Hence Propositions~\ref{choose}
and~\ref{vert} and Lemma~\ref{guard} give Hypothesis~\ref{comp} with the
new coordinates and row. The proof of Theorem~\ref{criterion} now gives
\eqref{obstruction}, a contradiction. This also proves the asserted
joint form with any finite list of independent logarithms.
\end{proof}

\subsection{The weight-one values}
At weight one the coefficient field in Theorem~\ref{all} already
contains the finite \(L\)-values. Returning to algebraic coefficients
yields a statement covering all positive integral arguments.

\begin{cor}\label{weightone}
Assume the comparison results of Section~\ref{inputs} and fix a prime
\(p\). The family of \(L_p(n,\chi)\) for positive integers \(n\) and
primitive even Dirichlet characters \(\chi\), with \((1,\ind)\) omitted,
is algebraically independent over \(\Qa\).
\end{cor}
\begin{proof}
For nontrivial even \(\chi\) of conductor \(f'\) and a primitive
\(f'\)th root \(\zeta\), Leopoldt's formula \jc[p.~59]{Shiratani}
expresses \(L_p(1,\chi)\) as a nonzero algebraic multiple of
\[
       \sum_{a\in(\Z/f')^\times}
                  \chi^{-1}(a)\log_p(1-\zeta^a).
\]
In particular the Euler factor \(1-\chi(p)/p\) in this multiplier is
nonzero. We verify independence of the corresponding \emph{linear forms}
in a basis of logarithms.

Choose a cyclotomic field \(D\) containing the arguments of all the
logarithms in the given finite family. On the rationalized
multiplicative group of this field, the kernel of the logarithm is
\[
 \ker\big(\log_p\colon D^\times\otimes_{\Z}\Q\longrightarrow\C_p\big)
                         =\Q\,(p\otimes1).
\]
The inclusion from right to left follows from \(\log_p p=0\). For the
converse we clear denominators and consider an element \(\alpha\in
D^\times\) satisfying \(\log_p\alpha=0\). At the place determined by our
embedding, take \(m\ge1\) divisible by the ramification index, so \(k=m
v_p(\alpha)\in\Z\). At this place the normalized element \(u=\alpha^m
p^{-k}\) is a unit. If \(q_v\) is the size of the residue field, then
\(u^{q_v-1}\) is a principal unit. For \(r=(q_v-1)p^j\) with \(j\)
sufficiently large, \(u^r\) lies in the disk \(|x-1|_p<p^{-1/(p-1)}\).
The logarithm is injective there and \(\log_p(u^r)=0\), so \(u^r=1\) in
\(D^\times\). Consequently \(\alpha\otimes1=(k/m)(p\otimes1)\), so every
kernel vector lies on the line generated by \(p\). This line is fixed
pointwise by \(\operatorname{Gal}(D/\Q)\).

In \((D^\times\otimes_{\Z}\Q)\otimes_{\Q}\Qa\) form the sum of the
elements \(1-\zeta^a\) with the character coefficients above. Reindexing
shows that this sum belongs to the \(\chi\)-eigenspace. At one embedding
the complex-linear extension of the logarithm of the absolute value
evaluates it as \(-\mathfrak g(\chi^{-1})L(1,\chi)\) for compatible
roots. Abel summation of the logarithm series and pairing \(a,-a\) give
this evaluation, which is nonzero by Dirichlet's nonvanishing theorem.
The eigenvectors for distinct characters remain independent after
quotient by the trivial line. Hence, in a rational basis of the span of
the \(p\)-adic logarithms in question, the forms have full row rank over
\(\Qa\). The joint assertion proved with Theorem~\ref{all} gives
algebraic independence of the basis together with all the chosen higher
values. Completing the forms to an invertible linear change of basis
proves the result.
\end{proof}

\section{A second comparison for the odd zeta values}\label{regular}
We give another way to deduce Theorems~\ref{single} and~\ref{main}. The
proof for the odd zeta values avoids both the regulator theorem and the
singular expansion \eqref{g:factorU}. It also avoids the shifted moments
and the local field construction of Sections~\ref{shifted}--\ref{field}.
The metric comparison and, for algebraic independence, the product
argument are shared by the two proofs.

\begin{prop}[Regular endpoints]\label{regularprop}
For each odd weight put \(e=n-1\), and choose two distinct primes
\(l_1,l_2\) not dividing \(p\ell\). Set \(D=l_1l_2\) and, for \(q=p^f\)
with \(f\ge2\), form the sum
\[
        A_D(n)=
       \sum_{\ord(\zeta)=D}\sum_{a=0}^{p-1} \varpi_{qa/p}
                  B_{n,\zeta}(\xi^{qa/p}),\qquad
       \varpi_{qa/p}=\begin{cases}1-p & a=0,\\1&a\ne0.\end{cases}
\]
This choice of weights gives the identity
\[
             A_D(n)=p(1-l_1^{-e})(1-l_2^{-e})Z_p(n).
\]
On the cyclotomic kernel the markings below give the nonzero moment
\begin{equation}\label{regmoment}
         (p^{-e}-p)(1-l_1^{-e})(1-l_2^{-e})\kappa ,
\end{equation}
where \(\kappa\) denotes the unweighted homomorphism of
Section~\ref{gal} in weight \(n\). The comparison of
Theorem~\ref{newtransfer} can be carried out with these arrays. The
constant factors of the terminal sheet radicals are roots of global
units.
\end{prop}
\begin{proof}
The formula for the value follows from Lemma~\ref{tameav} on setting
\(\psi_0=\psi_p=\ind\). To compute the moment take the coordinate root
of \(\zeta\) \emph{in} \(\mu_D\), possible since \((D,N)=1\). Thus, for
\(c=qa/p\), the scalar under the radical on sheet \(k\) is
\[
                    1-\epsilon_N^{-k}\zeta^{1/N}\xi^{c/N}.
\]
Divide it by the scalar with \(c=0\) and take the root congruent to one
at \(p\). The denominators cancel in the weighted product since \(\sum_a
\varpi_{qa/p}=0\). The raw input now uses \(U_{\zeta,c}^e\) as in
Section~\ref{slot}. In particular the weight of sheet \(k\) is
\((-k)^e\), which kills \(k=0\).

For \(k\ne0\) write \(v=\epsilon_N^{-k}\) and multiply first over \(a\)
and then over \(\zeta\) to obtain
\[
 \prod_{\ord(\zeta)=D}
       \frac{1-(v\zeta^{1/N})^p}{(1-v\zeta^{1/N})^p}
            =\frac{\Phi_D(v^p)}{\Phi_D(v)^p},\qquad
 \Phi_D(v)=\frac{(1-v^D)(1-v)}{(1-v^{l_1})(1-v^{l_2})}.
\]
In the sum of Kummer classes with weights \(k^e\), replacing \(v\) by
\(v^u\) for \(u\) prime to \(\ell\) multiplies the sum by \(u^{-e}\), by
reindexing. These two identities give \eqref{regmoment} at each level
and hence in the inverse limit. The coefficient is nonzero, and the
elementary calculation of Section~\ref{gal} proves nonvanishing after
restriction to any fixed finite extension. Conjugation separates the
distinct weights by the same cyclotomic characters as before.

For the comparison use \(T=t^b,\ L=\Phi_q(1-T)\) and the integral
\(D_c(T)\) of \eqref{arcpol}, with \(D_0=1\). The higher-weight
coordinates now satisfy the graph equations
\[
    h=1+u,\qquad d_{\zeta,c}^D=D_c(T)^D,\qquad
                         v_{\zeta,c}=1-d_{\zeta,c}.
\]
At each center choose the branch \(d_{\zeta,c}=\zeta D_c(T)\), which
gives the exact local equation in the quotient since the derivative \(D
d_{\zeta,c}^{D-1}\) is nonzero. The finite sum
\[
        \B_n(T)=\sum_{\ord(\zeta)=D}\sum_a \varpi_{qa/p}
                           B_{n,\zeta}(D_{qa/p}(T))
\]
has rational coefficients, since the sum over \(\zeta\) is invariant
under the entire cyclotomic group. The two distinct prime factors of
\(D\) ensure that the factors \(1-\zeta\) are global units. All roots of
\(L\) give the same constant \(A_D(n)\) by permutation of the \(a\)'s.
The positive Taylor coefficients are obtained by integrating the local
differentials of Section~\ref{overF}, now equivariantly over \(\Q\).
Thus we may take \(\B_n^*\) and the local logarithm polynomials rational
and apply Lemma~\ref{div} directly. For the single-value comparison
adjoin the same \(x\) and its equations as in Section~\ref{onecase},
with \(A_D(n)\) in place of \(A\). For products the rational polynomial
vanishing on the tuple again gives \eqref{arcdivision}. All auxiliary
denominators in the tails are powers of \(v_{\zeta,c}\), and
\(z=\log(1+u)\).

We include the required roots \(\mu_{Dq}\) in the fixed ground field
\(E\). The common arithmetic coordinate root is
\(\zeta^{1/N}\xi^{c/N}\), and the one on the arc is
\(\zeta^{1/N}D_c(T)^{1/N}\) with the near-one determination in the
second factor. At infinity the turns in Section~\ref{tameactions} give
the displacements \(-\theta_\zeta-\theta_c\) and \(-\theta_\zeta\), both
integral at \(\ell\). The transformed inputs at the two centers are
therefore the powers centered at \(\theta_\zeta+\theta_c\) and at
\(\theta_\zeta\), up to the common index factor. The differentiated
inputs therefore involve logarithms based at \(\zeta\xi^c\) and
\(\zeta\), respectively. On the arc graph the latter equals
\(\log(d_{\zeta,c}/\zeta)=\log D_c\), in agreement with the two jet
calculations. At the place above \(p\) both coordinate roots have zero
displacement. The radical ratios on the complex arc agree over \(c\) for
fixed \(\zeta,k\), so their increments cancel. At the receiver the
common increment against the arc is given by the starred roots used
above. Their norm identities and cocycle rule are the ones of
Section~\ref{action}, since the arithmetic roots were chosen in
\(\mu_{Dq}\).

Each root of unity at the origin of a terminal expansion has order
divisible by \(D\). The scalar under each sheet radical is therefore a
unit at every finite place. These unit factorizations at both centers
give the bounds of Section~\ref{tamebound}. In particular all terminal
arguments stay a fixed positive distance from one at the complex
centers. The ordinary and guarded tests have the same ranks by the local
graph equations and the preceding jets. The comparison now follows by
applying Parts~II and~III with these graph equations and markings.
\end{proof}

For instance, taking \(p=2,D=21\) at weight three gives
\(A_{21}(3)=(256/147)Z_2(3)\) at regular endpoints. This realizes the
dyadic trilogarithm with a second set of polylogarithm arguments.

\lead{Logarithmic coefficients for the odd values}
For the \(Z_p(n)\) alone one can retain the full coefficient field of
Theorem~\ref{all} without the regulator theorem. Use only the arrays of
Proposition~\ref{regularprop} in Sections~\ref{field}
and~\ref{finishall}, with the logarithm positions of
\eqref{logposition}. As in the preceding construction, choose the root
\(\zeta^{1/N}\) inside \(\mu_D\). In \eqref{shiftedinput} use the raw
powers in arithmetic coordinates and the separately centered powers at
the two complex points. Equations~\eqref{regmoment} and \eqref{bigaff}
for weight one give independent translations jointly, since conjugation
separates the weights. The tame action on the sums is trivial, so the
vanishing and division conditions of Lemma~\ref{divtame} hold and yield
the same contradiction over \(\mathcal L_p\).

\lead{Nontrivial \(p\)-parts}
The regular construction also applies to the character weights of
Lemma~\ref{gauss}. If \(\psi\) has conductor \(q_1>1\), use
\(c=(q/q_1)a\) with \(a\) a unit modulo \(q_1\), giving it weight
\(\psi^{-1}(a)\) for every primitive \(\zeta\) of order \(D\). The value
and the moment in Section~\ref{characters} are now multiplied by the
same nonzero factor
\[
                    (1-\psi(l_1)l_1^{-e})(1-\psi(l_2)l_2^{-e}).
\]
Lemma~\ref{tameav} gives the factor for the value. To compute it for the
moment, first multiply over \(\zeta\) to obtain
\(\Phi_D(\epsilon_N^{-k}\xi^{c/N})\). In the cyclotomic product formula
a power \(u\mid D\) is then removed by \((k,c)\mapsto(uk,uc)\),
contributing \(\psi(u)u^{-e}\). This calculation is made on the
cyclotomic kernel after extension of scalars to include the character
values. For the proof use the same rational descent as in
Section~\ref{arrays}. The series have rational coefficients after
summation over \(\zeta\) for each \(c\) and application of a rational
array. Their constant terms at conjugate roots of \(L\) transform under
the local cyclotomic group, exactly as in \eqref{arcdivision}. These
observations give the second comparison for Theorem~\ref{main}(ii),
using the regulator theorem only for the original \(p\)-power moments.

\section{Consequences for two families of zeta values}\label{families}
Under the comparison assumptions of Section~\ref{inputs}, we apply a
linear change of coordinates to Hurwitz values and a multiplicative one
to Dedekind values.

\subsection{Rational arguments of the Hurwitz function}

Extend \(\omega\) from the units to \(\Q_p^\times\) by \(\omega(p)=p\),
and put \(\langle y\rangle=y/\omega(y)\). For \(n\ge2\), \(r=n-1\) and
\(x\in\Q\) with \(|x|_p>1\), use
\[
 \mathcal H_p(n,x)=\frac1r\lim_{h\to\infty}
          \frac1{p^h}\sum_{j=0}^{p^h-1}\langle x+j\rangle^{-r}.
\]
This is the Volkenborn normalization of the Hurwitz value in
\jc[equation~(2.2)]{LLS} for odd \(p\). At two the formula specifies our
convention with the sign character. The integrand is locally analytic on
\(\Z_p\), and finite Fourier inversion also gives the limits from the
unit sums below.

\begin{cor}\label{hurwitz}
Fix a prime \(p\) and an integer \(M>0\) divisible by \(p\). From each
pair \(a,-a\) in \((\Z/M)^\times\) choose one representative \(1\le
a<M\), using \(a=1\) when \(M=2\). The numbers
\[
                  \mathcal H_p(n,a/M),\qquad n\ge2
\]
at all these representatives together are algebraically independent over
\(\mathcal L_p\). For \emph{every} fixed rational \(x\) with
\(|x|_p>1\), its values in the indicated weights are algebraically
independent over the same field.
\end{cor}

\begin{proof}
For a character \(\chi\) modulo \(M\) let \(\chi^*\) denote its
primitive representative, and let \(\psi\) be the primitive
representative of \(\chi^*\omega^r\). We form this character product
using the restriction of \(\omega\) to the units. If \(f_\psi\) denotes
the conductor of the resulting primitive character, define the product
\[
         E_{M,n}(\psi)=
           \prod_{\substack{l\mid M,\ l\ {\rm prime}\\
                                l\nmid p f_\psi}}
                      (1-\psi(l)l^{-n}).
\]
With the representatives \(1,\ldots,M-1\) in the sum, the finite Fourier
transform takes the form
\begin{equation}\label{hurwitzfourier}
 \frac{\omega(M)^r}{M^n}
     \sum_{a\in(\Z/M)^\times}\chi(a)\mathcal H_p(n,a/M)
        = E_{M,n}(\psi)L_p(n,\chi^*) .
\end{equation}
To verify it, the approximant on the left is
\[
         \frac1{rMp^h}
             \sum_{\substack{1\le b\le Mp^h\\(b,M)=1}}\psi(b)b^{-r},
\]
by writing \(b=a+Mj\) and evaluating \(\omega(b)\) \emph{inside} the
sum. This also covers \(p=2\) with \(2\parallel M\), when the sign can
vary with \(j\). Each additional exclusion \(l\nmid b\) in the primitive
average contributes \(1-\psi(l)l^{-n}\), by substitution \(b=lj\) in the
multiples and division by the full length. To justify the normalizing
lengths, let \(D=f_0p^h\) with \(f_0\) the prime-to-\(p\) part of
\(f_\psi\). For large \(h\) and each fixed positive integer \(u\), the
normalized average through \(uD\) has the same limit as through \(D\).
Split into the \(u\) translates by \(jD\) and expand \((b+jD)^{-r}\).
Each positive-order term tends to zero uniformly by the boundedness in
the proof of Lemma~\ref{gauss}, with a fixed loss of \(v_p(u)\). Passing
to the primitive limit in this expression gives \eqref{hurwitzfourier}.
For odd \(\chi\) the limit is zero by pairing \(b\) with \(Mp^h-b\), as
in Proposition~\ref{g:average}. Indeed the two leading terms cancel and
the remaining terms have a positive power of \(Mp^h\) times a uniformly
bounded normalized average.

Thus the function on residue classes is even, and the even characters
give the invertible character table of the quotient by \(\{\pm1\}\). The
Euler factors in \eqref{hurwitzfourier} are nonzero, so the linear
transformation at each weight is invertible over \(\Qa\). It relates the
chosen values to the \(L\)-values for distinct primitive even characters
of conductor dividing \(M\). Theorem~\ref{all} now gives the first
assertion. Finally, telescoping the finite averages gives the
translation law
\[
          \mathcal H_p(n,x+1)-\mathcal H_p(n,x)
                         =-\langle x\rangle^{1-n}/x .
\]
Since the right side is algebraic, we may reduce \(x\) modulo the
integers and reflect within the unit classes, as required.
\end{proof}

For a finite list with different denominators the same computation gives
its transcendence degree. At each weight invert \eqref{hurwitzfourier}
for each denominator, putting zeros in the missing primitive character
columns. The sum over the weights of the ranks of these matrices of
selected rows is the answer. Indeed affine translations by algebraic
numbers preserve the field generated over \(\mathcal L_p\), and a basis
of the rows can be completed to an invertible linear change of the
independent variables. For example, at two the arguments \(1/2\) and
\(1/4\) give the same value \(2L_2(n,\ind)\), so they contribute only
one independent entry.

\subsection{Totally real abelian fields}

Let \(K/\Q\) be finite, abelian and totally real, and let \(X_K\) be its
group of characters, written as primitive even Dirichlet characters. We
use the branch of the \(p\)-adic Dedekind zeta function interpolating
the values at \(1-m\) with Euler factors at \(p\) removed. Here \(m\)
runs over the positive multiples of the order of \(\omega\) on the
units. On this branch we take \(n\ge2\), with \(n\) odd at two, and
introduce the notation
\[
 D_K(n)=\zeta_{K,p}(n),\qquad
 D_K(1)=\frac{\operatorname{Res}_{s=1}\zeta_{K,p}(s)}
                  {\operatorname{Res}_{s=1}\zeta_{\Q,p}(s)}.
\]
For the rational field we have \(D_\Q(n)=L_p(n,\ind)\) in the indicated
range and \(D_\Q(1)=1\). The abelian factorization for these normalized
values reads
\begin{equation}\label{dedfact}
   D_K(n)=\prod_{\chi\in X_K}L_p(n,\chi)\quad(n\ge2),
   \qquad
   D_K(1)=\prod_{\substack{\chi\in X_K\\\chi\ne\ind}}L_p(1,\chi).
\end{equation}
Indeed the ordinary abelian factorization after removal of the Euler
factors at \(p\) gives the identity on the interpolation set. The
meromorphic identity follows by continuity away from the pole on this
branch, as in \jc[Theorem~2.4 and its proof]{Solomon}. At one, remove
the simple pole of the trivial character on both sides. The formula for
\(n\ge2\) also defines a product at even \(n\) when \(p=2\), to which
the same algebraic conclusions apply.

\begin{cor}\label{dedekind}
For each fixed prime \(p\), all the \(D_K(n)\) in \eqref{dedfact} for
\emph{cyclic} totally real fields \(K\) are algebraically independent
over \(\Qa\), with \(D_\Q(1)\) omitted. They generate the field over
\(\Qa\) obtained from all totally real abelian \(K\) in this range. If
we restrict the weights to \(n\ge2\), both assertions hold over the
larger field \(\mathcal L_p\).
\end{cor}
\begin{proof}
In any finite list, make a column for each pair \((n,\chi)\) occurring
in \eqref{dedfact} and a row for each chosen value. The rows are the
exponent vectors of the products, with entries zero or one. By
Theorem~\ref{all} and Corollary~\ref{weightone} the variables are
algebraically independent over the indicated field. The transcendence
degree is exactly the rational rank of the rows. In fact independent
rows turn distinct monomials into distinct monomials, and a rational
linear relation on the rows becomes a binomial identity after clearing
denominators. Every remaining product is algebraic over those
corresponding to a row basis.

At each weight a cyclic field \(K\) admits a faithful character, and it
occurs in \(X_{K'}\) exactly when \(K\subseteq K'\). For the rational
field take the trivial character when allowed. Ordering the fields by
degree gives a triangular minor with unit diagonal, which proves
independence.

For generation, partition \(X_K\) by the cyclic subgroups generated by
individual characters. For each such subgroup \(H\) the fixed field
\(K_H\) of the common kernel of \(H\) in \(\operatorname{Gal}(K/\Q)\)
has character group \(H\). Write \(P_H\) for the product in weight \(n\)
over generators of \(H\), omitting the trivial character in weight one.
Grouping the factors according to their generated subgroups gives
\[
     D_{K_H}(n)=\prod_{J\le H}P_J,\qquad
     D_K(n)=\prod_{H\le X_K,\ H\ \mathrm{cyclic}}P_H .
\]
The first identity recovers every \(P_H\) recursively by division, since
the independence just proved guarantees that the denominators are
nonzero.
\end{proof}

For instance a totally real biquadratic field \(K\), with quadratic
subfields \(K_1,K_2,K_3\), satisfies
\[
             D_K(n)D_\Q(n)^2=
                 D_{K_1}(n)D_{K_2}(n)D_{K_3}(n).
\]
Counting the occurrences of the trivial character and each of the three
quadratic characters in \eqref{dedfact} gives this relation. It explains
the restriction to cyclic fields in the independence assertion.

\section{Independence of functions of the weight}\label{functions}
The independence of the values gives a functional statement that admits
both \(s\) and \(1-s\) as arguments. Throughout this section we fix
\(p\) and assume the comparison results of Section~\ref{inputs}. We
first record an elementary observation which allows arbitrary constants
from \(\C_p\) in a functional identity.

\begin{lem}\label{tail}
Suppose that \((a_i)_{i\in I}\) is algebraically independent over \(K\),
and that the extension \(F/K\) in the same ambient field has finite
transcendence degree. There is a finite \(J\subset I\) such that the
\(a_i\) for \(i\notin J\) are algebraically independent over \(F(a_j\mid
j\in J)\).
\end{lem}
\begin{proof}
For finite \(J\) the nonnegative integer
\[
       |J|-\operatorname{trdeg}_{F} F(a_j\mid j\in J)
\]
is at most \(\operatorname{trdeg}_K F\) by the tower formula. Choose
\(J\) to maximize this integer, so that any dependence among further
entries over the indicated field would contradict maximality.
\end{proof}

Use the field of fractions of the algebra of power series over \(\C_p\)
converging on the closed unit disk in \(s\). Let \(\mathcal E_p\)
consist of the meromorphic functions in this field with the following
property. Their values at integers \(m\) of sufficiently large ordinary
absolute value \(|m|\) lie in an extension of \(\mathcal L_p\) of finite
transcendence degree. We allow this extension to depend on the function.
By compactness and the identity principle, a nonzero meromorphic
function has only finitely many zeros and poles on \(\Z_p\).
Consequently \(\mathcal E_p\) forms a field stable under \(s\mapsto-s\).
It contains \(\C_p(s)\) and the functions \(u^s\) for \(u\in\C_p\) with
\(|u-1|_p<p^{-1/(p-1)}\), since the integral values in the latter case
all lie in \(\mathcal L_p(u)\).

\begin{cor}[Polynomial changes of the weight]\label{funind}
The meromorphic functions
\[
              L_p(P(s),\chi),
       \qquad P\in\Z[s]\setminus\Z,\quad
                \chi\ \text{primitive and even},
\]
indexed by distinct pairs for which \(P\) is unbounded above on the
ordinary integers, are algebraically independent over \(\mathcal E_p\).
For every remaining \(P\) in this display the function belongs to
\(\mathcal E_p\). In particular independence holds simultaneously for
all arguments \(s+j\) and \(1-s+j\), \(j\in\Z\).
\end{cor}
\begin{proof}
We recall why the functions used here are meromorphic on the closed disk
and their values at nonpositive integers are algebraic. For \(f\) the
conductor of \(\chi\), \(d_m=fp^m\) and \(h\ge0\) put
\[
 A_{m,h}(s)=d_m^{-1}\!
       \sum_{\substack{1\le j\le d_m\\p\nmid j}}
            \chi(j) j^{-h}\langle j\rangle^{1-s}.
\]
The principal units in this sum are \(1\bmod 4\) at two, so in all cases
the powers converge in the Gauss norm on the disk. For \(m\ge3\),
splitting lifts as in Proposition~\ref{g:average} expresses
\(A_{m+1,h}-A_{m,h}\) as the sum over \(i\ge1\) of
\[
     \binom{1-s-h}{i}d_m^i
                   \left(p^{-1}\sum_{b=0}^{p-1}b^i\right) A_{m,h+i}.
\]
The Gauss norm of the multiplier is at most
\(p^{1-i(v_p(d_m)-1/(p-1))}\). Thus the norms stay bounded uniformly in
\(h,m\), starting at \(m=3\), and the differences tend uniformly to
zero. By \jc[p.~409]{Asakura} the limit at \(h=0\) is the product
\((s-1)L_p(s,\chi)\). At \(s=1-k\), \(k\ge1\), group the summands by
residue classes modulo \(fp^3\) so that the factor
\(\chi(j)\omega(j)^{-k}\) is constant within each class. The sum of
\(j^k\) in such a progression is a rational polynomial in \(p^{m-3}\)
with zero constant term. After dividing by \(d_m\) and passing to the
limit we get an algebraic number. This proves the assertions, including
the case of a trivial character.

Consider first finitely many polynomials \(P\) of positive leading
coefficient. In a putative nonzero polynomial relation all the
coefficient functions have values, at sufficiently large positive
integers, in one field \(F\) of finite transcendence degree over
\(\mathcal L_p\). Apply Lemma~\ref{tail} to the algebraically
independent family in Theorem~\ref{all}. At a large positive integer
\(m\), the pairs \((P(m),\chi)\) are distinct, have weights at least two
and avoid the finite exceptional list. This uses only that two different
polynomials can agree at finitely many integers and \(P(m)\to+\infty\).
At least one coefficient remains nonzero at all sufficiently large
integers, so specialization contradicts the lemma.

Among the allowed polynomials those of negative leading coefficient have
odd degree. These alone give independent functions by replacing \(s\) by
\(-s\). For a mixed relation, collect powers of the functions with
positive leading coefficient in the argument. At least one resulting
coefficient is a nonzero meromorphic function by the independence just
proved for the negative group. At sufficiently large positive integers
the negative group has algebraic values, so the coefficients still
specialize into \(F\). The same argument for the positive group now
gives a contradiction. Finally a nonconstant polynomial bounded above on
the integers tends to \(-\infty\) in both directions, so the last
assertion follows from algebraicity at the nonpositive integers.
\end{proof}

For example, \(L_p(s,\ind)\) and \(L_p(1-s,\ind)\) are algebraically
independent even over \(\C_p(s,(1+p^2)^s)\). The restriction on \(P\) in
Corollary~\ref{funind} concerns the much larger field \(\mathcal E_p\),
which already contains \(L_p(-s^2,\ind)\).

\subsection{Ordinary generating series}
Taking the values as coefficients of a generating series gives a
differential independence result in the variable \(T\). The weight \(s\)
now indexes the coefficients.

\begin{cor}\label{diffseries}
For primitive even \(\chi\) the formal series
\[
             F_\chi(T)=\sum_{j\ge0} L_p(j+2,\chi)T^j
\]
are differentially algebraically independent over \(\C_p(T)\). Thus all
their derivatives of all orders, including order zero, are algebraically
independent over that field. Theorem~\ref{main}(i) alone gives the
differential transcendence of the series \(\sum_{j\ge0}Z_p(2j+3)T^j\)
over \(\C_p(T)\).
\end{cor}
\begin{proof}
For either assertion the coefficients, taken over all the series under
consideration, are algebraically independent over \(\Qa\). Suppose there
were a differential relation and clear its denominators, obtaining a
nonzero polynomial over \(\C_p[T]\) involving finitely many series and
their derivatives through order \(d\). Let \(F\) be generated over
\(\Qa\) by its finitely many scalar coefficients. By Lemma~\ref{tail} we
may fix a sufficiently long initial segment of each series. The
remaining coefficients are algebraically independent over the field
generated by \(F\) and those segments.

Each coefficient of the proposed identity is a polynomial in finitely
many remaining coefficients and must vanish identically in them. In
particular we may replace each tail, starting at degree \(N\), by
\(\sum_{i=0}^d X_i T^{N+i}\), using separate indeterminates for each
series. Over \(\C_p(T)\) this makes the series and its first \(d\)
derivatives an invertible affine change of the \(d+1\) indeterminates.
Indeed after removing powers of \(T\) the linear part has entries
\((N+i)(N+i-1)\cdots(N+i-j+1)\) in derivative row \(j\). Its Vandermonde
determinant at \(N,\ldots,N+d\) is nonzero, forcing the original
polynomial to vanish identically and giving a contradiction.
\end{proof}

\section{Zeta values in logarithmic derivatives}\label{germs}
We give one further application to rational arguments, including those
in \(\Z_p\). For \(x=a/m\) in lowest terms, \(m>0\), let \(G_x(T)\) be
the Taylor germ at \(T=0\) of the derivative of the \(p\)-adic log gamma
function at \(x+T\). We take Morita's function on \(\Z_p\) and Diamond's
function outside \(\Z_p\). In both cases the Volkenborn formula of Cohen
and Friedman \jc[equations~(2.6)--(2.7)]{CF} gives
\begin{equation}\label{commonpsi}
    G_{a/m}(T)=\lim_{h\to\infty}\frac{1}{p^h}
       \sum_{\substack{0\le j<p^h\\p\nmid a+mj}}
                           \log_p(a/m+j+T).
\end{equation}
Indeed the integrand of log gamma on the indicated classes is \(v\log_p
v-v\), with \(v=a/m+j+T\). Near zero the excluded classes are locally
constant in \(T\) and are absent if \(p\mid m\), so differentiation
gives \eqref{commonpsi}. For \(r\ge1\) we express the Taylor
coefficients as normalized unit averages
\[
   A_r(x)=(-1)^{r-1}[T^r]G_x(T)
        =\frac1r\lim_{h\to\infty}p^{-h}
           \sum_{\substack{0\le j<p^h\\p\nmid a+mj}}(x+j)^{-r}.
\]
For the passage to power series one can use the same lifting argument as
for \(V_h(r)\) in Proposition~\ref{g:average}. The normalized sums of
powers are bounded uniformly in \(r,h\), since \(|x+j|_p\ge1\) on the
summation set and lifts add \(b p^h\) to \(x+j\) for \(h\ge1\). The
constant and linear terms of the log gamma integral converge by
Volkenborn integration of locally analytic functions. The bounds on the
remaining coefficients, with at most the two factors from
differentiation or integration in the denominator, give convergence with
derivatives on every sufficiently small closed disk. Specializing the
expansion to the argument \(1\) gives
\[
       A_r(1)=Z_p(r+1),\qquad
       G_1(T)-G_1(0)=-\sum_{j\ge0}Z_p(2j+3)T^{2j+2}.
\]
Thus the odd derivatives of Morita's log gamma function at one in orders
\(3,5,\ldots\) are independent over \(\mathcal L_p\) in the algebraic
sense, under the comparison assumptions of Section~\ref{inputs}.

\subsection{Fourier inversion at a fixed denominator}
Write \(a\) for the reduced representatives \(1\le a\le m\), using
\(a=1\) at \(m=1\). If \(\lambda\) is a character modulo \(m\), let
\(\lambda^*\) be the primitive character inducing it, and write \(f\)
for the conductor of \(\lambda^*\). For a character of parity
\(\lambda(-1)=(-1)^r\) define the twisted value
\[
  X_{r,\lambda^*}
    =L_p\big(r+1,(\lambda^*\omega^{-r})^*\big).
\]
The finite character sum of the coefficients then satisfies
\begin{equation}\label{polyga}
 \sum_a\lambda(a)A_r(a/m)
   = m^{r+1}
       \prod_{\substack{l\mid m,\ l\ {\rm prime}\\l\nmid pf}}
          (1-\lambda^*(l)l^{-r-1})\, X_{r,\lambda^*}.
\end{equation}
When the parity is reversed, the character sum vanishes. In fact putting
\(b=a+mj\) gives \(m^{r+1}\) times the normalized unit average of
\(\lambda(b)b^{-r}\), divided by \(r\). Removing the additional
coprimality conditions as in \eqref{hurwitzfourier} proves the formula.
When \(p\nmid m\) use the averaging length \(mp^h\) with \(h\) large
enough for the conductor of the twist. Pairing \(b,mp^h-b\) in the
resulting average proves the parity assertion. After removing \(m\) the
power here is the ordinary inverse power of a unit, whereas
\eqref{hurwitzfourier} uses its principal-unit part.

For \(m>2\) choose one \(a\) from each pair \(a,-a\bmod m\). Under the
comparison assumptions the numbers
\[
                   A_r(a/m),\qquad r\ge1,
\]
for this fixed denominator and all chosen representatives are
algebraically independent over \(\mathcal L_p\). Fourier inversion gives
the reflection identity \(A_r(1-a/m)=(-1)^r A_r(a/m)\) for these
representatives. The character matrix of either parity on these
representatives is invertible. Indeed multiplying all rows by a fixed
character of that parity gives the even matrix up to ordering, and
simply rescales the columns. Since the Euler factors are nonzero and the
primitive twists in \eqref{polyga} are distinct for fixed \(r\),
Theorem~\ref{all} gives the asserted independence. For \(m=1,2\) the odd
\(r\) give zero and the even \(r\) give the same independence assertion.

\subsection{Simultaneous differential independence}
When we consider the full Taylor germs, we may retain both
representatives of each pair and allow all denominators simultaneously.

\begin{cor}\label{diffgamma}
Assume throughout this assertion the comparison results of
Section~\ref{inputs}. The germs \(G_x(T)\) for \(x\in\Q\cap(0,1]\),
together with all the series \(F_\chi(T)\) of
Corollary~\ref{diffseries}, are differentially algebraically independent
over \(\C_p(T)\).
\end{cor}
\begin{proof}
Enlarge any finite list of rational arguments to the full lists of
reduced fractions for denominators dividing a fixed integer. By a
Fourier change at each denominator and removal of the constant terms,
\eqref{polyga} gives the series
\[
   \sum_{d\mid D_m}\mu(d)\lambda^*(d)\,U_{m/d,\lambda^*},
   \qquad D_m=\prod_{\substack{l\mid m,\ l\ {\rm prime}\\l\nmid pf}}l ,
\]
where \(\mu\) is the M\"obius function and
\[
 U_{m,\lambda^*}
   =\sum_{\substack{r\ge1\\(-1)^r=\lambda^*(-1)}}
         (-1)^{r-1}m^{r+1}X_{r,\lambda^*}T^r,\qquad f\mid m .
\]
The transformation from the \(U\)'s to the Fourier sums is triangular
with diagonal one, since \(f\mid m/d\). It therefore suffices to
consider all these \(U\)'s together with the \(T F_\chi\). The changes
are invertible on derivatives through any given order over \(\C_p(T)\).

The \(X_{r,\lambda^*}\) with distinct indices are algebraically
independent over \(\Qa\) by Theorem~\ref{all}. Every coefficient of \(T
F_\chi\) in degree \(r\ge1\) is also such a variable, with
\(\lambda^*=(\chi\omega^r)^*\). In a putative relation in derivatives
through order \(d_0\), apply Lemma~\ref{tail} as in
Corollary~\ref{diffseries}. Thus we may vary all the variables at
sufficiently large \(r\) freely, using the \emph{same} variable wherever
it occurs. We check that these variations span all the required
derivatives over \(\C_p(T)\).

Since \(w_0=\ord(\omega)\) is even for every prime, we can separate the
two parities by arithmetic progressions. First take \(r=r_0+w_0i\) with
\(i\ge0\) and \(r_0\) large and odd, and fix an odd primitive character
\(\lambda^*\). The variable \(X_{r,\lambda^*}\) occurs in the rows with
this character, and in at most one \(T F_\chi\), independent of \(i\).
If it occurs in that series, regard the latter as an extra row with
\(m=1\), which is available since the conductor of an odd character
exceeds one. For these variations its coefficient is exactly the one for
\(m=1\). For a group of \(b\) series we use the consecutive indices
\(0\le i<b(d_0+1)\). After removing nonzero powers of \(T\) and constant
factors the matrix of derivatives has entries
\[
      (m^{w_0})^i (r_0+w_0i)_{\underline{j}},
           \qquad 0\le j\le d_0 ,
\]
where the underline denotes a falling factorial. For each \(m\) the
polynomials in \(i\) form a basis through degree \(d_0\). A dependence
among the columns would therefore yield a polynomial vanishing through
order \(d_0\) at every distinct \(m^{w_0}\). Its coefficients in
ascending order would be the entries of the relation. Since the sum of
the required multiplicities exceeds its degree, the matrix is
invertible.

These odd progressions cover every \(T F_\chi\) and every odd-character
row, including groups consisting of a single extra row. Now take \(r_0\)
even and treat all the even characters by the same matrices, ignoring
the already spanned \(T F_\chi\) coordinates. Full rank allows us to
substitute independent indeterminates in the derivative positions as in
Corollary~\ref{diffseries}, excluding the proposed relation.
\end{proof}

\begin{example}
Taking \(m=4,r=1\) and the nontrivial character \(\chi_4\) of conductor
four in \eqref{polyga} gives \(A_1(1/4)=8L_p(2,\chi_4\omega^{-1})\),
where the twist is taken primitively. At \(p=3\) this checks a tame
twist, while at two the twist is trivial. Evaluating the sum defining
\(A_1\) at \(1/4\) gives the two congruences
\[
    3A_1(1/4)\equiv10293\pmod{3^9}\quad(p=3),\qquad
    2A_1(1/4)\equiv728\pmod{2^{10}}\quad(p=2).
\]
For the two sums use \(h=11,14\), respectively, and the lift bound of
Proposition~\ref{g:average}. The independent unit averages for
\(pL_p(2,\chi_4\omega^{-1})\) give \(3747,475\) at these precisions, in
agreement after multiplication by eight.
\end{example}

\clearpage
\appendix
\begingroup
\fontsize{10.45}{12.63}\selectfont
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}

\section{Finite checks of the formulas}\label{checks}
The computations below use integers and exact fractions to check the
normalizations, signs and factorials in the two constructions. The
accompanying code will be posted in the repositories
\href{https://github.com/morley988/p-adic-zeta-transcendence-1}{\texttt{morley988/p-adic-zeta-transcendence-1}}
and
\href{https://github.com/morley988/p-adic-zeta-transcendence-2}{\texttt{morley988/p-adic-zeta-transcendence-2}}.

\subsection{Averages and power series}
Throughout the appendix \(\chi_4\) denotes the nontrivial character of
conductor four, and we write \(r=n-1\) and \(\psi=\chi\omega^r\).
The last two columns give the least nonnegative residue of
\(s L_p(n,\chi)\) modulo \(p^a\), computed from a unit average and a
power series, respectively.
\begin{center}
\begin{tabular}{ccccrrr}
\toprule
\(p\)&\(n\)&\(\chi\)&\(s\)&\(a\)&Average&Series\\
\midrule
\(2\)&\(3\)&\(\ind\)&\(4\)&10&653&653\\
\(2\)&\(5\)&\(\ind\)&\(8\)&10&761&761\\
\(2\)&\(7\)&\(\ind\)&\(12\)&10&837&837\\
\(2\)&\(9\)&\(\ind\)&\(16\)&10&369&369\\
\(3\)&\(2\)&\(\ind\)&\(3\)&9&5786&5786\\
\(3\)&\(2\)&\(\chi_4\omega\)&\(3\)&9&3747&3747\\
\bottomrule
\end{tabular}
\end{center}
For the average take \(m=15\) at two and \(m=11\) at three, with
\(f_0=1\) except in the last row, where \(f_0=4\). For the unit average
we compute
\[
     \frac{s}{r f_0 p^m}
       \sum_{\substack{1\le j\le f_0p^m\\p\nmid j}}
                          \psi(j)j^{-r}.
\]
Before division we may reduce each summand modulo \(p^{m+a+v_p(r)}\).
The lift calculation of Proposition~\ref{g:average} bounds the error
valuation below by \(m-2+v_p(s)-v_p(r)\), also for these character
weights.

At two use \eqref{g:lev1} and the unsigned Stirling numbers of the first
kind, defined by
\(\genfrac{[}{]}{0pt}{}{j}{r}=[X^r]\prod_{i=0}^{j-1}(X+i)\). With this
notation the power series computation reduces to the sum
\[
         \frac{s}{2}\sum_{j=r}^{80}
               \genfrac{[}{]}{0pt}{}{j}{r}\frac{2^j}{j!\,j}.
\]
This follows by expanding \((1-v)^{-X}\) in \(X\) and integrating the
coefficient of \(X^r\) against \(\dd v/v\). In the logarithm expansion
each of the \(r\) factors contributes a denominator of size at most
\(j\), followed by one more from integration. Thus the omitted
coefficients after evaluation have valuation at least \(j-n\lfloor\log_2
j\rfloor-v_2(r!)\), which suffices for all four rows.

For the first row at three start with \(a_0=0,a_1=1\) and use the
recurrence \(a_j=3a_{j-1}-3a_{j-2}\) to evaluate \(3\sum_{j=1}^{40}
a_j/j^2\). For a primitive cube root \(\rho\) the identity
\(a_j=((1-\rho^2)^j-(1-\rho)^j)/(\rho-\rho^2)\) gives the sign in
\eqref{gaussformula}.

For the last row apply \eqref{tameavf} with \(l_1=5,l_2=7\) and
\(\psi=\chi_4\). The factor multiplying the \(L\)-value after division
by the tame Gauss sum is \(3(1-1/5)(1+1/7)=96/35\). In
\(\Z[X]/\Phi_{140}(X)\) reduce \((X/(1-X))^d\) to
\(\sum_{i=0}^{47}w_{di}X^i\), using the fact that \(\Phi_{140}(1)=1\)
guarantees the existence of the inverse. From these coefficients form
the character sums
\[
       C_d=\sum_{i=0}^{47}w_{di}\chi_4(i)
               (5\ind_{5\mid i}-1)(7\ind_{7\mid i}-1).
\]
Starting at \(d=1\), the first four character sums are
\(-16,16,10648,-21312\). With \(P_0=2,P_1=-3\) and
\(P_j=-3P_{j-1}-3P_{j-2}\), the sum to reduce is
\[
     \frac{35}{32}\sum_{j=2}^{40}\frac{P_j}{j}
                     \sum_{b=1}^{j-1} \frac{(-1)^{b-1}}b C_{j-b}.
\]
To derive the formula we use \(P_j=(\rho-1)^j+(\rho^2-1)^j\) together
with the differential identity
\[
 \frac{\dd}{\dd t}B_{2,\zeta}(1+t)
  =\log(1+t)\sum_{d\ge1}\left(\frac{\zeta}{1-\zeta}\right)^d t^{d-1}.
\]
Summing over primitive \(\zeta\) of order \(140\) with the weights in
Lemma~\ref{tameav} and removing the tame Gauss sum gives the formula for
\(C_d\). For both rows at three the terms beyond \(40\) have valuation
at least \((j-1)/2-2\log_3 j>9\), since \(v_3(1-\rho)=1/2\).

\subsection{An independent evaluation at the regular endpoints}
For the first four entries the construction of Section~\ref{regular}
gives a third computation over \(\Q\). For the regular evaluation write
\(P(v)=\Phi_{21}(1-v)\) and \(E_r=(1-3^{-r})(1-7^{-r})\). Summing
\(\dd\log(1-\zeta+\zeta v)\) over primitive roots of order 21 gives
\(\dd\log P(v)\). Since \(p=2\), the only contribution comes from the
argument \(-1\). With \(v=1-x\), Proposition~\ref{regularprop} therefore
gives
\[
        2rZ_2(r+1)=\frac r{E_r}\int_0^2
             \frac{(-\log(1-v))^r}{r!}\frac{P'(v)}{P(v)}\dd v .
\]
Expand the cyclotomic polynomial as \(P=\sum_i p_i v^i\) with \(p_0=1\).
Comparing coefficients after multiplication by \(P\) gives the following
recurrence for the coefficients \(h_j\) of \(P'/P\)
\[
       h_j=(j+1)p_{j+1}-\sum_{i=1}^j p_i h_{j-i}.
\]
The first four coefficients obtained from this recurrence are
\(-6,26,42,-214\). Convolving with the preceding Stirling coefficients
and integrating through degree 80 gives \(653,761,837,369\bmod 2^{10}\),
respectively. The previous error bound applies after adding
\(v_2(r/E_r)\), since each \(h_j\) is integral. For the largest weight
the bound at \(j=81\) is 12 and holds through the next power of two. It
increases at each subsequent power of two.

At level five we checked \eqref{regmoment} at weight three before
restriction to the enlarged field. For the reduction in \(\F_{11}\) we
use the elements \(v_k=3^{-k}\) and
\(u_k=\Phi_{21}(v_k^2)/\Phi_{21}(v_k)^2\). The exponents of \(u_k^2\) to
base three for \(1\le k\le4\) are \(2,3,3,2\). The sum weighted by
\(k^2\) is \(3\bmod5\), as predicted by \((2^{-2}-2)E_2\) and the
calculation of \(\kappa_5\) in Section~\ref{gal}.

\subsection{Sheets and the moving endpoint}
For each integer \(0\le j<R+n\) we obtain the differentiation weights by
Lagrange interpolation
\[
 \lambda_j=R![x^R]\prod_{\substack{0\le b<R+n\\b\ne j}}
                            \frac{x-b}{j-b}.
\]
At \(R=4,n=3\) the resulting tuple is
\((35,-186,411,-484,321,-114,17)/6\). Expanding in \(X,Z\) and then
applying the moment equations verifies the identity
\[
 \sum_{s=1}^n\sum_j
    \frac{\lambda_j(\theta-X)^{n-s}(X+jZ-k)^{R+s-1}}
         {(n-s)!(R+s-1)!}
          =\frac{(\theta-k)^{n-1}}{(n-1)!}Z^R .
\]
The 72 cases come from independent choices of \(R\in\{1,4,11\}\),
\(n\in\{2,3,5,8\}\), \(k\in\{-3,0,4\}\), \(\theta\in\{0,1/12\}\).

For the shift at even conductor take \(p=3,N=32\) and
\(\theta=1/4+1/5+1/7=83/140\). A cyclotomic multiplier satisfying
\(c\equiv5\bmod128\) and \(c\equiv1\bmod315\) gives the two congruences
\(v=(c-1)\theta\equiv17\bmod32\) and \(v-1/9\equiv24\bmod32\). For each
\(0\le k<32\), set \(k'\equiv ck-v\bmod32\) and reduce
\[
       (140(\theta-k'))^e-c^e(140(\theta-k))^e
                   \pmod {32}.
\]
Clearing the denominator before reduction gives residue zero for every
\(1\le e\le8\), even though the permutation has no fixed sheet.

As a local test of \eqref{g:factorU}, use \(N=25,j=3\) and the model
polynomial \(D=1-T^2(1-T)\) with \(P=2\). Truncate the three binomial
series through degree twelve in \(T\) and collect
\[
   U=\frac{25}{T^2}
    \left(1-D^{1/25}(1+T^2V)^{1/25}(1+uT^2)^{3/25}\right).
\]
Through degree ten in \(T\) this gives 118 nonzero monomials in
\(T,u,V\), all with odd denominators. As a polynomial in \(T\) the
expansion has constant term \(1-V-3u\). At \(V=u=0\) the coefficients of
\(T^2\) and \(T^{10}\) are \(12/25\) and \(108493546/48828125\),
respectively.

\subsection{A mixed polynomial and a ramified interpolation}
For the three weights \(1,3,5\) take \(R=4\) and the polynomial
\[
       F(Y)=7Y_1Y_2^2-5Y_2Y_3+3Y_3^2+2Y_1-11.
\]
The corresponding parameters are \(m=3,w_*=10,r=22,o=19,d=9\) and
\(\Sigma=46\), giving the value \(8846\) on the right of
\eqref{obstruction}. For each term \(F_\alpha Y^\alpha\) form the
ordered list of types with their repetitions. Enumerate all subsets
\(J\) of positions, treating equal types as distinct positions. Writing
\(I\) for the complement and \(w(I)\) for the sum of its weights, sum
the products
\[
 \left(Z^{r-w(I)}\prod_{a\in I}X_{i_a}\right)
 \left(F_\alpha Z^{w(I)}\prod_{a\in J}(-g_{i_a})\right).
\]
With \(g_1=0\) the expansion gives \(Z^{22}F(X-g)\), and all nine lower
indices occur among the complements. The matrix
\((\gamma^\delta)_{\gamma,\delta\in\calD}\) has determinant \(8\) in the
same ordering on both axes, in agreement with \eqref{lowerdet} for
\(e_\ell=0\). On this basis the matrices for the substitutions
\(Y_i\mapsto b_i+c^{n_i}Y_i\) obey the composition law of
\eqref{representation} before its scalar factor. For
\((b,c)=((3,-2,4),7)\) and \(((5,1,7),3)\) direct multiplication gives
the composed substitution, and the determinant of the first matrix is
\(7^{44}\).

For the ramified interpolation at \(p=3\) take \(L(T)=\Phi_9(1-T^2)\).
Starting in \(\Q[T]/L^3\) with \(W=T\), perform two iterations of the
Newton step \(W\gets W-L(W)/L'(W)\). Reducing to degree below 36 gives
\(W\equiv T\bmod L\), \(L(W)=0\bmod L^3\) and \(W'\equiv W''\equiv0\bmod
L\). The least common denominator of \(D=W/T\bmod L^3\) is 648. The
coefficients of degrees \(0,2,34\) are \(-5/12,67/8,-1/36\),
respectively, and evaluation at one gives \(648D(1)=629\). Consequently
\(1+648TD\) is an integral polynomial with constant term one and
constant jets \(1+648\beta\) through order two at every root \(\beta\)
of \(L\). This illustrates the interpolation following
Lemma~\ref{uniformizer} in a ramified extension.

\endgroup
\section*{Acknowledgements}
\phantomsection\addcontentsline{toc}{section}{Acknowledgements}
\noi I thank the engineers and mathematicians at OpenAI and
Anthropic for their contributions to number theory.

\lead{Use of generative AI}
I used OpenAI's ChatGPT to develop the construction, analyze the
comparison argument, check the finite calculations and prepare the
manuscript.

\clearpage
\phantomsection\end{document}